\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}\newtheorem{definition}{Definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\intt}{\operatorname{int}}
\newcommand{\ext}{\operatorname{ext}}

\newcommand{\CP}{\operatorname{CP}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\LT}{\mathsf{L}}

\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}

\newcommand{\Pos}{\mathcal{P}}
\hypersetup{pdftitle={Quantum Reconstruction from Dense Purification and Pure-State Transitivity},pdfsubject={Quantum foundations and mathematical physics},pdfauthor={Yangcheng Li}}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from Dense Purification and Pure-State Transitivity},pdfdisplaydoctitle=true,bookmarksdepth=2}
\title{\vspace{-1.5em}\bfseries Quantum Reconstruction from Dense Purification\\[.15em] and Pure-State Transitivity}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
A purification of an approximating state may require an auxiliary system that changes with the accuracy. We show that in finite-dimensional causal operational theories with local equivalence and transitivity of the reversible closures on pure states, density of purifiable marginals on every system forces compatible complex matrix state spaces and all completely positive maps in the closed rescaled operation cones. No bound on auxiliary dimensions or generating set of system types is required. As a consequence, adding exact ordinary comparison on doubled systems gives all finite quantum instruments. The proof reduces a possible failure to transitive polytopes. An entropy argument and a finite linear group argument force product directions for tests of every fixed type. Two successive preparations with classical flags constrain the directions that attain their maxima. Counting these directions on tensor powers excludes the polytopes even when the purifying systems vary.
\end{abstract}
\noindent\textbf{Keywords}\quad quantum reconstruction, purification, local tomography, transitive polytopes, finite linear groups.
\section{The problem and the two conclusions}\label{sec:intro}
A dense set of marginal states need not contain a given boundary state. Even an interior state can be missed if successively better approximations use different auxiliary spaces. Compactness of each individual space gives no common limiting purification. We ask what symmetry of the pure states can recover in this situation. The answer separates two operational questions. The first asks which ordered spaces and closed cones of maps are possible. The second asks which lists of maps occur together as outcomes of one physical test.

\paragraph{Framework.}
We use the finite-dimensional causal framework in \cite[App.~A]{nakahira}. A system $A$ has a real state space $V_A$, a closed pointed generating state cone $C_A$ and a unique deterministic effect $u_A$ strictly positive off zero on that cone. The compact base $\Omega_A=C_A\cap\{u_A=1\}$ contains all normalized preparations. Its extreme points form $P_A$. Internality for a normalized state means membership in $\Omega_A\cap\intt C_A$. A subnormalized state lies in $C_A$ and has mass at most one. A normalized extension on $AB$ has the prescribed marginal under $\id_A\otimes u_B$. A purification is such an extension in $P_{AB}$.

The available circuits include the trivial system, arbitrary finite composites, independent preparations, parallel and sequential composition, classical randomization, conditioning and coarse-graining. The unit on $AB$ is $u_A\otimes u_B$. Reassociation and swaps are reversible identifications of whole systems. Two perfectly distinguishable preparations exist on some system \cite[Assumption~(9)]{nakahira}. A test is a jointly available finite family of events with deterministic sum. A channel is a deterministic physical transformation, reversible if its two-sided inverse is a physical channel. Effects are events with trivial output. Grouping the other outcomes gives a binary test for any effect. States and effects separate one another. Equal events agree in every circuit with arbitrary references. Mixtures extend linearly to spans.

Write $\Pos(A,B)$ for the cone generated by physical events, $E_A$ for the corresponding effect cone and $C_A^*$ for the full mathematical dual. Randomization makes every nonzero conic combination proportional to an event. After Lemma~\ref{lem:local} use the ordinary finite-dimensional topology at each fixed input and output to define
\[
 \mathcal Q(A,B)=\overline{\Pos(A,B)},\qquad
 \widehat E_A=\overline{E_A}\subseteq C_A^* .
\]
Composition and tensor products respect these closures by continuity. A binary outcome in closure is a limit of unscaled physical binary outcomes. Membership in a closed cone does not guarantee a physical normalization or joint membership in a test. We impose no closedness of the pure sets.

\begin{definition}[Hypotheses]\label{def:axioms}
For each system $A$ write $R_A$ for the closure of its physical reversible channels in the group of base automorphisms. This group of automorphisms is compact since both actions and inverses are bounded on a spanning compact base and limits of inverse pairs are inverse pairs. We use the following conditions, always including composite systems.
\begin{description}
\item[$\LT$] Channels agreeing on every standalone state--effect pair are equal operationally.
\item[$\mathsf D$] For every $A$,
\[
 \overline{\mathcal M_A}=\Omega_A,\qquad
 \mathcal M_A=\bigcup_B\{(\id_A\otimes u_B)\psi:\psi\in P_{AB}\}.
\]
The auxiliary $B$ may depend on the state and accuracy. Exact existence $\mathsf E$ would require $\mathcal M_A=\Omega_A$ for all $A$.
\item[$\mathsf T$] For any two pure states on $A$ some element of $R_A$ sends the first to the second.
\item[$\mathsf C$] For each ordered pair $\Psi,\Phi\in P_{XX}$ with equal first marginal there exists a physical channel $T:X\to X$ with $(\id_X\otimes T)\Psi=\Phi$. The reverse order may use an unrelated channel.
\end{description}
\end{definition}
The first three hypotheses suffice through Section~\ref{sec:align23}. The only use of the fourth hypothesis is in the passage to actual instruments.

\begin{theorem}[Geometry and closed cones]\label{thm:main}
Under $\LT,\mathsf D,\mathsf T$, for every system $A$ there is a real order isomorphism $S_A:V_A\to\Herm_{r_A}(\C)$ taking $C_A$ onto the positive semidefinite cone and $u_A$ to trace. These can be chosen simultaneously so that for each pair
\[
 S_{AB}(x\otimes y)=U_{AB}(S_Ax\otimes S_By)U_{AB}^*
\]
with a fixed unitary $U_{AB}$ and $r_{AB}=r_A r_B$. In these coordinates $\mathcal Q(A,B)=\CP(A,B)$ for every pair, where $\CP$ denotes completely positive maps without a trace constraint. Each state has an exact pure extension on a copy.
\end{theorem}
\begin{theorem}[Consequence for actual instruments]\label{thm:actual}
Under the same hypotheses and $\mathsf C$, the physical instruments from $A$ to $B$ are exactly all finite lists of completely positive maps whose sum preserves trace. In particular all quantum channels on the given types are physical.
\end{theorem}
The conclusions concern the systems present in the theory. They do not require an object of each matrix size. The first theorem by itself makes no assertion that a particular normalization of a map in the closed cone is physically available.

\paragraph{The quantifier over auxiliaries.}
For each system $A$, each $\rho\in\Omega_A$ and every $\epsilon>0$, condition $\mathsf D$ asks for a system $B$ and a pure $\psi$ on $AB$ such that
\[
 \|(\id_A\otimes u_B)\psi-\rho\|<\epsilon
\]
in any fixed norm on $V_A$. Under $\mathsf T$, $P_{AB}$ is a compact orbit. Thus if the approximants to one state use only finitely many types up to reversible equivalence, a subsequence on a fixed type gives exact existence for that state. The issue is a union of infinitely many compact images. We allow even the dimensions to diverge. Kleinmann et al.\ \cite{physicalpur} study perfect and imperfect purification by a common physical process acting on a set of quantum inputs. Our approximation concerns individual marginal states. It calls for neither a physical map purifying unknown inputs nor convergence of vectors on a common extension.

\paragraph{Prior reconstruction results.}
The purification postulate of Chiribella, D'Ariano and Perinotti \cite[Postulate~1]{cdp} combines exact existence with reversible uniqueness for purifications sharing a purifying system. It is a central ingredient in the derivation in \cite{cdp2}. Exact existence with a variable auxiliary also appears in \cite[Principle~5]{universal}. Nakahira \cite[Theorems~1 and~2]{nakahira} obtains quantum theory from local equivalence with the original purification principle or with equivalent-system purification. The latter supplies a designated equivalent auxiliary for all states of a given system and requires reversible comparison on that pair. Here pure-state transitivity is an explicit hypothesis. We first recover exact existence without any comparison assumption. We use comparison only to pass from the geometry to simultaneous physical implementation, and the comparing channel need have no inverse.

\paragraph{Cone geometry and group theory.}
Campidell and Netzer \cite{campidell} study purification for convex cones, including existence for interior points of indecomposable homogeneous cones under their tensor-cone hypotheses. Existence on an interior is sufficient for density, while our problem starts with density and must recover the geometry. Barnum, Ududec and van de Wetering \cite{barnum2023} derive Jordan structure from homogeneity and pure transitivity. Homogeneity is a conclusion to be justified here. The symmetric-cone reconstruction in \cite[Theorem~S5.25]{ono} also starts with cone structure on composites. On the group side, the classification of unitary $t$-groups \cite{unitaryt} concerns moment identities with the full unitary group. Our groups can change with tensor degree and no such identities are given. We use estimates for primitive finite linear groups from \cite{green21}. This retains inputs from the classification of finite simple groups.

\paragraph{Contribution and companion papers.}
The main result is Theorem~\ref{thm:main}. The new question relative to the exact-existence reconstruction \cite{li1} is whether one can recover matrix geometry and exact purifications from density and pure-state transitivity without any comparison principle. The proof excludes finite projected vertex orbits for unrestricted auxiliary types. In \cite{li1} the starting assumptions are $\LT,\mathsf E,\mathsf C$, with no transitivity postulate. Once Theorem~\ref{thm:main} has supplied $\mathsf E$, adding $\mathsf C$ would allow direct application of that paper. We state Theorem~\ref{thm:actual} as this operational consequence and include a short independent implementation. Local tomography, tensor orientations and the flagged Choi argument are shared background.

The disk models of \cite{li4} satisfy $\LT,\mathsf D,\mathsf C$ but fail $\mathsf T$. The optimization of \cite{li2} assumes full quantum tests and channels, which here become available only in the conclusion about actual instruments. No companion result is required below.

\paragraph{Route through the proof.}
Section~\ref{sec:coordinates} establishes the tensor and map identifications needed once full matrix cones have been obtained. Section~\ref{sec:lie} reduces a failure of the first theorem to finite vertex orbits. Section~\ref{sec:finite} formulates a finite-dimensional obstruction with explicit inputs. Its proof runs through Sections~\ref{sec:entropy}--\ref{sec:linear}. Section~\ref{sec:unrestricted23} verifies these inputs on a restricted pair of letters if a fixed retained system admits no product direction. Sections~\ref{sec:lists} and~\ref{sec:align23} convert those directions into a contradiction. Section~\ref{sec:end} then proves the second theorem.
The pivotal implication is Theorem~\ref{thm:close23}. Its hypotheses are algebraic and convex. In particular, the restricted family to which it will be applied need not satisfy $\mathsf D$. The following list specifies where to check each step of that implication.
\begin{itemize}
\item Lemma~\ref{thm:log20} gives orbit growth. Theorems~\ref{thm:tilt22} and~\ref{thm:additive22} use entropy and exchangeability to control the commutant on a minimal real space. Theorem~\ref{thm:detpadding22} treats singular solutions by multiplying by determinant powers.
\item Lemmas~\ref{lem:elementaryperm25} and~\ref{lem:record23} exclude commuting algebras. Theorem~\ref{thm:blocks23} bounds block counts. Lemma~\ref{lem:stand23} produces alternating factors and excludes a trivial slot action by averaging a low-rank projection.
\item Section~\ref{sec:close23} uses $lh=O(n)$ and a compression limit to obtain the sign contradiction. Theorem~\ref{thm:local23} applies the obstruction to two types selected after fixing a retained system.
\end{itemize}
\begingroup\small\tableofcontents\endgroup

\section{Operational and matrix coordinates}\label{sec:coordinates}
\begin{lemma}[Operational tensor coordinates]\label{lem:local}
Condition $\LT$ identifies the state space of $AB$ with $V_A\otimes_\R V_B$ via operational products. Linear maps on local states determine events, including their parallel actions.
\end{lemma}
\begin{proof}
We use the local tomography implication of \cite[App.~B.1]{nakahira}. Choose an internal normalized $\omega$ and a measurement $(f_i)$ spanning the dual, available by mixing a finite spanning set of binary tests with their labels retained. Expand the operator into the traceless subspace as
\[
  \id_A-\omega u_A=\sum_i y_i f_i,\qquad u_A(y_i)=0 .
\]
Indeed expand each coordinate in a basis of $\ker u_A$ in the spanning family. Choose $0<t<1$ so all $\omega+ty_i$ are states. Reading the measurement and preparing these states agrees locally with the channel that keeps the input with probability $t$ and replaces it by $\omega$ otherwise. Apply $\LT$ on a joint input $z$ with reference $B$ and cancel the constant part. This gives
\[
 z=\omega\otimes z_B+\sum_i y_i\otimes(f_i\otimes\id_B)z .
\]
The products are taken bilinearly. This proves spanning, while the spanning product effects on the abstract tensor product prove injectivity. Testing parallel events on products now determines their action on every joint input.
\end{proof}
\begin{lemma}[Pure marginals and products]\label{lem:pad}
Under $\LT$, a pure marginal forces a product extension. Tensor products preserve purity and also preserve internality.
\end{lemma}
\begin{proof}
If $z_A=p$ is pure, each binary outcome $b$ on $B$ gives a substate between $0$ and $p$, necessarily $b(z_B)p$. Spanning implies $z=p\otimes z_B$. In a decomposition of a product of pure states both marginals of each term are fixed by extremality, proving purity. For internal $x,y$, choose bases of normalized states $x_i,y_j$. Each $x_i\otimes y_j$ is dominated by a finite multiple of $x\otimes y$, by local domination and positivity of products. A supporting positive functional vanishing at $x\otimes y$ would vanish on that entire basis.
\end{proof}

Under $\mathsf T$ the pure set is a compact orbit. The invariant probability on it has a unique mean $m_A$, internal by spanning. Averaging any state over $R_A$ gives $m_A$. Local averaging and tomography give $m_{AB}=m_A\otimes m_B$. The assumptions on the framework allow a measurement distinguishing two pure states by taking pure terms in decompositions of distinguishable preparations. Products give arbitrarily many flags.
\subsection{Compatible orientations}
We use the matrix-coordinate part of Nakahira's argument \cite[Lemmas~44 and~70, Appendix~J]{nakahira}. Only its two-factor linear preserver statement is taken as input. The compatibility check below concerns different groupings of the same wires.

\begin{lemma}[Product representations]\label{lem:orientation}
Assume $\LT$ and hence local tomography. Suppose every normalized state space, composites included, is linearly represented as the full density matrices of some size. There are simultaneous choices of these representations taking products to ordinary tensor products up to unitary conjugation on each output.
\end{lemma}
\begin{proof}
Fix initial coordinates $S_A$ and write $\tau$ for transpose, $\operatorname{Ad}_U(X)=UXU^*$. The dimensions give $r_{AB}=r_A r_B$. Apply \cite[Lemma~70, Eq.~(40)]{nakahira} to the fixed family. Its hypotheses are the tensor-space identification and the linear identifications of the normalized bases. In particular no assumption on the availability of all matrix effects or on comparison enters. The product map has the form
\[
 S_{AB}(x\otimes y)=
 \operatorname{Ad}_{W_{AB}}(\tau^{p_{AB}}S_Ax\otimes\tau^{q_{AB}}S_By)
\]
with unitary $W_{AB}$ and binary exponents. A transpose on a size-one space is immaterial. Products of pure preparations are pure by Lemma~\ref{lem:pad}, as required by the rank-one preservation argument underlying that formula.

Choose a fixed reference $R$ of size at least two and use arithmetic modulo two. For each nontrivial type set $t_A=p_{RA}+q_{RA}$, taking zero for trivial types. Consider three distinct positions of types $R,A,B$, allowing coincident types. In every grouping the iterated product is a unitary conjugation after individual transposes, since transposing a conjugation replaces its unitary by the conjugate unitary. The relative parity of the exponents at any two nontrivial positions must be independent of grouping. Indeed changing grouping is a positive map on the entire output cone by the circuit identifications and spanning. Up to unitaries and permutation it transposes precisely the positions where the two exponent lists differ. Transposing only one of a selected pair takes a maximally entangled two-level projector to a matrix with eigenvalue $-1/2$, even with a real basis projector on the third slot.

In $R(AB)$ the relative parities for $R,A$ and $R,B$ are $t_{AB}+p_{AB}$ and $t_{AB}+q_{AB}$ respectively when the positions are nontrivial. Grouping the respective pair first gives $t_A$ and $t_B$. Therefore replacing $S_A$ by $\tau^{t_A}S_A$ for every type, including composite types, cancels both local exponents. The identifications agree under further regroupings on product inputs and hence on their linear span.
\end{proof}

\begin{lemma}[Completion of the closed cones]\label{lem:choi}
Assume $\LT$, full complex matrix state cones up to order isomorphism, and $\widehat E_A=C_A^*$ on every type. Then the conclusions of Theorem~\ref{thm:main} follow.
\end{lemma}
\begin{proof}
Strict positivity writes the deterministic functional in matrix coordinates as $\Tr(H\,\cdot)$ for some $H>0$. Congruence by $H^{1/2}$ normalizes it to trace. Apply Lemma~\ref{lem:orientation} and undo the output unitary of each pair in its resulting coordinates. Denote the resulting pair identification by $D_{AB}$. It takes $x\otimes y$ to $S_Ax\otimes S_By$. Thus discarding is partial trace and the action of an event with matrix map $M:A\to C$ on a reference $B$ is $M\otimes\id$ between the pair coordinates, by linearity. These changes of coordinates require no physical gate.

Let $a=r_A$, $E_{ij}=|i\rangle\langle j|$ and $\Phi_a=a^{-1}\sum_{ij}E_{ij}\otimes E_{ij}$. The matrix $\Phi_a$ represents a normalized pure state of $AA$. After complex-linear extension from Hermitian inputs the normalized Choi correspondence \cite{choi} reads
\[
 J_M=(M\otimes\id)\Phi_a,\qquad M(X)=a\Tr_{\rm ref}[J_M(I\otimes X^{\mathsf T})].
\]
The second formula follows by reading matrix entries. Every physical event gives $J_M\ge0$, and this persists under rescaling and limits. Decomposing $J_M$ into positive rank-one terms gives complete positivity since each such term is $(L\otimes I)\Phi_a(L^*\otimes I)$ for some rectangular $L$ and thus represents $X\mapsto LXL^*$. This uses only one copy as reference.

For any completely positive $M$, prepare the positive $J_M$ on $CA$ up to a scalar and contract the input and the last register with the functional represented by $\Phi_a$ on $AA$. This functional belongs to $\widehat E_{AA}$ by hypothesis. The pairing $\Tr[\Phi_a(X\otimes Y)]=\Tr(X^{\mathsf T}Y)/a$ shows that the resulting map is $M/a^2$. Continuity gives membership in $\mathcal Q(A,C)$ and the scalar can be removed in this cone. No claim about the success probability of a physical branch follows. Finally a unit vector with Schmidt coefficients equal to the square roots of the eigenvalues of the given state supplies a purification on a copy.
\end{proof}

\section{From continuous symmetries to finite vertex orbits}\label{sec:lie}
\subsection{One local symmetry test and quadratic coverage}\label{sec:trans17}
We work under the first three conditions. Density implies
\begin{equation}\label{eq:quadratic17}
 \lin\{r\otimes r:r\in\mathcal M_X\}=\operatorname{Sym}^2(V_X)
 \quad\text{for every }X .
\end{equation}
Equivalently, no nonzero homogeneous quadratic polynomial vanishes on all pure-state marginals of $X$. Density suffices, as does a relatively open patch in their closure. In dimension $n=\dim V_X$ a certificate consists of $n(n+1)/2$ marginals with linearly independent squares. Their purifying systems can all differ.

Let $G_X$ be the closed subgroup of $\mathrm{GL}(V_X)$ consisting of maps whose two directions belong to $\mathcal Q$, with Lie algebra $\mathfrak g_X$. Write $K_X$ for its compact normalization-preserving subgroup, with Lie algebra $\mathfrak k_X$. It contains $R_X$ and fixes a normalized state $m_X$ by Haar averaging. 

Every $Y\in\mathfrak g_{XY'}$ admits local contractions
\[
 L=(\id_X\otimes b)Y(\,\cdot\,\otimes\beta)\in\mathfrak g_X
\]
for states $\beta$ and physical effects $b$ on $Y'$. For $b(\beta)>0$, contract $\exp(tY/k)$ in the same way, divide by $b(\beta)$ and take the $k$th power. The limit $\exp(tL/b(\beta))$ belongs to $\mathcal Q$ for every real $t$. Perturbing $b$ towards the unit covers zeros. These slices test a spanning set of functionals on the other endomorphism space. Intersecting the two resulting tensor subspaces gives
$\mathfrak g_{XY'}\subseteq\mathfrak g_X\otimes\mathfrak g_{Y'}$.

Here $G_X$ denotes the group of invertible filters only in this section. A superscript $0$ denotes the identity component.
\begin{theorem}[One system with a unique invariant state]\label{thm:trans17}
Assume $\LT$, transitivity of $R_X$ on $P_X$ for every system, and \eqref{eq:quadratic17}. Either of the following additional conditions suffices.
\begin{enumerate}
\item On some nontrivial system $A$, $K_A^0$ fixes just one normalized state.
\item For some pair $A,B$, $\mathfrak g_{AB}$ contains a generator outside
$\mathfrak g_A\otimes I+I\otimes\mathfrak g_B$.
\end{enumerate}
Then the state spaces and tensor products are complex quantum ones in compatible coordinates, every state admits a pure self-extension and $\mathcal Q=\CP$.
\end{theorem}

In (1) one may use $R_A^0$ in place of $K_A^0$. In particular it suffices that the pure states of just one nontrivial system be connected. Indeed the compact matrix group $R_X$ has finitely many components. Its identity-component orbits form a finite partition of $P_X$ into closed connected sets, so they are precisely the connected components. Transitivity on a connected pure set gives a unique invariant normalized state by averaging. Condition (2) holds in particular if some continuous reversible evolution has a nonlocal generator. Neither criterion assumes irreducibility of the reversible action. In the following lemmas we assume the common hypotheses of Theorem~\ref{thm:trans17}, without assuming (1) or (2). The proof uses standard finite-dimensional Lie and representation theory \cite{etingoflie17,etingofrep17} and does not require classification of homogeneous cones. In detail, the filter groups are closed relative to the invertible matrices by continuity of inversion. Thus the closed subgroup theorem applies. We use normalized Haar averages only on compact groups. The Lie algebra inputs are triangularization over $\C$, splitting off a central radical, and complete reducibility for finite-dimensional modules of the semisimple part in characteristic zero \cite[Theorems~3.13, 15.19 and 18.9, Corollary~18.8]{etingoflie17}. Complete reducibility of an arbitrary module of a reductive algebra with unrestricted centre action is unnecessary.

\begin{lemma}[Structure of the local filter algebra]\label{lem:red17}
The complexification $\mathfrak l_X=\mathfrak g_X\otimes_{\R}\C$ is the direct sum of its center $\mathfrak z_X$ and complex simple ideals. In the real center each element is a scalar plus an element of $\operatorname{Lie}(K_X)$. Every unital complex associative subalgebra contained in $\mathfrak z_X$ consists of scalars.
\end{lemma}
\begin{proof}
Let $\mathfrak r$ be the solvable radical of $\mathfrak l_X$. By Lie's theorem it is simultaneously upper triangular in a complex basis. Its diagonal linear functionals form a finite multiset invariant under conjugation by $\exp(tY)$ for $Y\in\mathfrak l_X$. Indeed conjugation preserves the characteristic polynomial on $\mathfrak r$, whose linear factors in the spectral parameter and the coordinates on $\mathfrak r$ determine this multiset. By continuity each functional is fixed. Differentiation makes $[\mathfrak l_X,\mathfrak r]$ strictly upper triangular. This ideal is stable under the real conjugation, so is the complexification of a real ideal $\mathfrak n$ annihilated by sufficiently long products of its elements.

For $j\ge1$ let $F_j$ be the joint kernel of all length-$j$ products from $\mathfrak n$. These spaces are $R_X$-invariant since conjugation preserves the radical and the bracket ideal. Choose the least $j$ for which $F_j$ contains a pure state $p$. If $j>1$, some $N\in\mathfrak n$ has $Np\ne0$. Let $N^kp$ be its last nonzero power on $p$. The normalized states proportional to $\exp(tN)p$ are pure. As $t\to+\infty$ their limit is proportional to $N^kp$, since $t^{-k}\exp(tN)p\to N^kp/k!$ is positive and nonzero. Every product of length $j-1$ kills $N^kp$. Compactness of the pure orbit thus puts a pure state in $F_{j-1}$, a contradiction. Thus $F_1$ contains the entire spanning orbit and $\mathfrak n=0$. The radical is central, giving the asserted decomposition. Indeed the centre is a solvable ideal and is therefore the entire radical once the latter is central.

If $Z$ is real central then $u_X Z$ is $R_X^0$-invariant. Its value $a_i$ on pure states is constant on each connected component $P_i$. The normalized orbit of $\exp(tZ)p$ for $p\in P_i$ stays in $P_i$. Differentiating its unnormalized mass therefore gives
\[
 u_X\exp(tZ)p=e^{ta_i}.
\]
On the span of $P_i$ the restrictions of $e^{-ta_i}\exp(tZ)$ form a bounded group, since they permute the compact spanning set $P_i$. The restriction of $Z$ is thus diagonalizable over $\C$ with spectral real part $a_i$. The spans for different rates lie in disjoint spectral subspaces, and together they span $V_X$.

If the rates differ, the projection $P$ onto the largest rate belongs to $\mathcal Q$. Indeed scale $\exp(tZ)$ by the largest growth rate and take a sequence $t\to\infty$ along which the bounded group on that subspace returns to the identity, using compact recurrence. On the other subspaces the limit is zero. The conjugates of $P$ by $R_X$ each act as identity or zero on each component. There are finitely many such maps, since the components span jointly. Their sum is $kI$ for a positive integer $k$ by transitivity. Separate the components by membership in the conjugate subsets. The membership sets all have size $k$, so for each distinct set the product of its $k$ corresponding projections selects exactly that class. Summing these products over the classes outside $P$ gives $I-P\in\mathcal Q$. Consequently every pure bipartite state is fixed or killed by $P\otimes I$, by extremality and idempotence. All its first marginals satisfy $(u_X P r)(u_X(I-P)r)=0$, contradicting \eqref{eq:quadratic17}. Thus the rates are equal and $Z$ differs from a scalar by a generator in the Lie algebra of $K_X$.

Consequently the complex center consists of simultaneously diagonalizable matrices, using a $K_X$-invariant metric. A nonscalar unital associative subalgebra would contain a nontrivial idempotent $P$ by polynomial interpolation. Write $\bar P$ for real conjugation. The commuting idempotents give $P+\bar P$ real central with real spectrum, hence scalar. But $u_XP=\alpha u_X$ with $\alpha=0$ or $1$, so $P+\bar P=2\alpha I$. Simultaneous diagonalization forces $P=\alpha I$.
\end{proof}

\begin{lemma}[Which simple ideals can interact]\label{lem:match17}
On $AB$ the algebra $\mathfrak l_{AB}$ is the sum of the local terms $\mathfrak l_A\otimes I$ and $I\otimes\mathfrak l_B$ and some full spaces
\begin{equation}\label{eq:links17}
 \mathfrak s\otimes\mathfrak t,\qquad
 \mathfrak s\subset\mathfrak l_A,\quad \mathfrak t\subset\mathfrak l_B
 \quad\text{complex simple ideals}.
\end{equation}
In this list each ideal occurs at most once on its side. For each participating ideal $\mathfrak s$, the space $\C I+\mathfrak s$ is a unital associative matrix algebra isomorphic to $M_d(\C)$ for some $d\ge2$.
\end{lemma}
\begin{proof}
The local contraction argument above gives $\mathfrak l_{AB}\subseteq\mathfrak l_A\otimes\mathfrak l_B$. The local terms are present, so this subspace is invariant under local adjoint actions. Decompose both local algebras as in Lemma~\ref{lem:red17}. Each tensor of two simple ideals is an irreducible module for the two local semisimple parts, occurring once since the acting ideals distinguish these modules. Thus each is present in full or absent. For a single simple ideal $\mathfrak t$ on $B$, the part in $\mathfrak z_A\otimes\mathfrak t$ has the form $U\otimes\mathfrak t$ with $I\in U$, by complete reducibility and Schur's lemma. For $P,Q\in U$,
\[
 [P\otimes Y,Q\otimes Z]=PQ\otimes[Y,Z],\qquad Y,Z\in\mathfrak t .
\]
Taking $[Y,Z]\ne0$ gives $PQ\in\mathfrak l_A$, hence in its center and in $U$. Lemma~\ref{lem:red17} gives $U=\C I$. The other side is identical. Finally the center--center subspace is stable under conjugation. From a real member subtract local terms to leave a sum of products of two real central normalization-preserving generators. It generates a bounded group because it annihilates the unit on the left. It is symmetric for a product of locally invariant inner products, so vanishes.

For a pair in \eqref{eq:links17}, taking the same $X\in\mathfrak s$ in both first slots of a bracket shows $X^2\otimes[Y,Z]\in\mathfrak l_{AB}$. Thus $X^2\in\mathfrak l_A$ and commutes with the other local ideals. The preceding center calculation gives $X^2\in\C I+\mathfrak s$. Polarization and the Lie bracket give closure under multiplication. Take a nontrivial irreducible $\mathfrak s$-submodule of the complex state representation, which exists by complete reducibility and faithfulness. The restriction of $\C I+\mathfrak s$ to it is faithful since $\mathfrak s$ is simple and acts by traceless matrices. It is a full matrix algebra by the density theorem for irreducible finite-dimensional complex modules \cite[Theorem~2.5]{etingofrep17}.

If two distinct ideals $\mathfrak s,\mathfrak s'$ were paired with $\mathfrak t$, the same bracket would give $XX'\in\mathfrak l_A$ for $X\in\mathfrak s$, $X'\in\mathfrak s'$. But bracketing this product successively with those two ideals can give a nonzero product of two commutators, whereas all such double brackets vanish on $\mathfrak l_A$. Indeed multiplication of the two commuting matrix algebras gives a unital representation of their tensor product, injective by simplicity. Interchanging the sides proves uniqueness at both ends.
\end{proof}

\begin{lemma}[A local matrix factor]\label{lem:factor17}
Suppose $\mathfrak s$ is any complex simple ideal of $\mathfrak l_A$ for which $\C I+\mathfrak s$ is an associative algebra isomorphic to $M_d(\C)$. Then $\bar{\mathfrak s}\ne\mathfrak s$. There are real coordinates
\begin{equation}\label{eq:factor17}
 V_A=\Herm_d(\C)\otimes L,\qquad u_A=\Tr\otimes v
\end{equation}
for a real vector space $L$ and a functional $v$. The real form of $\mathfrak s\oplus\bar{\mathfrak s}$ generates the $\mathrm{SL}_d(\C)$ congruences on the first factor, and the remaining ideals and center act only on $L$. Every pure state is a product of a rank-one projector and a vector in $L$.
\end{lemma}
\begin{proof}
First suppose $\mathfrak s$ is fixed by conjugation. The induced conjugate-linear involution of $M_d(\C)$ is $X\mapsto JXJ^{-1}$ for an antilinear $J$ on $\C^d$, since complex-linear matrix algebra automorphisms are inner. To see this, compose the involution with entrywise conjugation. For the resulting automorphism $\alpha$, choose $v\ne0$ in the image of $\alpha(e_{11})$ for the standard matrix units. The vectors $\alpha(e_{i1})v$ give a basis by the matrix unit identities, and in this basis $\alpha(e_{ij})$ acts as $e_{ij}$. Then $J^2$ is a nonzero real scalar and can be scaled to $I$ or $-I$. If $J^2=I$, a real basis gives the usual real matrices as fixed algebra. Its traceless part generates a subgroup containing $\mathrm{SO}(d)$. If $J^2=-I$, use a basis of pairs $e,Je$ and simultaneous opposite phases on each pair. These commute with $J$, have determinant one and give a circle containing $-I$. In either case a compact subgroup generated within the real filter algebra has zero average on the defining module and hence on the whole representation, which is a sum of copies of that module by matrix units. Averaging a nonzero positive state cannot give zero, since the unit is strictly positive throughout the compact orbit.

Thus the two ideals are distinct. Their commuting matrix algebras act as
$M_d(\C)\otimes\overline{M_d(\C)}$ on $V_A^{\C}$, by choosing the second identification conjugate to the first. The defining module $\C^d\otimes\overline{\C^d}$ identifies with complex matrices via $x\otimes\bar y\mapsto xy^*$. The involution exchanging the conjugate factors is implemented by $D\mapsto D^*$. By matrix units the representation is this module tensored with a multiplicity space. The real structure acts by adjoint on matrices and a conjugation on the multiplicity space. Indeed composing with adjoint tensored with any auxiliary conjugation leaves a complex-linear map commuting with the full matrix algebra, hence acting on multiplicities alone. Taking fixed vectors gives the real factorization in \eqref{eq:factor17}. The paired traceless generators act by $D\mapsto XD+DX^*$, and all remaining generators commute with the full matrix action. In particular both the real and imaginary directions of every traceless $X$ occur. The elementary matrices $I+t e_{ij}$ for $i\ne j$ and $t\in\C$ are exponentials and generate $\mathrm{SL}_d(\C)$ by elimination. This proves availability of the congruences as filters in the closed cone.

Every element of $R_A^0$ is consequently of the form $\operatorname{Ad}_g\otimes h$ with $\operatorname{Ad}_g(D)=gDg^*$ and $\det g=1$. This follows by exponentiating the commuting parts. The two factors are unique as linear maps since the first has real determinant one and preserves positive matrices. They vary continuously, as can also be seen by recovering the first factor up to scale from a nonzero slice and normalizing its determinant and sign. Their images are compact groups. Averaging the trace on the first factor gives an invariant positive definite trace weight, which we absorb by congruence into the coordinates. The first image now acts by unitary conjugations. The twirl $D\mapsto (\Tr D)I/d$ on the first factor, tensored with the identity, is an average of unitary congruences in the filter group. It commutes with $R_A^0$. Pulling back $u_A$ by this twirl gives a nonzero invariant functional of the form $\Tr\otimes v$. On each pure component this functional is a positive constant times $u_A$. The twirl preserves the span of each component because the unitary congruences are joined to the identity through filters, whose normalized actions preserve components. Idempotence therefore makes each constant one. This proves the normalization in \eqref{eq:factor17}.

Write $P_x=xx^*$ for a unit vector $x$. Fix any pure state and choose a unit vector $x$ for which the rank-one compression on the first factor is nonzero. Such compressions separate the first matrix space. Congruence by $P_x+t(I-P_x)$ on the first factor is a filter for $t>0$ by scalings, and tends to that compression as $t\downarrow0$. The normalized limit belongs to the same compact pure component and is a product $P_x\otimes w$. As $R_A^0$ acts transitively on this component by product maps preserving the first trace, every state of the component has the stated form. This applies to each component.
\end{proof}

\begin{lemma}[A matrix factor leaves no additional degrees of freedom]\label{lem:residual17}
If a simple ideal as in Lemma~\ref{lem:factor17} occurs on any system $A$, then the geometric and conic conclusions of Theorem~\ref{thm:trans17} hold on every system.
\end{lemma}
\begin{proof}
Use \eqref{eq:factor17} on $A$. For any $B$, if $\mathfrak s$ has no partner in \eqref{eq:links17}, then $\mathfrak s\otimes I$ remains a simple ideal of $\mathfrak l_{AB}$, since all other terms commute with it. Its matrix factor is the original $\Herm_d(\C)$ with multiplicity space $L\otimes V_B$. If $\mathfrak s$ has a partner $\mathfrak t$, conjugation pairs $\bar{\mathfrak s}$ with $\bar{\mathfrak t}$. Write $V_B=\Herm_e(\C)\otimes L'$ by Lemma~\ref{lem:factor17}. The space
\[
 \mathfrak s\otimes I+I\otimes\mathfrak t+\mathfrak s\otimes\mathfrak t
\]
is the traceless part of $M_d(\C)\otimes M_e(\C)$ in its unital representation. By uniqueness of partners all remaining ideals and central terms commute with this space, so it is a simple ideal of $\mathfrak l_{AB}$. Its matrix factor is $\Herm_d(\C)\otimes\Herm_e(\C)$ with multiplicity space $L\otimes L'$. Indeed one can choose the defining modules in Lemma~\ref{lem:factor17} with $\mathfrak s$ and $\mathfrak t$ acting on the left, so their tensor product acts on the left on the joint matrix space. Any congruence absorbing the trace weight acts within that space alone. In the paired case write the resulting pure vector in the original local coordinates as $D_{de}\otimes w_{LL'}$, with $D_{de}$ a joint matrix and $w_{LL'}$ a multiplicity vector. Discarding $B$ gives exactly
\[
 (\Tr_e D_{de})\otimes(\id_L\otimes v')w_{LL'} .
\]
This requires no separation of $w_{LL'}$ across its factors. Any change of matrix coordinates on the joint factor has already been absorbed into $D_{de}$.

In both cases Lemma~\ref{lem:factor17} on $AB$ makes every joint pure state a product across the indicated cut. Contracting $B$ preserves factorization across \eqref{eq:factor17}, since in the second case $u_B=\Tr\otimes v'$. Thus every pure marginal on $A$ has tensor rank one in \eqref{eq:factor17}. If $\dim L>1$, a two-by-two minor is a nonzero homogeneous quadratic vanishing on all such marginals, contrary to \eqref{eq:quadratic17}. Hence $L$ is one-dimensional. With sign and scale fixed by $v$, pure states are rank-one projectors, all of which occur by unitary congruences. Invertible congruences give the full closed dual cone by pulling back the unit.

We also proved that $AB$ itself always has such a simple ideal. Applying the same argument with $AB$ retained gives a single matrix cone and full closed dual there. For any pure $p$ on $A$, $p\otimes\Omega_B$ is the face of states with first marginal $p$ by Lemma~\ref{lem:pad}. A face of a trace-normalized matrix base is the full set of density matrices on a support subspace, so $B$ has a complex matrix representation too. Every positive functional on this face extends positively by zero on the orthogonal complement. Inserting $p$ therefore gives the full closed dual on $B$. Lemma~\ref{lem:choi} and its tensor coordinates give the tensor and map conclusions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trans17}]
Condition (2) suffices by Lemmas~\ref{lem:match17} and~\ref{lem:residual17}. Assume (1) and suppose (2) fails everywhere. Then for all $A,B$ the compact normalized Lie algebras satisfy
\[
 \mathfrak k_{AB}=\mathfrak k_A\otimes I+ I\otimes\mathfrak k_B .
\]
Indeed if a local sum preserves normalization infinitesimally, the two local derivatives are opposite scalar multiples of their units, removable by shifting scalars.

For each system $X$ let $n_X=\dim V_X$ and form the positive semidefinite operator
\[
 \mathcal D_X=-\sum_j Y_j^2,\qquad
 (Y_i,Y_j)=-n_X^{-1}\Tr(Y_iY_j)=\delta_{ij},
\]
using an orthonormal basis of $\mathfrak k_X$ and a $K_X$-invariant inner product on $V_X$. This operator is independent of the chosen basis and commutes with $K_X$ by invariance of the trace form. Its kernel $F_X$ consists of the vectors fixed by $K_X^0$. The normalized trace makes the two local bases orthonormal together on the composite, using tracelessness. For example $-\Tr_{AB}((Y\otimes I)(Z\otimes I))/(n_A n_B)=-\Tr_A(YZ)/n_A$. The mixed pairing is $-\Tr_A(Y)\Tr_B(Z)/(n_A n_B)=0$ since compact generators are skew for invariant real metrics. The displayed traces here are ordinary traces on the indicated vector spaces. Thus
\[
 \mathcal D_{AB}=\mathcal D_A\otimes I+I\otimes \mathcal D_B .
\]
Let $A$ be as in (1). The group average of an internal state is internal, so $F_A=\R m_A$, as a second fixed direction would give other fixed states. Let $\lambda$ be the smallest positive eigenvalue of $\mathcal D_A$, and write $F_X^\lambda$ for the $\lambda$-eigenspace of $\mathcal D_X$, possibly zero for $X=B$. Nonnegativity gives
\[
 F_{AB}=\R m_A\otimes F_B,\qquad
 F_{AB}^\lambda=(F_A^\lambda\otimes F_B)\oplus(\R m_A\otimes F_B^\lambda).
\]
There is no requirement on the smallest positive eigenvalue on $B$.

Denote the spectral projections onto $F_X,F_X^\lambda$ by $P_X^0,P_X^\lambda$. The first is the Haar average over $K_X^0$. Under either projection, every pure state projects to an extreme point of the projected base. Indeed the projected pure vectors form a single compact orbit of equal lengths in an invariant metric, whose points are extreme in its convex hull. This includes a singleton orbit.

For a pure $\psi$ on $AB$, put $r=P_B^0\psi_B$. Since $P_{AB}^0=P_A^0\otimes P_B^0$ and $P_A^0=m_Au_A$, the preceding argument gives $r\in\ext(P_B^0\Omega_B)$. Consider all normalized states $z$ with $P_B^0 z_B=r$. Conditioning by any physical binary outcome on $A$ gives a $B$ substate whose projection onto $F_B$ is a multiple of $r$, by extremality. Effect separation then gives $(I\otimes P_B^0)z=z_A\otimes r$. Consequently
\[
 P_{AB}^\lambda z=(P_A^\lambda z_A)\otimes r+
                     m_A\otimes(P_B^\lambda z_B).
\]
All pairs of indicated coordinates occur independently, by products. The image of this set is thus affinely a Cartesian product with factors $P_A^\lambda\Omega_A$ and $P_B^\lambda\{y\in\Omega_B:P_B^0 y=r\}$. Since $P_{AB}^\lambda\psi$ is extreme even in the entire projected base, $P_A^\lambda\psi_A$ is extreme in this first factor. Every such extreme point is the projection of a pure state by finite convex decomposition. All these points have the same positive length $a$, by transitivity and spanning. The polynomial
\[
 \|P_A^\lambda x\|^2-a^2u_A(x)^2
\]
is nonzero at $m_A$ and vanishes on every pure marginal, contradicting \eqref{eq:quadratic17}. This establishes (2) and finishes the geometric proof.
\end{proof}

\subsection{Consequences of failure}\label{cor:components17}
Assume from now until the end of Section~\ref{sec:align23} that the geometric or closed-cone conclusion fails.
Both conditions of Theorem~\ref{thm:trans17} fail. Hence $\dim F_X\ge2$ for nontrivial $X$, and $P_{XY}^0=P_X^0\otimes P_Y^0$ by the local Lie algebra decomposition. The projection $P_X^0$ is constant on each pure component since $R_X^0\subseteq K_X^0$. Its projected pure vectors span $F_X$, so their convex hull is a polytope since a compact Lie group has finitely many components.
Write $F_X$ and $P_X^0$ for the fixed space and Haar projection of $K_X^0$ as above. On $F_X$ put
\begin{equation}\label{eq:projected18}
 \Delta_X^0=P_X^0\Omega_X,\qquad
 H_X=\overline{\{b|_{F_X}: b\in\widehat E_X\}},\qquad
 B_X=\{x\in H_X^*:u_X(x)=1\}.
\end{equation}

The projected vertices are exactly images of pure states, by the equal-length argument above. Products of vertices are vertices. Projected tests span and condition positively. Indeed a joint projected state is also a physical state fixed by both local projections, so contraction by a restricted physical effect stays in the projected cone on the other side. Take positive multiples and limits. For $a\in H_X$ also $aP_X^0\in\widehat E_X$ by composition with the Haar average in $\mathcal Q$. The restricted physical binary tests and their complements suffice for spanning. The projected marginals of joint vertices are dense by applying $P_X^0$ to the original approximations. Explicitly, for a projected target $x$ fix a lift $\rho$ and apply $\mathsf D$ to it. If $\psi_i$ is pure on $XY_i$ with marginal tending to $\rho$, then
\[
  (\id\otimes u_{Y_i})P^0_{XY_i}\psi_i
       = P^0_X(\id\otimes u_{Y_i})\psi_i\longrightarrow x.
\]
Only the map on the fixed retained register enters the convergence estimate. This assertion concerns a union of sets of marginals.
Throughout this subsection assume $\LT$, pure transitivity of the reversible closures and dense existence. Suppose the geometric or conic conclusion of Theorem~\ref{thm:trans17} fails. Use the fixed spaces, projections and Casimir operators of its proof. For a vertex $p$ of $\Delta_X^0=P_X^0\Omega_X$ write
\[
 C_X(p)=\{x\in\Omega_X:P_X^0 x=p\}.
\]
This is a face. Its pure states are precisely the original pure states over $p$.

\begin{lemma}[The face over a product vertex]\label{lem:fibre19}
For any two projected vertices $p,q$,
\[
 C_{AB}(p\otimes q)=
 \operatorname{conv}\{a\otimes b:a\in C_A(p),\ b\in C_B(q)\}.
\]
In particular every pure state over a product vertex is a product. All the faces over vertices of $\Delta_{AB}^0$ are affinely isomorphic to this one.
\end{lemma}
\begin{proof}
The projection factors, and $p\otimes q$ is a vertex by taking products of pure lifts. Reversible transitivity and commutation with the projection give the isomorphisms. Take a pure $\psi$ in the indicated face. Its marginals belong to the two local faces. All products of points of the two faces belong to the joint face.

Write $P_X^{\le t}$ for the sum of eigenspace projections of $\mathcal D_X$ for eigenvalues at most $t$. The projection of any pure state is extreme in $P_X^{\le t}\Omega_X$, since these projected points form a transitive orbit of common length in an invariant metric. We prove inductively that the projections of $\psi_A,\psi_B$ are extreme in the images of their respective local faces. At zero these images are singletons. Increase $t$ through the ordered union of the positive spectra of $\mathcal D_A,\mathcal D_B$.

Fix the earlier local projections at their values for $\psi$ and allow any joint state $z$ in the face with these values. Each conditional local state lies in the corresponding face, since the marginal lies there. By extremality of the earlier projections all normalized conditionals have the same earlier projection as the marginal. Thus, by physical effect separation,
\[
 (P_A^{<t}\otimes I)z=P_A^{<t}\psi_A\otimes z_B,\qquad
 (I\otimes P_B^{<t})z=z_A\otimes P_B^{<t}\psi_B .
\]
Since the joint eigenvalues add, $P_{AB}^{\le t}z$ has fixed terms from pairs of earlier modes and just two variable terms
\[
 (P_A^t z_A)\otimes q+p\otimes(P_B^t z_B).
\]
The two entries vary independently, by taking products, and can be recovered by marginalization. Indeed every positive mode is killed by the unit, and if $\alpha,\beta>0$ with $\alpha+\beta\le t$ then both modes are strictly earlier. All their joint terms are fixed by the two conditional identities, even for coincident sums of eigenvalues. Extremality of $P_{AB}^{\le t}\psi$ gives extremality of both entries with the earlier projections fixed. As the latter are already extreme, this proves the induction. At the end both marginals are pure, so Lemma~\ref{lem:pad} proves the assertion.
\end{proof}
\subsection{A single square and one fixed endpoint}\label{sec:edge20}

Fix any system $D$ carrying a binary test $(u_D-e,e)$ and pure flags $b,c$ with $e(b)=0$, $e(c)=1$. Such flags exist by taking pure constituents of two perfectly distinguishable states. All faces here are faces of normalized bases. The smallest face containing two states is the face of their midpoint. Use $xy$ for $x\otimes y$ when the systems are clear. Say that a pair $x,y$ has a third pure state in its face if some pure $z\ne x,y$ satisfies $z\leq s(x+y)$ for a finite $s>0$. Equivalently, $[x,y]$ is not a face when $x,y$ are distinct pure states. This follows by decomposing states of the generated face into pure states.

\begin{lemma}[A distinguishable segment]\label{thm:singleedge20}
In the failure case there is a pure $x\ne b$ for which $bb,xc$ span a segment face on the original $DD$.
\end{lemma}
\begin{proof}
We will choose $x_0=b,x_1=x$ and $a_i\in\widehat E_D$ with $a_i(x_j)=\delta_{ij}$. Set $f_0=b,f_1=c$. For a pure state $z$ in the face generated by $x_0 f_0,x_1 f_1$, conditioning on the second system by the flag test gives substates $t_i x_i$, with $t_i\ge0$ and $t_0+t_1=1$, by domination. If only $t_i$ is nonzero then $z=x_i v$ by Lemma~\ref{lem:pad}. Applying $a_i$ on the first system to the domination gives $v\le s f_i$, so $z=x_i f_i$. We exclude $t_0t_1>0$ in both cases below.

\emph{A zero on the projected base.}
Put $p=P_D^0 b$. Suppose $e(p)=0$. The restriction of $e$ is nonzero because it is positive at the internal invariant state. Choose a neighbor $q$ of $p$ with $e(q)>0$ in $\Delta_D^0$. Such a neighbor exists because the incident edge directions generate the tangent cone of a polytope at a vertex. Choose a pure lift $x\in P_D$ with $P_D^0 x=q$. There are $d_i\in H_D$ taking values $(1,0)$ and $(0,1)$ on $(p,q)$, respectively. Indeed, the spans of the tests vanishing at these two vertices have equal dimension by transitivity. The restriction of $e$ belongs to the first span and not the second. Thus a test vanishing at $q$ must be positive at $p$. Rescale and take $a_i=d_iP_D^0$.

The projected joint vertex $w=P_{DD}^0z$ would have first marginal $t_0p+t_1q$. Every conditional on the first system obtained by a physical outcome on the second is in the cone over the edge $[p,q]$, by domination by this marginal. Separation gives $w=p\otimes v_0+q\otimes v_1$. Contraction with $d_i$ shows $v_i\in\R_+\Delta_D^0$ of mass $t_i$. This contradicts extremality of $w$ since products of projected states belong to the projected joint base.

\emph{A positive value on the projected base.}
Suppose $e(p)>0$. Since $P_D^0$ averages $K_D^0$, some $k\in K_D^0$ has $e(kb)>0$ and $e(k^{-1}b)>0$. Indeed the positive average gives some $k_0$ of positive value. A connected matrix Lie group is generated by any identity neighbourhood, since the subgroup generated is open with open cosets. Local exponential coordinates \cite[Theorem~7.5]{etingoflie17} thus give $k_0=\prod_i\exp X_i$. Use the analytic path
\[
 k(t)=\Big(\prod_i\exp(t(1+t)X_i/2)\Big)
       \Big(\prod_i^{\rm reverse}\exp(t(1-t)X_i/2)\Big).
\]
At $1,-1$ this gives $k_0,k_0^{-1}$ respectively. The two nonnegative analytic functions $e(k(t)b)$ and $e(k(t)^{-1}b)$ are therefore each nonzero somewhere. Their zeros are isolated, so both are positive at some common parameter. Take $x=kb$ and use positive multiples of $e k^{-1}$ and $e$ for $a_0,a_1$. These are in $\widehat E_D$ by composition in the closed rescaled cones.

Now both first labels project to $p$. The projected vertex $w$ has first marginal $p$, so $w=p\otimes r$ by conditioning and separation on the projected spaces. Its extremality forces $r$ to be a vertex. Lemma~\ref{lem:fibre19} then forces $z$ itself to be a product. A product cannot have two nonzero flag conditionals proportional to distinct pure states. This use of Lemma~\ref{lem:fibre19} only needs the factorization of the Haar projections, the additive Casimir and transitivity, all established under \eqref{eq:quadratic17}. In particular it uses no localization or finite generating list.

\end{proof}
\section{Product metrics and joint dependence}
Consider the failure alternative of Theorem~\ref{thm:trans17} under $\LT$, dense existence and pure transitivity of the reversible closures. Work on the projected spaces $F_A$ and their bases $\Delta_A^0$, writing $G_A$ for the induced finite groups. Products of vertices are vertices, and pure marginals in these projected systems are dense. Split each row space into the unit line and the rows of mean zero. A row has a joint term on two specified slots if its projection onto the two mean-zero factors, with no restriction on other factors, is nonzero.

\paragraph{Which group acts on the projection?}\label{sec:induced24}
In arguments on the projected spaces $G_A$ denotes the image $R_A|_{F_A}$, where $F_A=\operatorname{im} P_A^0$. This local notation is distinct from the full group of rescaled order isomorphisms used in the Lie algebra argument. Since $R_A\subseteq K_A$ normalizes $K_A^0$, it commutes with the Haar projection. Averaging over $R_A^0$ also gives $P_A^0$, by equality of pure orbits and uniqueness of their invariant probabilities. The groups themselves need not coincide. The image is finite since it permutes a finite spanning vertex set. The dense physical reversible subgroup therefore maps onto it. For each $g\in G_A$ choose such a physical lift $r$. A projected row $h$ satisfies
\[
                   (hg)P_A^0=(hP_A^0)r .
\]
Thus a physical coefficient bound on its lift survives every projected reversible pullback. No physical implementation of the Haar projection or of every member of $K_A$ is required.

\subsection{One invariant inner product compatible with all tensor powers}\label{sec:metricprod19}
Use a collection of elementary letters and their tensor words. We assume local tomography, transitivity of compact groups $R_X$ on pure states, product purity, and closure of the group actions under placement and permutations of wires. Use closed cones of positive tests which span the dual, are invariant under these groups, contain the unit, and condition joint states to positive local vectors. For the original systems one may take the closed cones of rescaled physical effects. On the projected systems in the failure case use $H_X$ and the induced reversible actions. Write $n_X$ for the dimension of the space under consideration, $S_X$ for the second moment of the invariant pure-state probability, $m_X$ for its mean, and $M_X=S_X^{-1}/n_X$. We represent a test by a column $f$, with value $f^{\mathsf T}x$. For a matrix inequality $\succeq$ the difference is positive semidefinite.

\begin{theorem}[Multiplicative invariant lengths]\label{thm:metricprod19}
There are real positive definite matrices $Q_a$ on the letters such that for every word $X$ the product $Q_X=\bigotimes_{a\in X}Q_a$, with repetitions, satisfies
\begin{equation}\label{eq:metricprod19}
 g^{\mathsf T}Q_Xg=Q_X\quad(g\in R_X),\qquad
 p^{\mathsf T}Q_X p=1\quad(p\in P_X).
\end{equation}
For every nonzero test $f$ in the indicated cone one can simultaneously require
\begin{equation}\label{eq:metricbound19}
 f^{\mathsf T}Q_X^{-1} f\le n_X f^{\mathsf T} S_X f .
\end{equation}
In particular $1/n_X\le\|m_X\|_{Q_X}^2\le1$. The metric gives norm at most one to each normalized state, with equality exactly for pure states. No density or comparison is needed.
\end{theorem}
\begin{proof}
\emph{A uniform inequality before taking any limit.}
For $J=f^{\mathsf T}\otimes I_Y$, one has
\[
 JS_{XY}J^{\mathsf T}\preceq (f^{\mathsf T}S_X f)S_Y,\qquad
 M_{XY}\succeq
 \frac{ff^{\mathsf T}}{n_X f^{\mathsf T}S_X f}\otimes M_Y .
\]
Indeed on a joint pure input $r$, the conditional $Jr$ has mass $f^{\mathsf T}r_X$. Twirling its outer product over $R_Y$ gives an upper bound $(f^{\mathsf T}r_X)^2S_Y$ by a pure-state decomposition and convexity. The expectation of the squared mass is at most $f^{\mathsf T} S_X f$ by the same argument on $X$, since the marginal distribution is locally invariant. The operator norm of $S_Y^{-1/2}JS_{XY}^{1/2}$ then gives the second inequality. The estimate is uniform in $Y$. Indeed $M_X$ gives each pure state squared length one by transitivity and $\Tr M_X S_X=1$.

\emph{Taking compatible averages.}
First take finitely many letters. Choose coordinates on each one in which $S_a=I$. The trace of $M_Z$ in these product coordinates equals one for every word $Z$. Indeed $M_Z$ assigns squared length one to each pure product, and the second moment of independently sampled local pure states is the identity. We can therefore regard $M_Z$ simply as a real positive matrix of trace one on the complexification of the coordinate space. This is an auxiliary use of matrices, independent of the operational cones.

For each vector of counts $N=(N_a)_a$ use $M_N$ on the corresponding word. For $k\le N$ let $M_{N:k}$ be its partial trace keeping $k_a$ slots of each letter. The choice is immaterial up to reordering. The following partial traces use a product coordinate basis. A placed gate on the retained slots acts by congruence on the reduced matrix, since its two factors pull outside the trace over the other slots. Orthogonality of a general joint gate in these coordinates is not needed. Average $M_{N:k}$ over all $N_a$ independently uniform in $\{l,\ldots,2l\}$ and pass to a common convergent subsequence as $l\to\infty$, for all fixed $k$. Denote the limiting matrices by $Z_k$. They are permutation invariant within each letter and consistent under partial traces. Each $Z_k$ is invariant by congruence under $R_k$, since its actions lift. For words $X,Y$ of counts $j,k$, respectively, the preceding inequality gives
\begin{equation}\label{eq:shift19}
 Z_{j+k}\succeq
 \frac{ff^{\mathsf T}}{n_X f^{\mathsf T}S_X f}\otimes Z_k .
\end{equation}
In fact before averaging the right side contains $M_{N-j:k}$. Translating the averaging box by the fixed $j$ costs $o(1)$ in total variation and all traced matrices have trace norm one. This is the reason for averaging the total counts. Matrix traces here are Euclidean traces in the coordinates whitened on the individual letters. No simultaneous whitening on composite words has been assumed.

\emph{Extracting product forms.}
There is a probability measure $\nu$ on tuples of Hermitian positive trace-one matrices $B_a$ such that, writing $B_X$ for their tensor product,
\begin{equation}\label{eq:exchange19}
 Z_j=\int B_X\,d\nu(B).
\end{equation}
For completeness we give the several-letter version of the informationally complete measurement argument for the quantum de Finetti representation \cite{cfs19}. Use on each complex coordinate space a positive operator measurement forming a real basis of Hermitian matrices. These exist by adding small traceless perturbations to a uniform readout, with the perturbations spanning and summing to zero. Reading the $Z_k$ gives consistent laws invariant under separate permutations. Take a subsequential weak limit of the joint empirical frequency vectors as all counts diverge. Conditional on the frequencies, the ordered records of fixed sizes are obtained by uniform sampling without replacement separately for each letter. Replacing these samples by independent draws changes their law by at most the sum of the collision probabilities, tending to zero. Thus the fixed laws are mixtures of products of the limiting frequencies.

Invert each measurement basis to obtain trace-one Hermitian matrices $B_a$ from these frequencies. Product measurements span, giving \eqref{eq:exchange19}. Positivity of the $B_a$ follows by adding a single arbitrary rank-one test in a reserved slot. The integral of its value on $B_a$ times every monomial of the other readout probabilities is nonnegative. Nonnegative continuous functions of the frequency vectors are uniformly approximable by positive combinations of such monomials, by taking their expectations at the frequencies of independent samples of increasing sizes. Thus the tested value is nonnegative on the support, by continuity. This also explains why the complexification was used. For example, two nonzero real skew matrices have a nonzero symmetric tensor product orthogonal to all products of real symmetric matrices. Real symmetric measurements alone need not span the symmetric matrices on the joint space.

Now apply \eqref{eq:shift19} with arbitrary additional measured slots and take matrix elements on the retained word $X$. The same monomial argument shows, at every support point,
\[
 B_X\succeq \frac{ff^{\mathsf T}}{n_X f^{\mathsf T}S_X f}.
\]
Likewise $g^*B_Xg=B_X$ by applying congruence invariance on $X$ with additional measured slots. The tests span, so every $B_a$ is positive definite. The argument gives conditions on the entire support for each test and group element, with no countability restriction on them.

\emph{Returning to real metrics.}
Fix a support point. The matrix $B_X$ need not itself be real. For positive definite matrices put
\[
 B\# C=B^{1/2}(B^{-1/2}CB^{-1/2})^{1/2}B^{1/2}.
\]
This is the unique positive solution $D$ of $DB^{-1}D=C$. The equation gives symmetry in $B,C$, covariance under simultaneous invertible congruence and compatibility with tensor products. Therefore $D_X=B_X\#\overline{B_X}$ is real, invariant and multiplicative. The same lower bound holds for $D_X$. Indeed, writing $v=f/\sqrt{n_X f^{\mathsf T}S_X f}$, the two bounds are $v^*B_X^{-1}v,v^*\overline{B_X}^{-1}v\le1$. Inversion commutes with $\#$ by the defining equation. The inequality $B\# C\preceq(B+C)/2$ follows from $\sqrt t\le(1+t)/2$ by diagonalization and congruence. Applying it to the inverses gives $v^*D_X^{-1}v\le1$.

Each local $D_a$ has trace at most one by the same arithmetic mean bound. Divide it by its trace. These divisions preserve invariance and the lower bounds. In our coordinates the resulting $Q_a$ gives mean squared length one to the pure states since $S_a=I$. Products have the same property on independent pure inputs, hence on all pure states by transitivity. The bound for $m_X$ follows by taking $f=u_X$ and using $Q_Xm_X=\|m_X\|_{Q_X}^2u_X$, by averaging and uniqueness of the invariant functional up to scale. Strict convexity of the squared norm gives the equality assertion for states.

Finally, for any number of letters the local choices have compact ranges. In the whitened coordinates they have trace one, and the lower bounds from a basis of tests keep them uniformly positive definite on each fixed letter. The constraints on any finite list of words have just been realized on the union of their letters. Compactness of the product of the local ranges and the finite intersection property finish the proof.
\end{proof}

For simultaneous choices take all named types as letters. The swap of a named composite with its constituent word preserves the total metric, so the two forms are proportional by comparing simple tensors of bilinear forms. Their pure product lengths agree, fixing the scalar. Rescale each metric to make its mean have length one. This is multiplicative by factorization of means. The unit row is then the metric dual of the mean by transitivity. From here on a row means a linear functional, possibly complex after complexification.
\subsection{Activating two positions}
\begin{theorem}[Joint dependence on copies of the initial system]\label{thm:spread21}
For any nontrivial $X$ and any nonconstant real row $f$ on $F_X$ there are a system $B$ and an element $g\in G_{XXB}$ such that $(f\otimes u_{XB})g$ has a joint term on both copies of $X$. For each fixed $X$ a finite list of such actions suffices for all $f$. There is no assumption that all available systems can be generated by finitely many types.
\end{theorem}
\begin{proof}
Let $E\subset F_X^*$ consist of the rows with no such joint term under any action or padding. It is a linear subspace containing the unit and stable under $G_X$. If $f\in E$, any slice of $(f\otimes u_Y)g$ retaining the $X$ position belongs to $E$. Indeed, a further action on that position with fresh registers commutes with contraction of the other original slots. A joint term detected on the slice would already occur before this contraction.

Fix $Y$. Suppress the inclusion of $Y$ rows by the unit on $X$, and define
\[
 K=\{k\in F_Y^*:(u_X\otimes k)h\in u_X\otimes F_Y^*
                         \text{ for every }h\in G_{XY}\}.
\]
Then $u_X\otimes K$ is invariant. Write $E_0$ for the mean-zero part of $E$. The span $L$ of all pullbacks of $E\otimes u_Y$ satisfies
\[
                L\subset E_0\otimes K+u_X\otimes F_Y^* .
\]
In fact expansion in a basis of $E_0$ and the unit is possible by the slice property. If a coefficient on $Y$ paired with a basis row of $E_0$ lay outside $K$, an action on $Y$ and a fresh $X$ would produce a term depending jointly on the two copies. Linear independence of the basis rows forbids cancellation of that term.

\emph{Conditioning on a fixed restriction.}
For a subspace of rows, restriction of a state means the list of its evaluations on those rows. Fix a vertex $\lambda$ of the restriction of $\Delta_Y^0$ to $K$, and take the nonempty face of the joint base where the $Y$ restriction equals $\lambda$. On this face all $a\otimes k$ with $k\in K$ have value $a(z_X)\lambda(k)$. Indeed conditioning by a binary test on $X$ gives two substates of $Y$ whose restrictions add to $\lambda$. Each must be proportional to $\lambda$, and the tests span.

Hence on the face each $L$ evaluation is the sum of a linear functional of the $X$ restriction to $E$ and one of the $Y$ marginal. Since $L$ contains $E\otimes u_Y$, its joint image is affinely a Cartesian product. To see this explicitly, keep a basis of the $E$ evaluations as the first coordinates. Subtract suitable combinations of these from every remaining coordinate to leave functions of $z_Y$ alone. All combinations of the two coordinate groups occur by preparing products. In particular every vertex of this image has first coordinate a vertex of $\Delta_X^0$ restricted to $E$.

Choose a joint vertex mapping to such an image vertex. Under any element of $G_{XY}$ the face is sent onto a face of the same kind, since $u_X\otimes K$ is invariant and the action on its normalized image is an automorphism. The $L$ image vertex also goes to an image vertex, by invariance of $L$. Transitivity now says that every joint vertex has first restriction a vertex of the same fixed projected base on $E$. This holds for every $Y$. Density is impossible in a nontrivial polytope if only its finitely many vertices occur. Thus $E$ is the unit line. Nonvanishing of a joint term is open in the projective space of rows modulo the unit. Compactness gives the finite list.
\end{proof}

\section{A finite-dimensional obstruction}\label{sec:finite}
We separate the representation argument from the use of purification. This permits its application to faces on which the original density hypothesis may be unavailable.

\paragraph{Data for a single letter.}
Here $X$ denotes a letter with real space $F_X$ of dimension $d>1$. Its powers have the full tensor spaces, spanning normalized polytopes, product units, products of vertices that are vertices, and consistent marginals. Finite orthogonal groups $G_n$ act transitively on vertices and contain all placements of smaller groups and all slot permutations. The metric is a product and the one-slot unit is dual to the unit-length mean $m$. There are spanning binary tests with positive conditionals on every complement. Use the closed cones of projected operations generated by these tests, preparations, group actions, discarding and identities under positive combinations, composition and tensor product. Require these operations to preserve positivity with all remaining slots. Write $\Delta^0_{X^n}$ for the normalized polytope on $n$ slots and $u_X$ for the one-slot unit. These are the only operational requirements in Sections~\ref{sec:finite}--\ref{sec:linear}.

A real subspace $E$ containing $m$ is admissible if $E^{\otimes n}$ is invariant under $G_n$ for all $n$. Minimal means minimal by inclusion among such spaces of dimension greater than one. They exist by finite dimensionality. Write $Q_E$ for orthogonal projection onto $E$. A padded pullback of a row $f$ is $(f\otimes u_X^{\otimes(n-1)})g$ for $g\in G_n$. A product row is a simple tensor of individual rows.

\begin{theorem}[Obstruction on one letter]\label{thm:close23}
For these data the following two conditions are incompatible.
\begin{enumerate}
\item No nonconstant complex row has only product padded pullbacks.
\item For a minimal real admissible $E$, the image of the normalized base under $Q_E^{\otimes k}$ has more than $(\dim E)^k$ vertices for some fixed $k$.
\end{enumerate}
\end{theorem}
In Sections~\ref{sec:finite}--\ref{sec:linear} we argue conditionally, using only the data just specified. Assume condition (1) throughout. Fix a witness $(E_*,k_*)$ to (2). Up to and including Theorem~\ref{thm:detpadding22} the arguments valid for an arbitrary minimal space do not need (2). From Section~\ref{sec:elementaryperm25} through the sign contradiction we take $E=E_*$ and $k=k_*$ whenever the excess vertex count is invoked. We need no assertion that all minimal spaces witness (2).

\subsection{Additive rows and the mean projection}\label{sec:center21}
A centred row vanishes at $m$. An additive centred row on several slots is a sum of single centred rows padded by units. Suppose a nonzero centred real row has only additive pullbacks. Among all such rows minimize the width (maximum minus minimum on the base) divided by Euclidean norm. The minimum $b>0$ exists on the closed unit section by spanning. Each nonzero summand of any pullback has the same additive property by applying a further action with fresh slots and contracting the others at the mean. Widths add since product inputs attain simultaneous maxima and minima. Norm squares add by orthogonality. Thus for a minimizer $f$ with summands $f_i$ we have $b\|f\|\ge b\sum_i\|f_i\|$ and $\|f\|^2=\sum_i\|f_i\|^2$. Only one summand can remain. This contradicts the first condition. Taking real or imaginary parts deals with complex additive rows.

Put $V=F_X\otimes_\R\C$, $P=mu_X$. Consider
\[
 \mathcal Z=\{[T]\in\mathbb P(\operatorname{End}V):
       [T^{\otimes n},g]=0\ \text{for all } n\ge1,\ g\in G_n\}.
\]
Here $[T]$ denotes a nonzero matrix up to nonzero complex scalars, and $[A,g]=Ag-gA$. Both $[I]$ and $[P]$ belong to $\mathcal Z$. Its equations have a finite defining subfamily by the Hilbert basis theorem \cite[Theorem~12.11]{null20}. This does not give an a priori cutoff on the required powers.

The point $[P]$ is isolated. Otherwise choose representatives of distinct approaching points fixing $m$, possible by commutation with the one-slot average $P$. Normalize their differences from $P$ to unit length and pass to a subsequential limit.
The resulting tangent $H$ commutes with $G_1$. Since averaging $G_1$ gives $P$, subtracting a multiple of $P$ allows $Hm=0$ and $u_XH=0$. The derivative
\[
 D_n=\sum_{i=1}^n P^{\otimes(i-1)}\otimes H\otimes P^{\otimes(n-i)}
\]
commutes with $G_n$. If $H\ne0$, a nonzero row $a$ in its row space has mean zero. For every $n$, $a\otimes u_X^{\otimes(n-1)}$ lies in the row space of $D_n$, as seen by contracting the other output slots by $u_X$. Its pullbacks stay in that row space, hence are sums of single-slot mean-zero rows extended by units. At least one of the real and imaginary parts of $a$ is nonzero and has the same property. The width minimization above excludes precisely such a row. This contradiction proves isolation.

\subsection{Orbit growth from product minors}
\begin{lemma}[Orbit growth]\label{thm:log20}
The orbit size of each fixed nonconstant row padded to $n$ slots is at least $\exp(c n\log n)$ for some $c>0$ and all sufficiently large $n$. The same holds for a row on any fixed number of slots.
\end{lemma}
\begin{proof}
Use the projected single-letter row space $E$, of real dimension $d$, with basis $e_0=u_X,e_1,\ldots,e_{d-1}$ and dual coordinates $x_i$. A placement of a single input row with unit padding followed by a reversible action is an injection
$J:E\longrightarrow E^{\otimes k}$. We use three observations. The first turns product structure into polynomial identities, the second supplies independent permutations, and the third applies both to a single coefficient.

\emph{Finitely many tests for a product direction.}

By the first condition of Theorem~\ref{thm:close23} the only complex rows passing all product tests are multiples of the unit.
Take the ideal generated by the two-by-two minors of all one-slot flattenings of $Jz$ for all $J$. Its complex zero set is precisely $\C e_0$. By Hilbert's Nullstellensatz \cite[Theorem~12.15]{null20} some positive power of each $x_i$, $i>0$, belongs to the ideal. Fix finitely many maps $J_j$ sufficient for these memberships, include the identity, and denote their output lengths by $k_j$. Choose $q>d$, $q\ge4$, larger than the sum of the exponents used. Every monomial of degree $q$ in $x_1,\ldots,x_{d-1}$ is then a sum of the chosen minors times homogeneous polynomials of degree $q-2$.

Suppose a symmetric tensor $B\in E^{\otimes q}$ has the property that each $J_j^{\otimes q}B$, viewed as $q$ rows of $k_j$ slots, is invariant under permuting the $q$ slots within any one column independently. Then every coefficient of $B$ with all indices nonzero vanishes. Indeed contract two rows of $J_j^{\otimes q}B$ against two coordinate functionals, and subtract the contraction obtained by interchanging their indices in one column. The difference is zero and implements the corresponding minor on two copies. Any remaining $q-2$ linear functionals can be pulled back from the output since $J_j$ is injective. Symmetry makes these contractions the usual pairing of homogeneous polynomials with symmetric tensors. The ideal membership just proved gives the claim.

\emph{A large subgroup of a permutation group.}
For fixed $q\ge3$ and $\eta>0$ sufficiently small, a subgroup $H\le S_t$ of index at most $(t!)^\eta$ contains the alternating group supported on some $q$ positions, for all sufficiently large $t$. To see this, put $s=\lfloor t/q\rfloor$. For an $s$-set $A$, the subgroup $H\cap S_A$ of permutations supported on $A$ has index at most $(t!)^\eta$ in $S_A$. It fixes at most $2\eta t$ points of $A$ in common for large $t$. Otherwise its index is at least the product of the first $\lceil 2\eta t\rceil$ factors of $s!$, exceeding $(t!)^\eta$ when $\eta<1/(4q)$. Choose $q-1$ such sets meeting pairwise in just one common point $i$, and relabel uniformly at random. Conditional on each set, $i$ is uniform there, so the union bound gives a choice where all the corresponding subgroups move $i$, taking $\eta<1/(4q^2)$. Choose one such mover $h_j$ per set. Their pairwise commutators are three-cycles on $i,h_j i,h_l i$. They generate the alternating group on the $q$ indicated points, since every three-cycle away from $i$ is a product of two three-cycles through $i$.

\emph{Many independently permutable slots.}
A nonconstant real one-letter row has some pullback with a nonzero coefficient involving at least two nonzero indices. Otherwise subtracting its invariant mean would give a nonzero additive row of the kind excluded above. By openness of each nonvanishing test, compactness modulo the unit gives a uniform bound $K\ge1$ on the necessary fresh slots. Starting from one fixed nonconstant row $f$, after at most $t-1$ steps we can obtain a pullback $F$ on at most $1+K(t-1)$ slots with at least one nonzero coefficient having at least $t$ nonzero indices. At each step retain one of its nonzero-index positions and fix all other indices at the chosen coefficient. The resulting one-letter row is nonconstant. Applying the indicated action to that position and fresh slots increases the number of simultaneous nonzero indices by at least one. Fixing the other indices commutes with this action, so no coefficient from a different slice enters the calculation.

Mark $t$ of these positions. For each $j$ apply $J_j$ to all marked positions independently, leaving the other positions untouched. All resulting rows $F_j$ belong, after padding, to the orbit of $f\otimes u_X^{\otimes(n-1)}$ whenever $n\ge (K+\max_j k_j)t$. Write $P_n$ for this orbit size. For every $j$ and every one of its $k_j$ columns, the subgroup of $S_t$ whose permutations of that column alone fix $F_j$ has index at most $P_n$. Their intersection has index at most $P_n^{\sum_j k_j}$.

If this last bound were at most $(t!)^\eta$, all these column actions would contain the same alternating group on $q$ marked positions. Invariance there implies full symmetry in each column, since the difference from an odd translate would be alternating in $q>d$ slots and therefore zero. Fix all positions of $F$ outside these $q$ at the original chosen coefficient. This gives a symmetric tensor $B$ by the identity map in our list. Its transformed versions have the required column symmetries, since one can contract the other transformed rows using left inverses of the $J_j$. Yet $B$ has a nonzero coefficient with all $q$ indices nonzero, a contradiction.

Thus taking $t=\lfloor n/(K+\max_j k_j)\rfloor$ gives $\log P_n\ge c n\log n$ for some $c>0$ and all large $n$.
For a complex row use a nonconstant real or imaginary part. For a row on several slots, contract all but one slot at product inputs giving a nonconstant slice. Such a slice exists since product inputs span and one can change one factor at a time. Acting on that position and fresh slots gives distinct full translates whenever the slices differ.
\end{proof}

\section{Entropy and the finite commutation group}\label{sec:entropy}
\subsection{An entropy maximum for closed contractions}\label{sec:tilt22}

Use orthonormal product coordinates. All matrix entropy and exchangeability arguments below apply to auxiliary matrices on these coordinate spaces. The physical cones are the polytopal cones of Section~\ref{sec:finite}.
For powers $A,B$ of $X$, a positive projected preparation $z$ on $AB$ and a positive projected test $h$ there, write
\[
            T(z,h)=\operatorname{Tr}_B(zh):F_A\to F_A ,
\]
where $zh$ is the outer product and the trace is a matrix partial trace. This is a projected operation. Prepare $z$, apply $h$ to the input and the $B$ side of $z$, and retain the $A$ side. Denote by $\mathcal T_A$ the closed convex cone generated by these maps for arbitrary auxiliary powers $B$, including the trivial power. It is closed under tensor products and reversible conjugations. A matrix partial trace over any slots of $A$ leaves a member of the corresponding cone, by moving those slots into $B$. More generally, if $A=A_1A_2$ and $L$ is a generated operation on $A_2$, then
\[
 \Tr_{A_2}\!\left[T(z,h)(I\otimes L)\right]
 =\Tr_{A_2B}\!\left[\big((I\otimes L\otimes I_B)z\big)h\right]\in\mathcal T_{A_1}.
\]
The equality is cyclicity on the traced slots. The inclusion uses positivity with the untouched systems. It extends by linearity and limits in fixed matrix spaces. This establishes the contraction rule before its use in the entropy argument.

\begin{theorem}[Physical contractions and an additive obstruction]\label{thm:tilt22}
For every minimal $E$ one has $Q_E\in\mathcal T_X$. More generally either $I\in\mathcal T_X$ or there is a nonzero real positive semidefinite $H$ such that
\[
       Hm=0,\qquad [H^{[n]},g]=0\quad(g\in G_n,\ n\ge1),
       \qquad e^{-H}\in\mathcal T_X.
\]
Here $H^{[n]}$ is the sum of the $n$ placements of $H$. Its one-slot kernel $\ker H$ in the latter case is a proper admissible subspace of dimension greater than one. In particular if $\mathcal Z$ is finite then $I\in\mathcal T_X$.
\end{theorem}
\begin{proof}
Fix any real admissible $E$ of dimension $r>1$. Among positive semidefinite real symmetric matrices $W\in\mathcal T_X$ of trace one and range in $E$, maximize the ordinary matrix entropy $-\operatorname{Tr}(W\log W)$, with $0\log0=0$. There is a feasible point strictly positive on $E$, namely
\[
              W_0=(P+\epsilon Q_E)/(1+\epsilon r)
\]
for small $\epsilon>0$. Indeed $m$ and $u_X$ are interior to the respective preparation and test cones, the latter by spanning binary tests and their complements. Express each as a sum of a finite spanning family in its cone. Their outer products span all matrices and sum to $P$, which is therefore interior to $\mathcal T_X$. Compactness and strict concavity give a unique maximizer $W$, strictly positive on $E$. Otherwise mixing in weight $s$ of $W_0$ increases the entropy by a positive term of order $s\log(1/s)$ from the vanishing eigenvalues with at most order $s$ loss on the other eigenvalues, by the eigenvalue bounds for a positive definite perturbation on $E$.

For $g\in G_n$, each one-slot matrix reduction of $Y=g W^{\otimes n} g^{\mathsf T}$ is feasible. Indeed tensoring, conjugation and the preceding contraction with identities give membership in $\mathcal T_X$. Admissibility gives support in $E$ on every slot, and ordinary matrix reduction preserves positivity and trace. The entropy of $Y$ is $n$ times the maximum, so subadditivity forces every reduction to be $W$ and $Y=W^{\otimes n}$. For clarity, subadditivity with its equality condition follows by taking the relative entropy of $Y$ against the product of its reductions on $E^{\otimes n}$. Both are positive definite there. Nonnegativity and equality only for identical matrices follow by applying $a\log(a/b)-a+b\ge0$ to their eigenvalues with weights the squared overlaps of the respective eigenbases. The same argument against a mixture gives the strict concavity used above.

Commutation with $G_1$ gives $Wm=\lambda m$ with $\lambda>0$. By symmetry $U=W/\lambda$ preserves normalization. It is a projected operation so its powers are bounded on the spanning projected base. Thus its spectrum lies in $[0,1]$. The orthogonal projection onto its $1$-eigenspace is the limit of these powers and is admissible in the sense that its range is admissible. This projection cannot be $P$. Indeed $[U^j]\in\mathcal Z$ and $[P]$ is isolated by the tangent argument in Section~\ref{sec:center21}, whereas $U^j$ has rank $r>1$ for every $j$. For minimal $E$ this forces $U=Q_E$. For $E=F_X$ either $U=I$ or $H=-\log U$ has all the asserted properties since $H^{[n]}=-\log(U^{\otimes n})$. In the latter case the points $[U^j]$ are all distinct.
\end{proof}

\paragraph{Contraction identity.}
For $S:C A\to D A$ a projected operation and $T=T(z,h)$ on $A$, prepare $z$ on $AB$, apply $S$ on $C A$ and test its $A$ output with $B$ using $h$. This gives the projected operation
\[
          R_{ji}=\sum_{a,b}S_{jb,ia}T_{ab}.
\]

The formula persists for $T\in\mathcal T_A$ by conic combination and closure. In particular taking $T=Q_E^{\otimes k}$ contracts matching input and output positions over $E$. It needs no assumption that arbitrary wires may be fed backwards.
\paragraph{A trace bound.}
For a positive endomorphism $T$ on $l$ slots average its conjugates over $G_l$. The average has the same trace and its unit pullback equals $(uTm^{\otimes l})u$ by transitivity, with $u$ the joint unit. A zero coefficient forces $T=0$ by internality. Otherwise dividing by the coefficient gives a base-preserving map with bounded powers. Its spectral radius is at most one. Thus $\Tr T\le d^l uTm^{\otimes l}$.
\subsection{Finiteness on a minimal real subspace}\label{sec:additive22}

Continue with the real admissible subspaces and projected cones of Theorem~\ref{thm:tilt22}. On a minimal $E$ write $r=\dim E$ and $Q=Q_E$. For $A$ on $E$, commutation of $A^{\otimes n}$ with the restriction of every $g\in G_n$ is equivalent to commutation on the whole space after extending $A$ by zero on $E^\perp$.

\begin{theorem}[No continuous group on the minimal real subspace]\label{thm:additive22}
The group of real invertible $A$ on $E$ fixing $m$ and satisfying the tensor commutation equations on every power is finite and orthogonal. In particular, the only real matrix $H$ on $E$ with $Hm=0$ and $H^{[n]}$ commuting with every restricted $G_n$ is zero.
\end{theorem}

\begin{proof}
\emph{An entropy constraint.}
First let $H$ be real symmetric with $Hm=0$ and $H^{[n]}$ commuting with all restricted actions. In the entropy maximization of Theorem~\ref{thm:tilt22} impose also the constraint $\operatorname{Tr}(WH)=b$, choosing $b$ attained by a feasible matrix positive definite on $E$. The maximizer again has full rank on $E$. For $Y=gW^{\otimes n}g^{\mathsf T}$, its single-slot reductions $Y_i$ have average satisfying this extra constraint, since
\[
      \sum_i\operatorname{Tr}(Y_iH)=\operatorname{Tr}(YH^{[n]})=nb .
\]
Writing $S$ for matrix entropy gives
\[
      n S(W)=S(Y)\le\sum_i S(Y_i)
       \le nS\left(n^{-1}\sum_i Y_i\right)\le nS(W).
\]
Thus all reductions equal $W$ and $Y=W^{\otimes n}$. Only their average was assumed to meet the scalar constraint. Equality in strict concavity makes all reductions identical, uniqueness identifies their average, and equality in subadditivity then identifies the joint matrix. As in Theorem~\ref{thm:tilt22}, minimality forces $W=Q/r$ independently of $b$. The feasible matrices positive definite on $E$ include a relative neighborhood of $(P+\epsilon Q)/(1+\epsilon r)$ in the real symmetric trace-one matrices supported there, by interiority of $P$ in $\mathcal T_X$. Hence $H$ is scalar on $E$, and $Hm=0$ gives zero. In particular every real symmetric positive definite solution of the tensor commutation equations on $E$ fixing $m$ is the identity, by taking its logarithm. Applying this to $A^{\mathsf T}A$ for a group member proves orthogonality.

\emph{A small orthogonal change of the contraction.}
We show that every member sufficiently close to the identity acts as an automorphism of a fixed polytope. Extend it to an orthogonal matrix $U$ acting identically on $E^\perp$. We use commutation of $U^{\otimes n}$ with $G_n$ only on $E^{\otimes n}$. Put
\[
 W_0=(P+\epsilon Q)/(1+\epsilon r),\quad
 \rho=\operatorname{Tr}(W_0P)<1,\qquad D=I+tP .
\]
Choose $\epsilon>0$ small enough that $W_0$ is interior to the cone of sums of projected preparation-test outer products, then choose $t>0$ with $(1+t)\rho<1$. For $U$ sufficiently close to the identity, $UW_0$ lies in this same cone and $DU^{\mathsf T}$ is interior to the projected operation cone, since $P$ is interior and $I$ is an operation. Define the real positive semidefinite matrices
\[
 M_N=\mathbb E_{g\in G_N}g W_0^{\otimes N}g^{\mathsf T},
 \quad Z_N=\operatorname{Tr}(M_N D^{\otimes N})\ge1,\quad
 Y_N=\frac{(D^{1/2})^{\otimes N}M_N(D^{1/2})^{\otimes N}}{Z_N}.
\]
Both $M_N$ and $Y_N$ have trace one and range in $E^{\otimes N}$. Importantly,
\[
 U^{\otimes N} M_N
   =\mathbb E_{g\in G_N} g (UW_0)^{\otimes N}g^{\mathsf T}
\]
is a sum of projected preparation-test outer products. Contracting any slots of $M_N$ by matrix traces against matrices $B_i$ with $B_iU^{\mathsf T}$ projected operations therefore gives a member of $\mathcal T$ on the remaining slots \emph{after} multiplication on the left by $U$ on each remaining slot. Indeed contract $U^{\otimes N}M_N$ against the operations $B_iU^{\mathsf T}$, acting on the preparation before applying the test. In particular complete contractions are nonnegative.

\emph{The limiting one-slot matrices.}
Apply the finite-dimensional exchangeability argument of Theorem~\ref{thm:metricprod19} to the permutation-invariant $Y_N$, passing to a diagonal subsequence of fixed-size reductions. Undoing $D^{1/2}$ on the retained slots gives
\begin{equation}\label{eq:additive22}
 L_j=\lim_N\frac{\operatorname{Tr}_{j+1,\ldots,N}
 [M_N(I^{\otimes j}\otimes D^{\otimes(N-j)})]}{Z_N}
       =\int K^{\otimes j}\,d\nu(K).
\end{equation}
Here $\nu$ is a probability measure on Hermitian positive semidefinite matrices with $\operatorname{Tr}(KD)=1$ and range in the complexification of $E$. The support restriction follows from the one-slot reduction and positivity. Each $L_j$ commutes with $G_j$ by invariance of $M_N$ under these local actions.

For a finite list of real matrices $B_i$ summing to $D$ with $B_iU^{\mathsf T}$ projected operations, contracting $M_N/Z_N$ with that list at every site gives a permutation-invariant probability law. For real skew-symmetric $A$ take the two matrices $(D\pm\delta A)/2$, possible for small $\delta>0$ by interiority of $DU^{\mathsf T}$. The expectation of the product of the signs at two distinct sites is at least $-1/(N-1)$ by squaring their sum over all sites. In the limit this gives
\[
               \delta^2\int \operatorname{Tr}(KA)^2\,d\nu(K)\ge0.
\]
Since $\operatorname{Tr}(KA)$ is imaginary, it vanishes on the support. A basis of skew-symmetric matrices now shows that $K$ is real there.

Choose such a list spanning all real matrices, again by interiority. The coordinates $x_i(K)=\operatorname{Tr}(KB_i)$ separate the real matrices. On the support of $\nu$ the vector $x(K)$ lies in the probability simplex. Indeed every weak limit of empirical frequencies for these laws has the moments of $x(K)$ by \eqref{eq:additive22} and sampling without replacement. Moment uniqueness on a compact set proves the assertion. For each $j$ and every monomial $f$ with coefficient one in these coordinates, the matrix
\[
           R_f=\int K^{\otimes j} f(x(K))\,d\nu(K)
\]
commutes with $G_j$ and $U^{\otimes j}R_f\in\mathcal T_{X^j}$, by contracting additional slots in \eqref{eq:additive22}. This remains true for any nonnegative continuous function on the simplex, by Bernstein polynomial approximation with nonnegative coefficients in the simplex coordinates. For a support point $K_0$ take continuous weights
$f_s(x)=(1-s\|x-x(K_0)\|)_+$ for integers $s\to\infty$. Their integrals are positive. Injectivity and compactness imply that the preimages of their supports shrink to $K_0$. Thus $R_{f_s}/\int f_s\,d\nu$ tends in matrix norm to $K_0^{\otimes j}$ for each fixed $j$. The two closed conditions pass to this limit. The argument works on the entire support, without an exceptional set depending on $j$. 

\emph{Excluding the mean projection.}
Commutation with $G_1$ implies $Km=\lambda m$. Since $UK\in\mathcal T_X$ is nonzero and positive on the projected state cone, internality gives $\lambda>0$. The range of $K$ is admissible by tensor commutation. By minimality it is either the mean line or $E$. In the latter case $K/\lambda$ on $E$ is the identity by the logarithm argument above. Thus $K$ is proportional to $P$ or $Q$.

For $0\le l\le N$,
\[
 \operatorname{Tr}\!\left[M_N(P^{\otimes(N-l)}\otimes I^{\otimes l})\right]
 \le d^l\operatorname{Tr}(M_NP^{\otimes N})=d^l\rho^N .
\]
Indeed $M_N$ itself is a sum of projected preparation-test outer products. After contraction with the first $N-l$ projections, the remaining operator is a projected operation. Its trace is at most $d^l$ times its mass at the mean by the trace bound in Section~\ref{sec:entropy}, using projected transitivity. The equality follows by group invariance of $P^{\otimes N}$. In the ordinary matrix measurement $P,I-P$ on $Y_N$, the probability of at most $\eta N$ occurrences of $I-P$ is thus bounded by
\[
        (1+t)^N\rho^N\sum_{l\le\eta N}\binom Nl d^l.
\]
Here $I-P\le I$ in the positive semidefinite order and $Z_N\ge1$. The bound decays exponentially for sufficiently small $\eta>0$. Indeed the sum is at most $(N+1)\exp(N[h_2(\eta)+\eta\log d])$ for $0<\eta<1/2$, where $h_2(t)=-t\log t-(1-t)\log(1-t)$. The exponent added to $\log((1+t)\rho)$ tends to zero as $\eta\downarrow0$. By sampling without replacement and \eqref{eq:additive22}, the limiting frequency law is that of $\operatorname{Tr}(K(I-P))$ under $\nu$. Consequently the mean projection has zero weight, leaving $K=Q/(r+t)$. In particular $UQ$ belongs to $\mathcal T_X$.

The same argument applies to $U^{\mathsf T}$. Hence $U$ and its inverse preserve the polytope $Q\Delta_X^0$, since $Q$ is a normalization-preserving projected operation and $U$ preserves the unit. This polytope spans $E$, so its automorphism group is finite. The identity is therefore isolated in the original group on $E$. That group is a closed subgroup of the orthogonal group, hence finite. Finally any indicated real additive generator exponentiates to a continuous path in this finite group, so vanishes.
\end{proof}

\subsection{A finite list of large irreducible representations}\label{sec:detpadding22}

Take a minimal \emph{real} admissible $E$ of dimension $r>1$, as in Theorem~\ref{thm:additive22}. Write $V'=E\otimes_{\R}\C$, and $H_n$ for the image of $G_n$ on $(V')^{\otimes n}$. Consider the group
\[
 K=\{A\in\operatorname{GL}(V'):Am=m,\ 
       [A^{\otimes j},H_j]=0\ \text{for every }j\ge1\}.
\]
We impose no minimality on the complexification. In particular, singular complex solutions of the commutation equations may have nonzero value on the mean.

\paragraph{Homogeneous commutation equations.}
Write $E_0=\operatorname{End}(V^\prime)$, $S=\operatorname{Sym}(E_0^*)$ and let $J\subset S$ be the homogeneous ideal generated by the entries of all the commutators of $A^{\otimes j}$ with $H_j$ for all $j$. For $n\ge1$ one has
\begin{equation}\label{eq:center21}
                 ((S/J)_n)^*=\operatorname{End}_{H_n}((V^\prime)^{\otimes n}).
\end{equation}
Indeed the right side lies in $\operatorname{Sym}^n E_0$ by commutation with all slot permutations. Pairing a symmetric tensor there with a degree-$n$ commutator entry takes that entry of its commutator with the same gate, by multilinearity. Pairing with a degree-$k$ entry times $n-k$ linear forms corresponds to first taking the commutator with the gate padded by identities and then contracting the remaining matrix slots with the indicated forms. All these padded gates are in $H_n$, which proves both inclusions.
\begin{theorem}[A finite decomposition outside an exponentially small fraction]\label{thm:detpadding22}
The group $K$ is finite and unitary. For all sufficiently large $n$ there is a $K\times H_n$-invariant subspace of $(V')^{\otimes n}$ of the form
\[
       \bigoplus_{S\in\operatorname{Irr}(K)} S\otimes Y_{n,S},
 \qquad
       \dim Y_{n,S}=\frac{\dim S}{|K|}r^n+O(\eta^n),\qquad \eta<r .
\]
The $Y_{n,S}$ are pairwise inequivalent complex irreducibles of $H_n$ with multiplicity exactly $\dim S$ in the full representation. For some $c>0$ the order of the image on each is at least $\exp(c n^2\log n)$.
\end{theorem}
\begin{proof}
\emph{The invertible solutions.}
At the identity the affine commutation equations with $Am=m$ give precisely the additive equations of Theorem~\ref{thm:additive22} on a tangent vector. Taking its real and imaginary parts makes both zero. Translation by any group member gives the same conclusion there. The affine algebraic group is therefore finite and reduced. Explicitly adjoin a variable $y$ with $y\det A=1$. At any solution the linear parts span all local coordinates, so the maximal ideal of the local ring equals its square. Expressing a finite generating column as a matrix with entries in that ideal times the column shows it is zero, since the identity minus that matrix is invertible. Each point is therefore isolated in the Zariski topology, by clearing denominators on the finitely many coordinate differences. Finiteness follows by Noetherianity. The coordinate algebra is reduced since all its localizations at maximal ideals are fields. Finally $A^*$ also commutes in tensor powers and fixes $m$, as $A$ commutes with the mean projection. Thus $A^*A$ has finite order and is positive definite, proving unitarity.

\emph{Removing all singular solutions.}
Let $J$ be the homogeneous ideal of commutator entries as in \eqref{eq:center21} for $V',H_j$. Write $I_K$ for the homogeneous ideal of the union of the lines through the matrices in $K$. There is an integer $L\ge1$ with
\begin{equation}\label{eq:detpadding22}
                          (\det)^L I_K\subseteq J .
\end{equation}
Indeed the equations at one slot imply commutation with the mean projection by averaging. In the quotient after inverting the determinant the scalar $x=u_X A m$ is a unit since the matrix is block diagonal along the mean line. The substitution $A=xA'$ identifies this localized quotient with the affine algebra of $K$ tensored with $\C[x,x^{-1}]$, by homogeneity. The latter algebra is reduced. More explicitly, writing $A=xP\oplus A_\perp$ in the mean splitting gives $\det A=x\det A_\perp$, so $x^{-1}=\det A_\perp/\det A$. The inverse change of variables uses $A'=x^{-1}A$ and $(\det A')^{-1}=x^r/\det A$. This gives inverse ring maps even before passage to radicals. The localized ring is a product of Laurent polynomial rings indexed by the finite reduced set $K$. Thus every homogeneous form vanishing on $K$ is zero in the localized quotient. Clear denominators on finitely many generators to obtain \eqref{eq:detpadding22}. For each homogeneous generator $p_i$ this gives $(\det)^{L_i}p_i\in J$. Take $L=\max(1,\max_i L_i)$, independent of degree. This step does not require $J$ to be radical on the singular locus.

\emph{Alternating tensors in the extra positions.}
Let $w$ be a unit vector spanning $\bigwedge^r V'\subset(V')^{\otimes r}$. For $n=j+rL$ restrict a member of the commutant of $H_n$ to
\[
            (V')^{\otimes j}\otimes w^{\otimes L}.
\]
This subspace is invariant under the commutant because the projection is a product of antisymmetrizers in the slot permutation algebra. The restriction, identified with a matrix on the first $j$ slots, pairs to zero with $(I_K)_j$ by \eqref{eq:center21} and \eqref{eq:detpadding22}. Indeed inserting $w$ and its adjoint in the $r$ slots is dual to multiplication by the determinant, as seen by evaluation on $A^{\otimes r}$. Hence the restricted matrix lies in the span of $A^{\otimes j}$ for $A\in K$. Conversely the restrictions of $A^{\otimes n}$ are $(\det A)^L A^{\otimes j}$, giving the full span.

Let $D_n$ be the sum of these subspaces over placements. The same linear combination of group matrices $A^{\otimes n}$ which gives the restriction on one placement works on all, by slot permutations. Its agreement with the commutant member persists on the $H_n$-span $Z_n$ of $D_n$ by commutation. The codimension of $Z_n$ is $O(\eta_0^n)$ for some $\eta_0<r$. Indeed partition the first $r\lfloor n/r\rfloor$ positions into disjoint $r$-tuples. On each choose an orthonormal basis beginning with $w$. All basis tensors with at least $L$ occurrences of $w$ belong to $D_n$, and the number of remaining tensors is at most
\[
           r^{r-1}\sum_{i<L}\binom{\lfloor n/r\rfloor}{i}
                            (r^r-1)^{\lfloor n/r\rfloor-i}.
\]

Thus $Z_n$ is invariant under both $H_n$ and its full commutant, whose restriction there is exactly the span of the $K$ action. In the decomposition into irreducible $H_n$ types the commutant acts independently by full matrix algebras on the multiplicity spaces. Hence $Z_n$ consists of whole isotypic components, whose multiplicity spaces are inequivalent irreducibles of $K$. Conversely all types $S$ of $K$ occur there for large $n$. The multiplicity in the full tensor power is $(\dim S)r^n/|K|+O(\eta_1^n)$ with $\eta_1<r$ by the character formula, since $|\operatorname{Tr}A|<r$ for all $A\ne I$ in $K$ by unitarity and $Am=m$. This proves the dimension and multiplicity claims.

\emph{Orders of the images.}
Fix one sufficiently large $j$ so that every $S$ occurs in $Z_j$. In its $S\otimes Y_{j,S}$ component choose a nonzero simple tensor $v$. For $n\ge j$ the vector $v\otimes m^{\otimes(n-j)}$ belongs to $Z_n$ by the definition through placements and the local $H_j$ actions. It has the same $K$ type and the same fixed first factor in $S$, since padding intertwines $K$. Its $H_n$-span is consequently a copy of $Y_{n,S}$. The vector $v$ is orthogonal to the mean because every determinant tensor is. Its metric dual row extends to the original projected space by the orthogonal projection onto $(V')^{\otimes j}$, and has a nonconstant real or imaginary part. The fixed-support estimate in Lemma~\ref{thm:log20} gives at least $\exp(c' n\log n)$ distinct translates of the padded vector for large $n$. Its stabilizer in the image on $Y_{n,S}$ contains the image of $H_{n-j}$ on the remaining positions. For $n\ge2j$ the latter image has order at least that on $Y_{n-j,S}$, since moving the initial $j$ slots into the complement and acting there gives a padded copy of this representation. Iteration in steps of $j$ by orbit-stabilizer proves the order estimate. In detail, if $a_n$ is the logarithm of the image order on $Y_{n,S}$ then $a_n\ge a_{n-j}+c'n\log n$ above a fixed threshold. The first $\lfloor n/(2j)\rfloor$ summands are each at least $c'(n/2)\log(n/2)$. The number of types is finite, so the constant may be taken common.
\end{proof}

\section{Exclusion of a commuting algebra}\label{sec:elementaryperm25}
Take the chosen witness $E=E_*$, $k=k_*$ and put $V=E\otimes_{\R}\C$. Use the product metric, with mean $m$ of
norm one. Write $H_n$ for the induced group on $V^{\otimes n}$.
We record precisely which inputs are needed.
\begin{enumerate}
\item The actions are real orthogonal, have just the mean line fixed,
and include all placements and permutations. No nonconstant one-letter
complex row has only product pullbacks after unit padding. No nonconstant
row has only additive pullbacks, where an additive row is a sum of
one-position rows padded by units. The orbit of each nonconstant row
after padding to length $n$ has size at least $\exp(c n\log n)$
for some $c>0$ and all sufficiently large $n$.
\item The orthogonal projection $Q_E$ belongs to $\mathcal T_X$.
Consequently every matrix partial trace of a group element on $E^{\otimes n}$
over whole positions maps the cone over the projected base on the
remaining positions into itself.
\item The image bases on $E^{\otimes n}$ have transitive spanning vertex
sets, products of vertices are vertices, and a vertex marginal entails
factorization. At some fixed length $k$ the image has more vertices than
$(\dim E)^k$.
\end{enumerate}

Here are the details of the passage to $E$. Extend rows by $Q_E$ on each input. Its tensor powers intertwine the actions and the extended unit is the original unit. This transfers the two row exclusions and Lemma~\ref{thm:log20}. For a partial trace use the contraction identity of Section~\ref{sec:entropy} with $Q_E^{\otimes t}$ on the $t$ omitted slots and $Q_E$ on each remaining input and output. For the vertex assertions take images under tensor powers of $Q_E$. Equal lengths and transitivity give extremality. For a vertex marginal, condition a lift on the complementary positions. Every resulting normalized conditional has the same projected marginal by extremality, hence spanning gives factorization. The extra vertex count is the second condition of Theorem~\ref{thm:close23}.
\begin{lemma}[No commuting algebra preserved in tensor powers]
\label{lem:elementaryperm25}
Under the preceding inputs, if a commutative unital adjoint-closed
complex matrix algebra $\mathcal A$ on $V$ has
$\mathcal A^{\otimes n}$ normalized by $H_n$ at every length, then
$\mathcal A=\C I$.
\end{lemma}
\begin{proof}
We will use a simple rank observation. Suppose a list of positive
semidefinite matrices summing to the identity includes a positive
multiple of the mean projection $P$, and each member is proportional
to $P$ or annihilates the mean. Suppose the groups permute the
products of the list at each length. Choose a nonzero member
annihilating the mean of least positive rank $b$, and pad with the
multiple of $P$. For $b=1$ every image has a product line as range.
For $b>1$ there can be exactly one factor of rank $b$ and the rest
are proportional to $P$. In either case the dual row of any nonzero
vector in the chosen range has only product pullbacks, a contradiction.
The same argument works on a complex image with the row obstruction. In both uses there is a nonzero member annihilating the mean, since the list sums to the identity on a space of dimension greater than one. Zero members can simply be discarded.

\emph{An alphabet from the active projections.}
The minimal projections of $\mathcal A$ are orthogonal, and their
products are permuted. Call a projection active if it does not kill
$m$. Products are active precisely when all factors are active.
The active projections form a single orbit at length one, since each
orbit sum applied to $m$ gives a nonzero invariant vector and these
vectors are mutually orthogonal.

If there is only one active projection $R$, its range is admissible.
For a nontrivial algebra this range is proper and its intersection
with its complex conjugate is $\C m$ by real minimality. Indeed
intersections are admissible by taking tensor powers in a basis
adapted to both subspaces. In the algebra generated by $\mathcal A$
and $\overline{\mathcal A}$ the powers of $R\overline R R$ converge
to $P$. This projection is central since $m$ is a common eigenvector
of the self-adjoint generators. The generated algebra is normalized
in tensor powers, so its centre is also normalized in tensor powers
(the centre of a tensor product of finite dimensional adjoint-closed
matrix algebras is the tensor product of the centres). The minimal
central projections now give the impossible list above.

Otherwise partition the active indices into the smallest number
$d>1$ of cells for which every product partition is preserved by
the groups on active words. Denote the alphabet of cells by $D$,
the induced groups by $J_n$ and the sums of projections in the cells
by $Q_i$, $i\in D$. These sums need not exhaust the identity.
Their products transform by $J_n$. The discrete partition always qualifies. For a coarser qualifying partition, each product cell is a disjoint union of active words and its projection is the sum of the corresponding mutually orthogonal product projections. Conjugation permutes these sums with no phases. A further preserved partition of $D$ into strictly between $1$ and $d$ classes would pull back to a smaller qualifying partition. Also $J_n$ is transitive on $D^n$ since it contains independent one-letter actions. The vectors
\[
                v_i=\sqrt d\,Q_i m
\]
are orthonormal by transitivity, and $m=d^{-1/2}\sum_i v_i$.
The isometry $T:\C^D\to V$, $T e_i=v_i$, intertwines the permutation
actions in all tensor powers. Their mean projection is $P_D$, the
all-ones matrix divided by $d$. The row exclusions and orbit estimate
pass to this alphabet by extending rows with $T^*$, using a constant
rescaling to identify unit rows. Indeed $T^*m=d^{-1/2}\mathbf 1$ and $T^*$ is onto. A padded pullback after extension is the original alphabet pullback composed with $(T^*)^{\otimes n}$ up to a common scalar. This preserves distinctness and takes product rows to product rows. In particular
\[
                       \log |J_n|\ge c' n^2\log n
\]
for large $n$, by orbit-stabilizer for one padded nonconstant row,
whose stabilizer contains a copy of $J_{n-1}$.

\emph{Two elementary matrix tests.}
The point $[P_D]$ is isolated among nonzero matrices up to scalars
commuting in tensor powers with all $J_n$. To see this directly,
normalize a hypothetical approaching sequence to fix the mean,
using commutation with the one-slot average $P_D$. A limiting unit
direction $L$ of the differences annihilates the mean on both sides.
The sum of placements of $L$ with $P_D$ in the remaining slots
commutes with $J_n$ by differentiation. Its row space consists of
additive rows and contains each row of $L$ padded by units, by
contracting the remaining outputs against units. This contradicts
the additive exclusion.

If $B\ne0$ is positive semidefinite, real and entrywise nonnegative
and commutes in tensor powers, it is proportional to $I$ or $P_D$.
Indeed $B$ has positive diagonal and constant positive row sum by
transitivity. The connected components of its nonzero-entry graph
give a preserved product partition at every length, using the loops.
If the graph is connected, powers after row normalization converge
to $P_D$ by the spectral theorem and the maximum principle.
By isolation they eventually equal $P_D$, so symmetry gives the
claim. Otherwise minimality makes $B$ diagonal.
Also no nonempty loopless undirected graph on $D$ has the sums of
its placed adjacency matrices, padded by identities, invariant under
all $J_n$. Its components again give product partitions, hence it
would be connected. Its graph Laplacian $L$ would have invariant
additive sums by regularity. The invertible $\exp(-tL)$ would then
commute in tensor powers and tend to $P_D$, contradicting isolation.

\emph{Relations on several words.}
Put
\[
 C=\{c\in\operatorname{Sym}(D):c^{\otimes n}g=g c^{\otimes n}
                        \text{ for every }n,\ g\in J_n\}.
\]
Here $c^{\otimes n}$ acts letter by letter and is also denoted by
$c$ on words. The action of $C$ on $D$ is free by transitivity of
$J_1$. Call $R\subseteq D^k$ invariant if arrays of $k$ words
with every column in $R$ retain that property when the same
$g\in J_n$ acts on each row, for every $n$. Projections to fewer
coordinates are invariant, by choosing lifts column by column.
We claim that every nonempty invariant relation is specified by
equations $x_a=c x_b$ with $c\in C$, allowing no equations.

For one coordinate against the rest take the incidence matrix
$M_{i,x}=\mathbf1_R(i,x)$. Invariance makes $M^{\otimes n}$
an intertwiner for the action on one word and the simultaneous
action on the other words. Thus $MM^{\mathsf T}$ passes the first
matrix test. Its rows being Gram products, the two possibilities
mean that distinct rows of $M$ have disjoint supports or all rows
coincide. Consequently nonempty fibres in this coordinate are
singletons or all of $D$, uniformly. In arity two, transitivity on
each projection therefore gives either the full relation or the
graph of a permutation in $C$. For the induction, a link in a projection is an equation valid on the full relation. If coordinate $a$ is deleted and $b$ retained in a link $x_a=c x_b$, the deleted coordinate is uniquely recovered on every tuple in the projection, so no extra condition is lost. If one coordinate has full fibres, the relation is a direct product with that coordinate.

Proceed by induction on $k$. A link in any proper projection permits
deleting its determined coordinate and then restoring it. A full
fibre coordinate can also be deleted. The only remaining case,
for $k\ge3$, has full proper projections and every missing entry
determined uniquely by the others. Write its last entry as
$F(x_1,\dots,x_{k-1})$. Fix the arguments after the first two
to constants, obtaining a binary quasigroup operation $*$,
bijective in either argument with the other fixed.
Its coordinatewise operation on $D^n$ is generated by at most
$1+\log_2(d^n)$ elements. Indeed each nonempty closed subset is
itself a quasigroup by finiteness, and adjoining an outside element
at least doubles its size since its translate of the old subset is
disjoint from that subset. Every $g\in J_n$ is determined by its
values on these generators and on the $k-3$ fixed constant words.
The relation computes $g(x*y)$ from $gx,gy$ and the images of those
constant words, using $F$ coordinatewise. This gives
$\log|J_n|=O_k(n^2)$, a contradiction. This proves the claim.

\emph{Multiplicative weights.}
Suppose a nowhere zero complex function $W$ on $D^k$ has product
over columns invariant on every array. It factors as a product of
one-variable functions. Fix the first variable and two contexts $y,y'\in D^{k-1}$. Use these as the first columns of two arrays of context rows $Y,Y'$ agreeing in all other columns. For a variable row $x\in D^n$ divide the two invariance identities, obtaining
\[
 \frac{W(x_1,y)}{W(x_1,y')}=
 \prod_{j=1}^n
 \frac{W((gx)_j,(gY)_j)}{W((gx)_j,(gY')_j)}.
\]
Here $g$ acts simultaneously on each row of the contexts. Substituting $x=g^{-1}z$ shows that every padded pullback of the one-variable ratio is a product. It is constant by the row exclusion. Fixing one reference context gives separation of that variable. Repeating gives the factorization. Each factor $f$ has
$f^{\otimes n}$ spanning an eigenline for $J_n$, since the rows
can be varied independently.

Fix $a_0\in D$ and let $\mathcal F$ consist of all such nowhere
zero eigenline functions normalized by $f(a_0)=1$. They form a
finite abelian group under multiplication, since at length one
the character determines the function by transitivity. Write
$\lambda(a)=(f(a))_{f\in\mathcal F}$. Its image $A$ is a finite
group under coordinatewise multiplication, as it is the image
of $J_1$ by the characters evaluated at $a_0$. Put
$\lambda_n(x)=\prod_i\lambda(x_i)$. Each gate translates
$\lambda_n$ by one common group element. Each value has
$d^n/|A|$ preimages by the one-slot action.

\emph{The alphabet spans the real space after complexification.}
The matrix $T^*\overline T$ has invariant products of entries on
two words, since the actions on $V$ are real, and its row and
column sums are one. Its support is an invariant relation.
For full support the weight factorization and the sums force
$T^*\overline T=P_D$. Otherwise it is a permutation matrix,
so the range of $T$ equals its conjugate. Real minimality then
gives $T\C^D=V$.

We exclude the full-support case. For
$B_{ijk}=\langle v_j,\overline{Q_i}v_k\rangle$, using the
Hermitian product linear in the second variable, the products
over columns are invariant for the simultaneous actions on three
words. We have $\sum_k B_{ijk}=1/d$ and by Hermitian symmetry
$\sum_j B_{ijk}=1/d$. Thus no link involving $i$ is possible in
the support. A link between $j,k$ must be equality by positivity
and the nonzero diagonal of each nonzero positive semidefinite
matrix. This would give $T^*\overline{Q_i}T=I/d$ for all $i$.
But $\sum_i\overline{Q_i}v_i$ is invariant under $H_1$ and
its inner product with $m$ gives $m/\sqrt d$ as its value.
Applying $\overline{Q_i}$ gives
$\overline{Q_i}v_i=\overline v_i/d$, of norm $1/d$ instead
of $1/\sqrt d$.

Hence the support is full. Weight factorization and the sums
give $T^*\overline{Q_i}T=P_D/d$. Compress the original minimal
projections of $\overline{\mathcal A}$ by $T$. Each active one
is proportional to $P_D$ by positivity and domination by its cell
sum. The others annihilate the mean. Products of these compressed
matrices are permuted by $J_n$, by choosing a lift in $H_n$ and
using the intertwining. This contradicts the rank observation.
We have therefore proved that $T$ is onto.

\emph{An orbit assertion at each fixed arity.}
Let $J_n^0$ be the kernel of the translation of $A$ above.
For every fixed $k$ and all sufficiently large $n$, any two ordered
$k$-tuples of words in pairwise distinct $C$-orbits with matching
individual $\lambda_n$ values are related by $J_n^0$.
Only the threshold on $n$ may depend on $k$.

First take the column alphabet $\Omega=D^k$. The count vector of
an array gives the multiplicity of each column. Let $\Lambda$ be
the subgroup of the zero-sum lattice $L\subseteq\mathbb Z^\Omega$
generated by all changes of count vector under simultaneous gates,
of every length. A character $L/\Lambda\to\C^\times$ amounts to
an invariant nowhere zero weight modulo constants. In fact fix
$z_0\in\Omega$ and evaluate the character on $e_z-e_{z_0}$ for
the weight at $z$. The factorization just proved makes the character
group finite and shows that every character takes value one on
the difference of counts in our two arrays. The structure theorem
for finitely generated abelian groups therefore gives
$N L\subseteq\Lambda$ for some $N\ge1$ and puts the difference
itself in $\Lambda$. Explicitly, a free summand of $L/\Lambda$ would give infinitely many characters. In the remaining finite group the characters separate points by decomposition into cyclic factors. Agreement of all the individual $\lambda_n$ values kills the product of the one-row characters and hence each character evaluated on the difference of counts.

There is a threshold $b$ such that counts with all entries at least
$b$ and difference in $\Lambda$ can be connected by gates. To see
this, choose a representative in $\Lambda$ for every class of $\Lambda/(N L)$. For each of these and each transfer $N(e_z-e_w)$ fix a
finite sequence of generating changes with that sum, reversing gates
for negative signs. Each such sequence can be carried out from any
counts sufficiently large in every coordinate, since each move only
uses a prescribed finite multiset of columns, with permutations to
place it. Take one common threshold for all these sequences. For a sequence of input multisets $a_t$ and changes $\delta_t$, it suffices to dominate each $a_t-\sum_{u<t}\delta_u$ coordinatewise at the start. Taking the maximum of these finitely many requirements gives a buffer independent of the length of the words. Thus no cancellation of unavailable input columns is being assumed. First
make the representative change for the required difference, increasing
the initial threshold $b$ to cover its possible losses. Then transfer
$N$ at a time from coordinates above the target to those below.
At the endpoints of each such transfer every coordinate stays above
the common threshold. Finally reorder columns as desired.

We show how to reach the required threshold from any tuple as
in the assertion. An unequal pair of letters can be made to differ
in at least two places by adjoining identical extra letters in the
two rows and applying a gate. Otherwise join by an edge each unequal
pair for which this is impossible. A pair of words equal except for
one such edge must be sent to words differing at exactly one edge
of the same graph. They cannot coincide by invertibility, and if
the new edge could be spread, composition on that position with
fresh positions would spread the original edge. Thus the sums of
the placed adjacency matrices are invariant, contrary to the
loopless graph test. The same argument increases violations of a
link $x_a=c x_b$ by acting on one violation and fresh columns
satisfying the link, since $c$ commutes with the gates. In these
fresh columns arbitrary desired equal letters, after correcting
by $c$, can first be arranged by the transitive $J_1$.

Suppose now a sequence with lengths tending to infinity could not
reach the threshold. Among subsequences and choices of representatives
in the simultaneous orbits, maximize the number of possible links
$ x_a=c x_b$ ($a\ne b$) whose violation counts tend to infinity.
By further extraction each count of a column type and each remaining
violation count is constant or tends to infinity. Every remaining
link has at least one violation by distinctness of the $C$-orbits.
If such a link remains, choose a column type occurring unboundedly
often, necessarily satisfying that link. Use copies of this type
as fresh columns to spread one violation repeatedly. There is a
fixed bound on the number of fresh columns per step since the
alphabet is finite. We may take a number of steps tending to
infinity while leaving unboundedly many copies of the chosen type
untouched. Keep one new violation for the next step, setting the
others aside. All previously diverging violation counts still
diverge, since every type of diverging count still has diverging
count. This contradicts maximality.

The set of column types whose counts tend to infinity now violates
every possible link. Close it under taking output columns from
simultaneous gates of all lengths on arrays of its columns.
The resulting relation is invariant and hence is all of $\Omega$
by the description of relations. Each new type can be produced
from a fixed finite array of initial types, by realizing the
finitely many stages of its construction on disjoint inputs and
retaining the requested columns for the next gate. Formally, the column closure stabilizes in at most $|\Omega|$ strict enlargements. At each stage a new column has a witness of finite length. Copying the witnesses for the previous stage on disjoint positions therefore realizes a witness made entirely from the initial column types. Unused columns
are left untouched. Thus we can produce $b$ copies of each type
on disjoint sets of positions, a contradiction. This proves
reachability of the threshold. Apply it to both tuples, then use
the count argument. The final gate has zero translation since the
individual values match. This proves the orbit assertion. The statement is for fixed arity. In particular the proof makes no claim of simultaneous transitivity of growing order at a fixed length.

\emph{An exact partial trace.}
Fix a prefix of length $a\ge1$ and let $p=d^a$. Take any permutation
$\tau$ of the prefixes that preserves $\lambda_a$ and commutes
with $C$. We claim that for all sufficiently large $n$ there is
a gate $g\in J_n^0$ such that, as a permutation matrix,
\[
                    \Tr_{\text{last }n-a}(g)=|C|\,\tau .
\]
Choose a suffix $s$ of length $n-a>0$. Prescribe
$g(x,s)=(\tau x,s)$ for all $p$ prefixes $x$. These inputs
lie in distinct $C$-orbits because the action on suffixes is free.
The prescription is possible by the orbit assertion. It also fixes
the action on all words with suffix in $Cs$, giving exactly the
claimed contribution to the partial trace.

Choose a uniform gate in $J_n^0$ subject to the prescription.
Count by $U$ the other $C$-orbits of inputs whose suffix is
unchanged. This condition is independent of the chosen representative.
Put $M=d^n$ and keep $a$ fixed. For each fixed $l\ge1$ and
any ordered $l$ distinct remaining orbits, choose representatives.
By the orbit assertion with $p+l$ words their joint images are
uniform among all ordered tuples with the prescribed individual
values of $\lambda_n$, in distinct $C$-orbits outside the
prescription. Indeed every such tuple extends the same prescription
and equal fibre counts follow by translation in the group. For clarity, set $c=|C|$, $b=|A|$, $N=M/c-p$ and $R=M/b$. There are $N$ remaining word orbits. They fall into $N/p$ classes by the $C$-orbit of their suffix, each of size $p$, because the suffix action is free. A representative has a unique translate at any specified suffix in its class. In particular the initial $p$ prescriptions exhaust their entire suffix class. Write $(x)_l=x(x-1)\cdots(x-l+1)$.

For the joint image count each successive choice starts with exactly $R$ words of the required value. Removing all prescribed and previously chosen word orbits deletes at most $(p+l)c$ words at a step, even when the translations of $C$ on $A$ are nontrivial. Thus the denominator is between $(R-(p+l)c)^l$ and $R^l$ for large $n$. With unchanged suffix, a prefix has exactly $p/b$ choices because its $\lambda_a$ value must match that of the input prefix. If the $l$ suffix classes differ these choices never collide with one another or with the prescription. Otherwise $(p/b)^l$ is still an upper bound on the numerator. There are $(N/p)_l p^l$ ordered tuples with distinct suffix classes. Summing the indicators gives
\[
 \frac{(N/p)_l p^l}{l!}\frac{(p/b)^l}{R^l}
 \ \le\ \mathbb E\binom Ul\ \le\
 \frac{(N)_l}{l!}\frac{(p/b)^l}{(R-(p+l)c)^l}.
\]
Both bounds tend to $(p/c)^l/l!$ for every fixed $l$. This argument uses uniformity on admissible image tuples, with no independence assumption on the suffix events.
For an odd cutoff $L$ the sum
$\sum_{l=0}^L(-1)^l\mathbb E\binom{U}{l}$ is a lower bound on
$\Pr(U=0)$ by inclusion-exclusion. Choose $L$ fixed large enough
that its limit is positive, using the exponential series for
$\exp(-p/|C|)$. This gives a gate with no other unchanged suffix
and proves the partial trace claim. In matrix entries this reads
\[
  (\Tr_{\rm suffix}g)_{y,x}
   =\sum_t {\bf1}_{g(x,t)=(y,t)}
   =\sum_{t\in Cs}{\bf1}_{y=\tau x}
   =|C|\,{\bf1}_{y=\tau x}.
\]
The middle identity uses $\tau h=h\tau$ for every $h\in C$. A suffix moved to another member of its own orbit contributes zero. Only finitely many fixed tuple
sizes are used after the prefix has been fixed. The order is $a$, then $p=d^a$, then an odd $L$ depending on $p$ and $|C|$, then a sufficiently large $n$ for the arities $p,\ldots,p+L$. The suffix length may be chosen anew for each prefix length. The later rank comparison is entirely on the prefix.

Since $T$ is unitary onto $V$, this is a matrix partial trace
over whole copies of $E$, in the complex coordinates given by
$T$. By the contraction input, division by $|C|$ gives a positive
map on the cone over the image of the base under $Q_E^{\otimes a}$ in these coordinates. It preserves
normalization. In particular it is real for the given real form,
even though the coordinates may be complex. The inverse permutation
satisfies the same hypotheses, so $\tau$ preserves the image base
in both directions.

\emph{Fixing a growing marginal.}
Use coordinates $d^{-1/2}T^*$ on $V$, so the unit is summation.
Take the prefix length $a=i+j$ with $i$ arbitrarily large and
$j$ fixed so that $d^j>|A|$. Choose distinct $v,w\in D^j$ of
equal $\lambda_j$ and any $u\in D^i$. Swap $(cu,cv)$ with
$(cu,cw)$ for each $c\in C$ and fix every other word.
These transpositions are disjoint and their product commutes with
$C$. It preserves $\lambda_a$. Indeed for $f\in\mathcal F$,
$f\circ c$ is again an eigenline function, up to normalization,
since $c$ commutes letterwise with all gates. Thus
$\lambda_j(cv)=\lambda_j(cw)$. The resulting $\tau$ fixes the
entire first marginal and has $\operatorname{rank}(I-\tau)=|C|$.

For each vertex $x$ on the first $i$ positions, factorization
at a vertex marginal gives
$\tau(x\otimes y)=x\otimes U_x y$ on products with any second
state. Here $U_x$ is the second marginal map after insertion of
$x$, so the equation holds on the complex span. On a minimally
linearly dependent list of distinct vertices all $U_x$ agree.
Indeed apply $\tau$ to the unique dependence tensored by any $y$
and evaluate the second factor on an arbitrary row. Uniqueness
and the nonzero coefficients imply equality of the evaluated
maps. A minimally dependent list exists at the fixed length $k$
of the vertex input and has rank at least two by normalization.
Take all products from this list on $\lfloor i/k\rfloor$ blocks,
with fixed vertex padding. All $U_x$ on this configuration agree
by changing one block at a time, and its span has dimension at
least $2^{\lfloor i/k\rfloor}$. If the original list spans a space of dimension $r_0$, its products span its tensor power of dimension $r_0^{\lfloor i/k\rfloor}$. Fixing the other nonzero factors gives an injective linear map on each varying block, so the one-block dependences remain minimal. Transitivity transports the
configuration to include any prescribed vertex, preserving the
dependences. Choose one with $U_x\ne I$, possible since products
span and $\tau\ne I$. On the transported span tensor a fixed $y$
with $U_x y\ne y$. The rank of $I-\tau$ is then at least
$2^{\lfloor i/k\rfloor}$, a contradiction.
\end{proof}

\section{Large primitive images and the sign obstruction}\label{sec:linear}
\subsection{A bound on the number of blocks for each large irreducible}\label{sec:blocks23}

Retain $V=E\otimes_{\R}\C$, $H_n$, $r$ and $K$ from Theorem~\ref{thm:detpadding22}. Write $Z_n$ for the sum of the large isotypic components in that theorem. We use two features of the construction. For all sufficiently large $t$ and $j\ge0$,
\begin{equation}\label{eq:tail23}
     V^{\otimes j}\otimes Z_t\subseteq Z_{j+t},
      \qquad \dim Z_t^\perp=O(\theta^t),\qquad 1<\theta<r .
\end{equation}
Indeed the same placements of the alternating volume vectors in the last $t$ positions work after adjoining arbitrary initial positions. One can increase $\theta$ slightly if necessary. A second feature is that the group generated by gates on at most a fixed $q$ positions acts irreducibly on each $Y_{n,S}$ for all large $n$. In fact, for $q\ge2$ large enough this subgroup has the same commutant as $H_n$ on $V^{\otimes n}$. By Noetherianity finitely many of the original commutation equations generate the homogeneous ideal in \eqref{eq:center21}. The corresponding bounded-size gates, all placements and swaps give the same annihilator in every degree by the proof of that equation. A projection onto a proper invariant subspace of one copy of $Y_{n,S}$ would contradict equality of commutants.

\begin{lemma}[Commuting matrices with a common auxiliary space]\label{lem:record23}
Let $S$ be an irreducible unitary representation of $K$. For each $j$ take a family of Hermitian matrices on $S^*\otimes V^{\otimes j}$ commuting with the diagonal $K$ action. Suppose the families are closed under adding identities on further positions of type $V$, under permutations of these positions and under conjugation by $H_j$. Suppose also that all members at each size commute, including members placed on overlapping subsets with the same $S^*$ factor. Every member is scalar.
\end{lemma}
\begin{proof}
Take all operator slices on $S^*$, contracting the $V$ positions with linear functionals on their matrix spaces. They commute by placing their parent matrices on disjoint sets of $V$ positions and contracting the commutator. They generate a commutative unital adjoint-closed algebra. On each of its simultaneous eigenspaces every parent therefore acts by the identity on that eigenspace times a matrix on the $V$ positions.

Fix one eigenspace. Take all one-position slices of its resulting matrices on tensor powers of $V$. These restrictions to one eigenspace retain commutation after overlapping placements because the entire parent family is block diagonal for the same decomposition of $S^*$. These again commute, by overlapping their parents at just this one position. The generated unital algebra $\mathcal A$ is adjoint-closed. All the parents belong to $\mathcal A^{\otimes j}$ by the slice property. The group $H_j$ normalizes $\mathcal A^{\otimes j}$. Indeed one may place the other positions of a parent on fresh slots, conjugate on the selected $j$ slots and contract the fresh positions.

Lemma~\ref{lem:elementaryperm25} makes this algebra scalar. Thus the original matrices act on $S^*$ alone. Commutation with $K$ and Schur's lemma give scalarity there as well.
\end{proof}
\begin{theorem}[Uniformly bounded systems of imprimitivity]\label{thm:blocks23}
There is $q$ independent of $n,S$ such that any decomposition of a large irreducible $Y_{n,S}$ into nonzero subspaces permuted by $H_n$ has at most $|H_q|$ blocks for all sufficiently large $n$. On any $q$ positions the copy of $H_q$ acts transitively on the blocks, with regular abelian image.
\end{theorem}
\begin{proof}
Fix $S$ and choose such a decomposition for a sequence of increasing $n$. The blocks are orthogonal by uniqueness of the invariant inner product up to scale, since making them orthogonal while retaining the inner products on individual blocks also gives an invariant form. They have equal size by transitivity. For $g$ on $j$ positions let $F_n(g)$ be the orthogonal projection on the sum of the blocks that $g$ fixes setwise. These projections commute for all $g$ and transport by conjugation. In particular $F_n(g)$ commutes with the group on the complementary positions.

\emph{Removing the complementary positions.}
Realize $Y_{n,S}$ as $(S^*\otimes Z_n)^K$. For an initial set of $j$ positions, with $j$ fixed as $n$ grows, restrict $F_n(g)$ to
\[
     (S^*\otimes V^{\otimes j}\otimes Z_{n-j})^K
      =\bigoplus_{T\in\operatorname{Irr}(K)}
        (S^*\otimes V^{\otimes j}\otimes T)^K\otimes Y_{n-j,T}.
\]
This is a sum of whole isotypic components for $H_{n-j}$ by \eqref{eq:tail23} and Theorem~\ref{thm:detpadding22}, so the restriction is well defined. Every operator there commuting with $H_{n-j}$ is induced by a unique member of
$\operatorname{End}_K(S^*\otimes V^{\otimes j})$ acting on the initial factors. Indeed the displayed multiplicity spaces are exactly the multiplicity spaces of the duals $T^*$ in those initial factors, and every $T$ occurs in the tail. This identification preserves products, identities and adjoints. It sends $F_n(g)$ to a projection $f_{j,n}(g)$.

Increasing $j$ to $l$ while keeping $g$ fixed pads the matrix by identities, by the inclusion $V^{\otimes(l-j)}\otimes Z_{n-l}\subseteq Z_{n-j}$ and uniqueness. Conjugation by every $h\in H_l$ has the expected action on these matrices since the smaller tail is untouched. In particular the matrices on the initial factors commute at every common size. Pass to a diagonal subsequence over all fixed $j$ and the finite groups at those sizes. The limits meet all the conditions of Lemma~\ref{lem:record23}. They are scalar projections. By compactness and the norm distance from a nonscalar projection to the scalar projections, for each fixed $j$ all the $f_{j,n}(g)$ must be scalar for all sufficiently large $n$, uniformly over the decompositions.

\emph{Elements with nonzero trace.}
For $g\in H_j$ of nonzero trace on $V^{\otimes j}$, the trace on $Y_{n,S}$ is
\[
 \frac{\dim S}{|K|}r^{n-j}\operatorname{Tr}(g)+O_j(\theta^n)
\]
by taking the character inner product with $S$ on the full power with $g$ inserted. The identity of $K$ gives the displayed term, while each other $A\in K$ contributes a factor $(\Tr A)^{n-j}$ with $|\Tr A|<r$. Removing the small complement costs $O(\eta^n)$, absorbed by increasing $\theta<r$. Only fixed blocks contribute to this trace. A zero scalar projection above would leave a fixed space of dimension at most $O_j(\theta^n)$ in the sense of the sum of setwise fixed blocks, which is impossible. Thus $g$ moves at most an $O_j((\theta/r)^n)$ fraction of blocks. The same bound holds on every placement.

Choose $q$ as in the paragraph after \eqref{eq:tail23}. There are only $O_q(n^q)$ placements and gates on at most $q$ positions. By the union bound some block is fixed by all of these gates of nonzero trace. In particular it is fixed by every slot permutation, since transpositions have nonzero trace. To account for conjugates, use also the nonzero-trace gates on at most $2q$ positions. The resulting block $B$ is fixed by the conjugate of each slot transposition by any one of the generating gates. Thus all slot permutations fix every block $hB$ for $h$ acting on the first $q$ positions. The orbit of $B$ under this one $H_q$ is stable under every generator. Indeed conjugate that generator into the first $q$ positions by a slot permutation. The outer permutations in this expression fix every member of the orbit. Irreducibility under the bounded-size generators now makes this orbit the entire block set. In particular all slot permutations fix every block. The images of the first $q$ and any disjoint $q$ positions coincide and commute, so the image is abelian. A transitive abelian permutation group is regular. There are only finitely many $S$, giving uniformity.
\end{proof}

\subsection{A large alternating factor in every primitive block}\label{sec:stand23}

Use the hypotheses and notation of Theorem~\ref{thm:blocks23}. For each large $Y_{n,S}$ choose a system of imprimitivity with a maximal number of blocks, allowing the single block. Fix one block $D$ and let $\Gamma$ be the image of its stabilizer on $D$.

\begin{lemma}[Primitive images of the large constituents]\label{lem:stand23}
There are constants $c,c'>0$ independent of $n,S,D$ such that for all sufficiently large $n$, the action of $\Gamma$ is primitive over $\C$ and
\[
             \log|\Gamma/Z(\Gamma)|\ge c n^2\log n.
\]
It has a normal product $A_M^l$ of alternating groups permuted transitively by conjugation, with $M\ge c'n\log n$ and $l=O(n/\log n)$. There is a tensor factorization
\[
                          D=C^{\otimes l}\otimes F
\]
where $C$ is the complexification of a real Specht representation of $S_M$ of shape $(M-h,\nu)$, $1\le h=o(M)$ and $lh=O(n)$. On $C^{\otimes l}$ the action factors through $S_M\wr S_l$ and $F$ is a genuine representation trivial on $A_M^l$. The slot permutations preserve each of the $l$ factors individually and act nontrivially on each of them even after restriction to the alternating group of slot permutations.
\end{lemma}
\begin{proof}
A proper nonzero invariant subspace for the block stabilizer transports to a proper invariant direct sum in $Y_{n,S}$. A system of imprimitivity on the block likewise transports to a finer system. Both are impossible. Let $q$ be the constant from Theorem~\ref{thm:blocks23}, enlarged so $V^{\otimes q}$ contains all $K$ types. This is possible by the character estimate of Theorem~\ref{thm:detpadding22}. An element of $H_{n-q}$ acting on the first $n-q$ slots and acting as a scalar on $D$ acts by the same scalar on all blocks by transitivity of the commuting last $q$ slots. By \eqref{eq:tail23}, every $Y_{n-q,T}$ occurs on restricting $Y_{n,S}$ to $H_{n-q}$. Its multiplicity is at least $\dim(S^*\otimes V^{\otimes q}\otimes T)^K>0$. Thus the element acts as that scalar on the entire $Z_{n-q}$. This space is closed under complex conjugation since the large isotypic components are distinguished by dimension and the full action is real. The scalar must therefore be $+1$ or $-1$. The block stabilizer has bounded index in $H_n$, and the order on each $Y_{n-q,T}$ has logarithm at least a positive constant times $n^2\log n$. More explicitly the intersection of $H_{n-q}$ with the stabilizer of $D$ has index at most $|H_q|$ in $H_{n-q}$. The kernel of its projective action on $D$ has image of size at most two on each $Y_{n-q,T}$ separately. Comparing the orders on just one of these modules and using Schur's lemma gives the stated projective bound.

\emph{The size of the alternating factor.}
We spell out the size estimates for a primitive linear image $\Gamma$, since a bound on the order of its scalar subgroup is unnecessary. Use the generalized Fitting subgroup $F^*(\Gamma)$ and the structure for primitive linear groups in \cite[Section~6, especially Proposition~6.2 and Corollary~6.7]{green21}. It is a central product of normal $p$-cores and quasisimple components, the latter permuted by conjugation. A quasisimple group is perfect with nonabelian simple central quotient. The restriction to $F^*(\Gamma)$ is isotypic. Its center acts by scalars, and its centralizer in $\Gamma$ lies in $F^*(\Gamma)$. Thus conjugation on $F^*(\Gamma)$ has kernel exactly $Z(\Gamma)$.

For each individual factor $Q$ of this central product let $b_Q$ be its degree in the irreducible type, after lifting to the direct product of the factors. The factor representation is faithful because the irreducible type of the isotypic restriction has the same kernel as the entire restriction. Pulling back along the product map is injective on each single factor, even if different factors share central elements. Consequently
\[
                   \sum_Q\log b_Q\le \log\dim D\le n\log r .
\]
A cyclic $p$-core is scalar. For a noncyclic $p$-core the structure is a central product of a cyclic scalar subgroup and an extraspecial group of order $p^{1+2s}$, with $b_Q\ge p^s$. The induced automorphisms fix the scalar centre pointwise. Their group has order at most $p^{2s(2s+3)}$, by the generator count preceding \cite[Eq.~(6.2)]{green21}. Thus all $p$-cores together contribute $O(n^2)$ to the logarithm of the conjugation image.

There are $O(n)$ quasisimple components, costing $O(n\log n)$ for their permutations. The automorphisms of a component $Q$ inject into those of $Q/Z(Q)$, since an automorphism trivial on the quotient differs from the identity by a homomorphism to the center and $Q$ is perfect. Thus $|\operatorname{Aut}(Q)|\le |Q/Z(Q)|^2$ by two-generation of the finite nonabelian simple quotient \cite[Corollary following Theorem~I]{gk21}. Only the existence of a generating pair is used, since the two images determine an automorphism. If $Q$ is not an alternating group, $\log |Q|=O((\log b_Q)^2)$ by \cite[Propositions~A.5 and A.6]{green21}. More precisely the faithful degree bound of Proposition~A.5 handles nonalternating simple quotients. For an alternating quotient of degree $m>15$ the only nontrivial quasisimple cover is the double cover, with faithful degree exponential in $m$ by Proposition~A.6(4)--(5). Its logarithmic order is $O(m\log m)$. The bounded degrees and their exceptional covers are absorbed into the absolute constant since $b_Q\ge2$. Thus the total contribution from these components is $O(n^2)$. For the actual alternating groups $Q=A_m$ one has $\sum_Q\log m=O(n)$ by the minimum degree bound. The projective order lower bound now forces some such $M\ge c'n\log n$.

Indeed if $M$ is the largest degree, the alternating contribution is at most $O(\sum_m m\log m)=O(Mn)$, counting factors with multiplicity. The product of the conjugates of one such $A_M$ is a normal direct product $N=A_M^l$ with $l=O(n/\log n)$. Its isotypic spaces in $D$ are permuted by $\Gamma$, so primitivity leaves just one type. The types on the $l$ factors are the same up to automorphism.
Choose a partition of $M$ giving one such factor type on restriction to $A_M$, or containing it in the split case. Its Specht dimension is at most $2r^n=\exp(o(M))$. After transposition the shape is $(M-h,\nu)$ with $|\nu|=h=o(M)$. Here and below we use the ordinary Young diagram rules \cite{fh15}. In particular we use the complex Specht classification and hook formula \cite[Theorems~4.36 and~4.53]{etingofrep17}. To check the restriction step, every $A_M$ type occurs by inducing to $S_M$ and using reciprocity. For an irreducible $S_M$ module $W$, the endomorphism dimension on restriction is $1+\dim\operatorname{Hom}_{S_M}(W,W\otimes\operatorname{sgn})$ since the coset module is $\mathbf1\oplus\operatorname{sgn}$. Thus the restriction is irreducible or splits into two distinct irreducibles of equal degree, exchanged by an odd permutation. A sign twist transposes the shape. Indeed it exchanges row symmetrization and column antisymmetrization for the transposed tableau, reversing their order. The two products of the orthogonal symmetrizers in opposite orders generate equivalent left ideals, since they are adjoints and have equal ranks in each simple matrix summand. To see this estimate, if the larger of first row and column is at most $M/10$, the hook formula gives dimension at least $M!/(M/5)^M$, impossible. Otherwise put the longer one on top. If $h$ were linear along a subsequence, keep the full first row of length $a$ and a subdiagram of the tail of size $s=\min(h,\lfloor a/3\rfloor)$. Fill the first $s$ top boxes first. Interleaving the remaining first-row boxes and a fixed standard filling of the tail gives at least $\binom as$ standard tableaux, each extendible to the full shape. This too is exponential. In particular the shape is eventually nonsplit.
For $M>15$, $\operatorname{Aut}(A_M)=S_M$ \cite[Proposition~A.6(3)]{green21}. Choose the same extension $C$ to $S_M$ on all factors. Conjugation gives $\Gamma\to S_M\wr S_l$, hence a genuine action on $C^{\otimes l}$ restricting to the prescribed $N$ action. On $F=\operatorname{Hom}_N(C^{\otimes l},D)$ use composition on the output and inverse composition on the input. Evaluation is equivariant, and $N$ acts trivially on $F$.

\emph{A total bound on the depth.}
Keep the first $h$ boxes of the top row first, then interleave the remaining top row with any one standard filling of the lower diagram. Thus
\[
 2^h\le\binom{M-h}{h}\le\dim C,\qquad
 2^{lh}\le(\dim C)^l\le\dim D\le r^n.
\]
The first bound holds once $M-h\ge 2h$, by choosing one member from each of $h$ disjoint pairs. This holds eventually since $h=o(M)$. Hence
\begin{equation}\label{eq:depth}
 lh\le n\log_2 r,\qquad lh/M=O(1/\log n).
\end{equation}

\emph{A low-rank average.}
Transport the tensor coordinates on $D$ to every block by coset representatives. Denote by $\mathcal B_{D,i}$ the full matrix algebra on factor $C_i$ tensored with identities on the remaining factors and on $F$, extended by zero outside the block. The finite family of these algebras is permuted by conjugation by $H_n$. Indeed the transition between two chosen identifications is in the block stabilizer, whose action was just described. Slot permutations fix each block by Theorem~\ref{thm:blocks23}. Even slot permutations fix every factor as a position, since a homomorphism $A_n\to S_l$ is trivial for large $n$ by simplicity and $l<n$.

Suppose some $\mathcal B_{D,i}$ is fixed pointwise by conjugation by $A_n$. Let $\mathcal U$ be the linear span of all such pointwise fixed factor algebras. If $g$ is supported on at most $q$ slots, it commutes with even permutations of the complement. They fix the transported algebra pointwise. The kernel of the $A_n$ action on that algebra contains this nontrivial subgroup and hence equals $A_n$. Thus $\mathcal U$ is stable under all bounded placements. Any ordered placement of $q$ slots can be moved to the first $q$ by an even permutation, adjusting parity on two spare slots. Since $A_n$ acts trivially on $\mathcal U$, the conjugation action of the subgroup generated by these placements on $\mathcal U$ is precisely that of the first $H_q$. Choose $q$ large enough also for the irreducibility following \eqref{eq:tail23}. Here $q$ is fixed before letting $n$ grow. In particular if $\pi$ is even and $h\in H_q$, then on $\mathcal U$ we have $\operatorname{Ad}_{\pi h\pi^{-1}}=\operatorname{Ad}_h$, since both $X$ and $hXh^{-1}$ in this calculation lie in $\mathcal U$.

Take a rank-one projection in the selected factor, tensored with the indicated identities and extended by zero, giving $P_0$ of rank $\dim D/\dim C$. Its average over the first $H_q$ commutes with the entire generated subgroup on $Y_{n,S}$. Writing $Y=Y_{n,S}$, irreducibility and the trace give
\[
 \frac1{|H_q|}\sum_{h\in H_q}hP_0h^{-1}
       =\frac{\dim D}{\dim C\,\dim Y}\,I_Y .
\]
The rank of the right side is $\dim Y$ even when its scalar coefficient tends to zero. Subadditivity of rank yields
\[
 \dim Y_{n,S}\le |H_q|\,\dim D/\dim C,
\]
impossible since $\dim C\ge M-1$. Hence every factor sees a nontrivial action of even permutations.

Finally a transposition of slots cannot exchange two $C$ factors for large $n$. Its conjugation fixes the action of all even permutations on the other $n-2$ slots, so a priori those actions could be identified. Instead, the normalized trace of the transposition on $Y_{n,S}$ tends to $1/r$ by the character estimate in Theorem~\ref{thm:blocks23}. All its blocks have the same trace for this transposition by transitivity on blocks of any disjoint $q$ slots. A nontrivial permutation of the tensor factors on $D$ would give absolute normalized trace at most $1/\dim C$ by the cycle trace formula, a contradiction. Transpositions generate all slot permutations.
\end{proof}

\subsection{Fixed subsets in the induced representation}\label{sec:close23}

We now complete the proof of Theorem~\ref{thm:close23}. The subset projections commute before compression. After compression we need commutation only in the limit on each fixed set of positions.
\begin{proof}[Proof of Theorem~\ref{thm:close23}]
Use Theorem~\ref{thm:detpadding22}, Theorem~\ref{thm:blocks23} and Lemma~\ref{lem:stand23}. Fix $S\in\operatorname{Irr}(K)$. For each sufficiently large $n$ put $Y=Y_{n,S}$ and choose a system of blocks of maximal size in number. Take the representation $D=C^{\otimes l}\otimes F$ of a block stabilizer as in Lemma~\ref{lem:stand23}, with the image of that stabilizer understood. Use invariant Hermitian metrics and unitary intertwiners throughout. The bounds needed below are $lh/M=o(1)$ from \eqref{eq:depth} and $h=o(M)$ for the shape $(M-h,\nu)$ of $C$.

\emph{An extension of vanishing relative codimension.}
The Specht factor $C$ embeds into
\[
    \widetilde C=\operatorname{Ind}_{S_{M-h}\times S_h}^{S_M}
                         (\mathbf1\otimes[\nu]).
\]
Here is a direct verification of this instance of the Pieri rule. Write $a,b$ for row symmetrization and column antisymmetrization of the whole diagram and $a_\nu,b_\nu$ for the same operators on the lower diagram. Use normalized averages. With $a_0$ the first-row average, $a=a_\nu a_0$ and $b b_\nu=b$. Consequently
\[
  ba=b(b_\nu a_\nu a_0),\qquad
  \C[S_M]ba\subseteq\C[S_M]b_\nu a_\nu a_0.
\]
The left ideal on the left is $C$ by the adjoint observation above. The one on the right is the indicated induction by decomposing the group algebra over coset representatives of the subgroup $S_{M-h}\times S_h$. The induced space is an orthogonal sum of fibres of dimension $\dim[\nu]$, one for each $h$-subset of the $M$ letters. The fibres are permuted, and a permutation fixing a subset pointwise acts as the identity on its fibre. If $\nu'_j$ are the column lengths of $\nu$, the hook formula gives
\[
 \frac{\dim C}{\dim\widetilde C}
  =\frac{\dim[M-h,\nu]}{\binom Mh\dim[\nu]}
  =\prod_{j=1}^{\nu_1}
       \left(1+\frac{\nu'_j}{M-h-j+1}\right)^{-1}
  \ge \exp\!\left(\frac{-h}{M-2h+1}\right)\ \longrightarrow\ 1.
\]
Only the top-row hook lengths change from those of a single row and the lower diagram.

Replace every $C$ factor by $\widetilde C$ using the same embedding and the same action through $S_M\wr S_l$. Leave the action on $F$ unchanged. This extends the representation of the block stabilizer, since the permutation action on the $l$ factors and the conjugation action on their letters in Lemma~\ref{lem:stand23} are genuine. Induce to $H_n$, calling the resulting space $\widetilde Y$. Inducing the original block gives $Y$ itself, since its translates are exactly the blocks of an orthogonal direct sum. Thus $Y\subseteq\widetilde Y$ equivariantly, and for the orthogonal projection $P$ onto it,
\[
              \operatorname{rank}(I-P)=o(\dim Y).
\]
The summands of $\widetilde Y$ have labels consisting of a block and one $h$-subset for each of its $l$ labelled factors. On each label the fibre also contains $F$.

\emph{Commuting projections before compression.}
For $g\in H_n$ let $Q(g)$ be the diagonal projection onto the following labels. The block must be fixed by $g$, each of its factors must be fixed as a factor, and the permutation on the letters in each factor must fix every element of its selected subset. This last requirement is pointwise, not just setwise. The projections commute for all $g$. They satisfy
\[
             Q(aga^{-1})=a Q(g)a^{-1}\quad(a\in H_n),
\]
since transport of blocks induces bijections of the labelled factors and of their letter sets. This assertion also follows by choosing coset representatives in the induced representation. A change of representative at a fixed block conjugates the stabilizer action by a member of the wreath product on the letters.

Write $B_n(g)=P Q(g)|_Y$ and use the normalized Hilbert--Schmidt norm \[\|L\|_{2,Y}^2=\operatorname{Tr}(L^*L)/\dim Y.\] These positive contractions are exactly covariant, and uniformly in $g,h'\in H_n$ satisfy
\begin{equation}\label{eq:comp23}
  \|B_n(g)^2-B_n(g)\|_{2,Y}
          +\|[B_n(g),B_n(h')]\|_{2,Y}=o(1).
\end{equation}
Indeed every error term has the form $\pm P Q(g)(I-P)Q(h')P$ restricted to $Y$, of operator norm at most one and rank at most $\operatorname{rank}(I-P)$.

\emph{The limit on fixed positions.}
For $g\in H_j$ on the first $j$ slots, covariance implies that $B_n(g)$ commutes with $H_{n-j}$ on the remaining slots. Apply the restriction in Theorem~\ref{thm:blocks23} to
\[
 (S^*\otimes V^{\otimes j}\otimes Z_{n-j})^K
    =\bigoplus_T (S^*\otimes V^{\otimes j}\otimes T)^K\otimes Y_{n-j,T}.
\]
As there, the restriction is induced by a unique positive contraction
$b_{j,n}(g)\in\operatorname{End}_K(S^*\otimes V^{\otimes j})$. It is compatible with increasing the initial set by identity positions and with local conjugations. For fixed $j$ every nonzero multiplicity space in this display is tensored with a module of dimension at least $c_j\dim Y$ for some $c_j>0$, by Theorem~\ref{thm:detpadding22}. Hence each error in \eqref{eq:comp23}, evaluated in the multiplicity spaces, tends to zero even in operator norm. In fact the squared Hilbert--Schmidt norm of each such matrix is at most $1/c_j$ times the squared normalized norm on $Y$. This applies also to any two fixed overlapping placements, by taking $j$ large enough to include both. Indeed $\dim Y_{n-j,T}/\dim Y_{n,S}\ge\dim T/(2r^j\dim S)$ eventually for fixed $j$.

Take simultaneous limits on a diagonal subsequence for all fixed $j,g$. The limits form commuting projections satisfying the hypotheses of Lemma~\ref{lem:record23}, and hence each is zero or the identity. The subspace discarded in the restriction has dimension $O_j(\theta^{n-j})=o(\dim Y)$ by \eqref{eq:tail23}. Consequently the normalized trace of $B_n(g)$ tends along this subsequence to zero or one for each fixed local $g$. The same holds for $\operatorname{Tr} Q(g)/\dim\widetilde Y$ with the same limit, since the omitted orthogonal complement has relative dimension tending to zero.

\emph{What a transposition fixes.}
Take the transposition $\sigma$ of the first two slots. It preserves every block and every factor by Lemma~\ref{lem:stand23}. Its normalized trace on $Y$ tends to $1/r$ by the character calculation of Theorem~\ref{thm:blocks23}, and the same holds on $\widetilde Y$ by relative codimension. Only setwise fixed labels contribute to the latter trace, with each contribution bounded in modulus by the fibre dimension. For any permutation on $M$ letters the fraction of $h$-subsets fixed setwise but not pointwise is at most $h/(M-h)$ for large $M$. Sample the subset in random order without replacement. If there is a first moved letter, its image is different and cannot have been seen earlier, since earlier letters were fixed. Conditional on the prefix through this letter, the probability of including its image later is at most $h/(M-h)$. A union bound over the $l$ factors therefore gives
\[
        \frac{|\operatorname{Tr}_{\widetilde Y}\sigma|}{\dim\widetilde Y}
           \le \frac{\operatorname{Tr} Q(\sigma)}{\dim\widetilde Y}
                     +\frac{lh}{M-h}.
\]
The error tends to zero. Thus the limiting scalar for $\sigma$ is one. All subsequent limits can be taken on this same subsequence. The uniform estimates involve a fixed number of slots, even though the block representations and the number of their factors can change with $n$.

There are boundedly many equal blocks. It follows that on every block, in each individual factor, the fraction of subsets fixed pointwise tends to one. On their fibres the action on $\widetilde C$ is the identity, so the normalized trace on $C$ tends to one as well. The same holds for all fixed transpositions by conjugation, since slot permutations preserve the individual factors. For any fixed $k$, on every such $C$ the normalized characters of all elements of $S_k$ now tend to one. Indeed normalized Hilbert--Schmidt distance to the identity for a unitary has square twice one minus twice its real normalized trace, and this distance is subadditive on products.

\emph{A forbidden alternating tensor.}
Put $k=r+1$. On a chosen block write $D=C\otimes D'$ separating one of the Specht factors. The normalized character of $D$ on $S_k$ tends to that of $V^{\otimes k}$ with its ordinary slot action. This holds on $Y$ by the same character calculation, and all block traces agree because a disjoint copy of $H_q$ acts transitively on the blocks and commutes with $S_k$. Hence the normalized character of $D'$ alone tends to the normalized character of $V^{\otimes k}$. Every irreducible of $S_k$ except the sign occurs in $V^{\otimes k}$ by Schur--Weyl duality \cite[Theorem~4.57]{etingofrep17}. Directly, for a diagram with at most $r$ rows, fill row $i$ with basis vector $e_i$. Its tensor is fixed by the row average, and column antisymmetrization is nonzero since the entries in each column are distinct. Thus its Specht ideal acts nontrivially. Only the sign diagram has more than $r$ rows. Each of these irreducibles therefore occurs in $D'$ for large $n$, by character inner products on the fixed finite group. Indeed for each such type $T$ its multiplicity divided by $\dim D'$ tends to $[V^{\otimes k}:T]/r^k>0$. There are finitely many types, so the threshold can be taken common, even if the constituent selected from $C$ varies with $n$.

By Lemma~\ref{lem:stand23} the action of even slot permutations on $C$ is nontrivial. Its restriction to $S_k$ is nontrivial, since transpositions generate $S_n$ and are conjugate. Choose a nontrivial irreducible constituent $U$ of that restriction. Then $U^*\otimes\operatorname{sgn}$ is not the sign and occurs in $D'$. Their tensor product contains the sign. This is impossible in $D$, a subspace of a representation appearing in $V^{\otimes n}$, since the antisymmetrizer on the first $r+1$ slots vanishes.
\end{proof}

\section{Arbitrary auxiliary types and a test on one register}\label{sec:unrestricted23}

We return to the original projected family. We will check both inputs of Theorem~\ref{thm:close23} without assuming that a restricted family inherits dense purification.

\subsection{Removing an independent spectator image}\label{sec:fiber23}

Fix a nontrivial projected system $X$ and any one finite bundle of auxiliary systems $C$. In the next lemma the alphabet has two labelled letters, even if the physical systems have common factors. Write $V_X,V_C$ for their real projected spaces with the invariant product metric. Use the polytopes on all $X^iC^j$, with the finite transitive groups $G_{i,j}$, including zero exponents. For the purposes of the lemma one needs only the following data. Products of vertices are vertices. The groups are orthogonal, preserve normalization, contain all placements and slot permutations of like letters, and are transitive on the vertices of each spanning polytope. Marginals belong to the corresponding polytopes. On every complement there are spanning binary tests whose conditional substates belong to the corresponding cones. These properties hold initially by projection. They will continue to hold under the reductions below. We use the convention that the invariant mean has norm one and is dual to the unit row.

\begin{lemma}[Restriction to one spectator fibre]\label{lem:fiber23}
There is a finite sequence of restrictions of the spectator, leaving the spaces and polytopes on all $X^i$ unchanged, after which every real admissible subspace of dimension greater than one for the letter $Z=XC$ contains $x\otimes m_C$ for some $x$ independent of $m_X$. Here admissibility uses the groups $G_{n,n}$ of the resulting data.

For each $i,j$ the set of $X^i$ marginals of vertices on $X^iC^j$ remains exactly the original one. More strongly, every channel on $X^i$ obtained by adjoining a vertex of $C^j$, acting by $G_{i,j}$ and discarding $C^j$ is still obtained in this way. The same holds on retaining any subset of the $X$ positions.
\end{lemma}
\begin{proof}
Let $Q$ be orthogonal projection onto a counterexample to the desired admissibility statement. Commutation of $Q^{\otimes2}$ with exchange of the two $X$ slots makes $Q$ a simple tensor of matrices, by the two by two minors. Since $Q$ fixes the product mean, its two factors can be taken to be the compressions by insertion and contraction of the opposite mean. They are orthogonal projections and the first has rank one. Thus
\[
              Q=P_X\otimes R,\qquad
              P_X=m_Xm_X^{\mathsf T},\qquad \operatorname{rank}R>1 .
\]
By padding to a common exponent, $P_X^{\otimes i}\otimes R^{\otimes j}$ commutes with each $G_{i,j}$. It follows that the map
\[
               z\longmapsto \pi_{i,j}(z)=R^{\otimes j} z_{C^j}
\]
is equivariant for an orthogonal action on its image. Its image polytope is the same as for $i=0$, by marginalization and products. Every vertex maps to a vertex, by transitivity and the common norm. In particular $G_{0,j}$ acts transitively on the image vertices.

Fix one vertex $p$ of the $R$ image of the single spectator polytope. Let $F$ be its inverse image in that polytope and put $U=\operatorname{span}_{\R} F$. This is a proper subspace since the image has dimension greater than one in linear span. On $X^iC^j$ restrict to
\[
                    \pi_{i,j}(z)=p^{\otimes j}.
\]
This is a nonempty face, since a product of vertices over $p$ maps to the indicated image vertex. It is equivalently the condition $Rz_{C_s}=p$ for each spectator position $s$. Indeed for one such position condition on its complement. Each nonzero conditional substate, normalized, must project to $p$ by extremality. Spanning of the tests gives both that the position lies in $U$ in linear span and that applying $R$ there gives the product of $p$ with the complementary marginal. Iterating gives the equivalence. Consequently the restricted face spans precisely $V_X^{\otimes i}\otimes U^{\otimes j}$, using products for the reverse inclusion.

Use the restrictions of the stabilizers of $p^{\otimes j}$ in the image action. They are transitive on vertices of the face, since any original transformation between two such vertices stabilizes their common image. Placements preserve the larger face by the one-position characterization and marginalization. Products and marginals persist. The former tests restrict to spanning tests, and conditioning on any complementary positions preserves the required local images by extremality. For the metric on $U$, let $v$ be the orthogonal projection of $m_C$ to $U$. This is the dual of the restricted unit. Its invariant line is the only fixed line of vectors fixed pointwise, since the vertex orbit spans. The normalized mean is therefore $v/\|v\|^2$. Multiply the restricted metric by $\|v\|^2$ per spectator position to restore the convention on means.

For any original vertex $z$ on $X^iC^j$, a transformation of $C^j$ alone carries $\pi_{i,j}(z)$ to $p^{\otimes j}$ without changing its $X^i$ marginal. For an original spectator vertex $y$ and gate $g$, choose a spectator transformation $a$ carrying the image of $y$ to $p^{\otimes j}$. The gate $g(I\otimes a^{-1})$ sends the latter image to one fixed image vertex by equivariance. Choose a spectator transformation $b$ carrying this output image back to $p^{\otimes j}$. Then $(I\otimes b)g(I\otimes a^{-1})$ restricts to the face and, with spectator $ay$, gives precisely the original channel after discarding the spectator. Conversely the restricted experiment is an original one. The spectator dimension decreases strictly at each step, proving termination and the assertions. In this construction the face is fixed before $y$ and $g$ are specified. The correcting gates $a,b$ may depend on $y,g$, but they are independent of the input on $X^i$. Indeed the projected spectator label of every $t\otimes ay$ is $p^{\otimes j}$ for normalized $t$. Equivariance fixes the output label for all such $t$, and $u_{C^j}b=u_{C^j}$ removes the final correction. The identity of channels on the spanning base is therefore an identity of linear maps. At later stages only these identities and the unchanged $X$ spaces are needed.
\end{proof}

In particular any finite collection of tests of rows on $X$ by such channels, with any fixed number of input and retained $X$ positions, can be kept simultaneously by first bundling their finitely many auxiliaries into $C$ and padding unused positions. This observation concerns tests in which the auxiliary input is fixed. A rank condition on an uncontracted spectator index need not be witnessed after restricting to one fibre.

\paragraph{Contractions on the restricted faces.}
Use the closed operation cones generated by preparations in these faces, restrictions of the original binary outcomes and their complements, the face stabilizers, permutations, identities and discarding, under compositions, tensor products and positive sums. Each generator preserves positivity with every remaining spectator. For a test this follows by the conditioning argument in Lemma~\ref{lem:fiber23}. For a stabilizer it follows from the placement assertion there. The property passes to the generated cones by linearity, composition and closure. In particular every induced test is nonnegative with spectators. Normalized means are interior to the preparation cones by transitivity and spanning, and units are interior to the test cones since the restricted binary outcomes span and have complements. Consequently the mean projection is interior both to the cone of sums of preparation-test outer products and to the operation cone.

Use $\mathcal T_A$ of Section~\ref{sec:tilt22} with these preparations and tests and arbitrary remaining auxiliary words. Concretely, $T(z,h)=\operatorname{Tr}_B(zh)$ is implemented by preparing $z$ on $AB$ and using $h$ on the input together with $B$. Products and reversible conjugations preserve the resulting closed cone. If $A=A_1A_2$ and $L$ is any generated endomorphism on $A_2$, then
\[
 \operatorname{Tr}_{A_2}\!\left[T(z,h)(I_{A_1}\otimes L)\right]
     =\operatorname{Tr}_{A_2B}\!\left[
            \big((I_{A_1}\otimes L\otimes I_B)z\big)h\right]
       \in\mathcal T_{A_1}
\]
by cyclicity on the contracted positions. The fully contracted scalar is nonnegative. This extends by closure and includes ordinary partial traces at $L=I$. These are all the operational properties of the cones used in the entropy and localization arguments of Theorems~\ref{thm:tilt22} and~\ref{thm:additive22}. Isolation of the mean projection, when used, is a separate algebraic requirement.

\begin{lemma}[Every nonconstant spectator row can depend on the prescribed system]\label{lem:hidden23}
Use the two-letter data of Lemma~\ref{lem:fiber23}. Let $\mathcal K_C\subset V_C^*$ be the real space of rows $k$ such that for all $i\ge0$, $j\ge1$ and $g\in G_{i,j}$,
\[
       (u_X^{\otimes i}\otimes k\otimes u_C^{\otimes(j-1)})g
                 \in u_X^{\otimes i}\otimes(V_C^*)^{\otimes j}.
\]
Then $u_X^{\otimes i}\otimes\mathcal K_C^{\otimes j}$ is invariant under $G_{i,j}$ for every $i,j$. In the data after the restrictions of Lemma~\ref{lem:fiber23}, $\mathcal K_C=\R u_C$. The corresponding assertion for complex rows holds with $\C u_C$.
\end{lemma}
\begin{proof}
The space contains the unit and is invariant under $G_{0,1}$ by composition. Hence the restriction of every spectator vertex to $\mathcal K_C$ is a vertex of the restriction image. Indeed the restricted orbit spans its convex hull and is transitive, so every point of the orbit is extreme.

Fix $i,j\ge1$, $g\in G_{i,j}$, and let $t$ act on the $X$ positions alone by an element of $G_{i,0}$. For every single-position placement $k_s$ of a row in $\mathcal K_C$ padded by units, $k_sgt=k_sg$ by definition and slot permutations. Thus $gtg^{-1}$ fixes each of these rows. It also fixes every product of them on distinct spectator positions. To see this, apply the conjugate to a product of local vertices. Each spectator restriction is unchanged and is a vertex. Conditioning on the complement of one position shows that its joint restriction on that position and the full complement factors, because every nonzero conditional substate has this same normalized restriction, and the complementary tests span. Repeating on the remaining marginal gives the product of the original restrictions. The product vertices span, proving the asserted equality of rows.

Consequently for every $f\in\mathcal K_C^{\otimes j}$ the row
$(u_X^{\otimes i}\otimes f)g$ is fixed by all $t$. Averaging $t$ projects onto the unit row on $X^i$, by transitivity on the spanning vertex orbit. We have therefore obtained
\[
                  (u_X^{\otimes i}\otimes f)g
                           =u_X^{\otimes i}\otimes F
\]
for some spectator row $F$. For $i=0$ this form is automatic.

To identify $F$, retain one spectator position and contract all its other positions against arbitrary vectors. Denote the resulting one-position row by $a$. Append $i'$ fresh $X$ positions and $j'-1$ fresh spectator positions with unit padding, and apply any $h\in G_{i',j'}$ to the retained position and these fresh positions. Before the contractions this is a pullback of the original product-space row by the composite of the padded $g$ and the placed $h$. The preceding paragraph applies at size $(i+i',j+j'-1)$, since the extra spectator factors in the initial row are units. Thus the composite ignores all $X$ positions. Contract the original $X$ positions with their means and the other original spectator positions with the chosen vectors. These contractions commute with $h$, so the padded pullback of $a$ by $h$ ignores all the fresh $X$ positions. This proves $a\in\mathcal K_C$. The slice property at every position gives $F\in\mathcal K_C^{\otimes j}$, as is immediate in a basis extending one of $\mathcal K_C$. Inverses give invariance.

By the invariant product metric the metric dual of $u_X\otimes\mathcal K_C$ is a real admissible subspace on $XC$ contained in $m_X\otimes V_C$. After the restrictions it must be the mean line. Finally the defining equations for $\mathcal K_C$ are real, so the complex assertion follows by taking real and imaginary parts.
\end{proof}

\subsection{A condition involving only one retained type}\label{sec:local23}

For a nontrivial projected system $X$ consider a complex row $f$ on its projected real state space, extended complex linearly. With $i\ge 1$, an arbitrary auxiliary $B$, a projected input state $y$ on $B$ and $g\in G_{X^iB}$, write
\begin{equation}\label{eq:response23}
     J_{i,B,y,g}f(t)=
       (f\otimes u_{X^{i-1}B})g(t\otimes y)
             \qquad(t\in F_X^{\otimes i}).
\end{equation}
A product here is a simple tensor over the $i$ separate $X$ positions. We include zero when testing for a product by the vanishing of two by two minors. Complex rows are pairs of real statistics and do not entail complex probabilities. The question is whether there exists a nonconstant row all of whose responses are products or zero. Here a constant row is a scalar multiple of the unit. In the following sections a nonunit line means a projective line different from the unit line. The quantifier over $B$ is unrestricted.

\begin{theorem}[An obstruction on every fixed type]\label{thm:local23}
Assume $\LT$, dense existence and pure transitivity of the reversible closures. If the compatible complex geometry or $\mathcal Q=\CP$ fails, then on \emph{each} nontrivial projected $X$ there is a nonconstant complex row all of whose responses in \eqref{eq:response23} are products or zero. Consequently it suffices to exclude such a row on one $X$. In testing the condition it suffices to take vertex inputs on arbitrary auxiliaries.
\end{theorem}
\begin{proof}
The vertex-input assertion follows by adjoining further registers. Testing only the vertices of a single auxiliary would be insufficient on linear-algebraic grounds. For example a linear map can send two basis vectors to $e_1\otimes e_1$ and $e_2\otimes e_2$ and their midpoint to a tensor of rank two. Approximate $y$ by a marginal of a projected vertex, apply $g$ with identities on the extra registers and discard them. The set specified by the minors is closed. For a given $i,B,y,g$ first choose vertices on $BB_t$ with $B$ marginals $y_t\to y$. The padded test on those vertices is exactly $J_{i,B,y_t,g}$, converging in the fixed space of rows on $X^i$. Neither $i$ nor $g$ varies in this passage. This use of density cannot in general be replaced by convexity of the set of products.

Suppose there is no such row for $X$. Finitely many vertex-input tests already suffice. Indeed take all the minors of \eqref{eq:response23} in the finitely many complex coordinates of $f$. The ideal they generate is generated by a finite sublist, so its common zero set is unchanged. Bundle the finitely many auxiliaries into $C$.

Include one more auxiliary in $C$. Fix the metric on $X$ simultaneously for all candidate spectators by Theorem~\ref{thm:metricprod19}, using the separate types as letters and swaps to identify equal positions. This choice precedes the choice of the near-mean witness. The least covariance eigenvalue below is taken in this metric. In the product metric let $\lambda>0$ be the smallest eigenvalue of the covariance matrix of the uniform vertices of $X$ on the orthogonal complement of the mean. This is positive by spanning. By density choose a projected vertex on $XC$ with marginal $x$ satisfying
\begin{equation}\label{eq:meanwitness23}
                         \|x-m_X\|^2<\lambda .
\end{equation}
Padding the finite list by vertices does not change the tests or this marginal. Apply Lemmas~\ref{lem:fiber23} and~\ref{lem:hidden23}. Use $C$ for the final spectator, possibly trivial. All the specified tests and the marginal survive, although their implementing transformations may have changed.

\emph{No product direction on the combined letter.}
Set $Z=XC$. If a nonconstant row on $Z$ has only product pullbacks on $Z^n$ after padding by units and applying $G_{n,n}$, each of its one-letter factors after any such pullback enjoys the same property. Indeed one can act on the factor with fresh letters and contract away the other positions. Each such factor is itself a product over $X,C$, since swapping the $X$ part with that of a fresh mean-padded letter tests the rank of the $X,C$ flattening. A nonunit $X$ factor would pass all the specified product tests, a contradiction. To see this even for a factor accompanied by a nonunit $C$ row, reserve that spectator separately, use fresh spectators for the test, pad the two multiplicities to equality and contract the reserved position with a vector giving a nonzero scalar. The resulting $X$ response must be a product or zero. Hence all the pullbacks ignore all $X$ positions. This contradicts Lemma~\ref{lem:hidden23} for the original nonunit $C$ factor.

\emph{Verification of the second input.}
On powers of $Z$ use the projected operations constructed after Lemma~\ref{lem:fiber23}. Take a minimal real admissible subspace of dimension $d>1$ on this letter with orthogonal projection $Q$. Any placement on unequal numbers of $X$ and $C$ slots embeds into a power of $Z$ by adjoining identities to the shorter list and permuting slots. On rows the extra factors are units and can be removed by evaluation at the means. The first condition of Theorem~\ref{thm:close23} was just established. Equivalently, for the contraction argument we may use only auxiliary powers of $Z$. An auxiliary word of unequal counts is completed by product preparations on the missing positions and unit effects on them. Its contraction is unchanged since each extra pairing is one. No density on the reduced faces is invoked.
This projection $Q$ commutes in tensor powers with all groups by unitarity. Exchange of the two $X$ positions implies $Q=Q_X\otimes Q_C$ as in Lemma~\ref{lem:fiber23}, with both factors fixing their means. If $Q_X$ had rank one, any nonconstant row on $\operatorname{ran}Q=m_X\otimes\operatorname{ran} Q_C$, extended by $Q$, would give a nonconstant complex row in the forbidden spectator space of Lemma~\ref{lem:hidden23}, by padding. Thus $Q_X$ has rank at least two. The distance squared from the mean of the $Q_X$ image of each $X$ vertex is constant and at least $\lambda$, by averaging and the covariance bound. The $Q_X$ image of $x$ in \eqref{eq:meanwitness23} is therefore not an image vertex.
The image under $Q$ of the chosen joint vertex is a vertex by transitivity and equal lengths. It is different from every product of projected local vertices by its first marginal. The products are themselves vertices and already include $d$ complex linearly independent vectors. The image polytope thus has more than $d$ vertices, giving the second condition already at $k=1$. Theorem~\ref{thm:close23} gives the contradiction.
\end{proof}
\section{Finite lists of compatible product directions}\label{sec:lists}
\subsection{Product rows with arbitrary spectator insertions}\label{sec:rigid23}

Work in the projected failure alternative. Fix a nontrivial $X$, write $V_X$ for its projected space and use complexified rows with the dual product metric normalized as after Theorem~\ref{thm:metricprod19}. In particular $u_X$ has norm one and the orthogonal projection onto its line is evaluation at $m_X$ followed by multiplication by $u_X$.

For $k\ge1$ let $D_k$ be the projective set of nonzero rows $a$ on $X^k$ with the following property. For every $i\ge k$, every auxiliary system $Y$, every $g\in G_{X^iY}$ and every normalized $y\in\Delta_Y^0$, the row
\begin{equation}\label{eq:mixrow23}
    (a\otimes u_{X^{i-k}Y})g(I_{X^i}\otimes y)
\end{equation}
is zero or a product of $i$ one-position rows. Include the trivial auxiliary. These are closed complex algebraic sets, by the two by two minors of the flattenings. For fixed $g$ the requirement extends to arbitrary complex $y$, since the minors are homogeneous polynomials and the cone on the normalized base has interior. Put $D_X=D_1$.

\begin{lemma}[Centred directions and repeatable factors]\label{lem:repeat23}
Every nonunit direction in $D_X$ vanishes on $m_X$. If $D_X$ contains such a direction, then some nonunit $b$ satisfies $[b^{\otimes k}]\in D_k$ for every $k$.
\end{lemma}
\begin{proof}
For each full padded pullback of a member of $D_k$, the linear space of contractions on its entire auxiliary consists of products and zero. A linear space of simple tensors and zero varies in at most one tensor position. In fact two independent members must agree projectively outside one position by flattening their sum, and comparison with both forces the same fixed factors for every other member. Thus the full pullback itself splits off all but at most one of the $X$ factors, leaving the possible exceptional position joined to the auxiliary. Consequently contraction of the auxiliary together with any omitted $X$ slots against one arbitrary joint vector still gives a simple tensor or zero on the retained $X$ slots. Explicitly, denoting the full pullback by $P$, one has after reordering
\[
 P=\Big(\bigotimes_{r\ne s}p_r\Big)\otimes P_{sY}.
\]
To see this, expand in a basis of the auxiliary dual. Every coefficient lies in the same fixed-factor subspace. If the exceptional slot $s$ is retained, a joint contraction leaves a single row there. If it is omitted, only a scalar multiplies the remaining fixed factors. The dimension-one image case permits any choice of $s$.

The nonzero rows obtained by \eqref{eq:mixrow23} belong projectively to $D_i$. Indeed a further action with fresh positions and a fresh auxiliary can be composed before the contraction on $Y$, using the product of the two auxiliary inputs. Any subproduct of a resulting product belongs to the respective $D$ by contracting the other factors at inputs giving nonzero values. More generally the one-position slices of the full pullback, contracting every other position against an arbitrary joint vector, belong to $D_X$ whenever nonzero. For this last assertion leave all other old positions untouched in the subsequent test. Apply the preceding splitting to the combined pullback before contracting these old positions jointly with the auxiliaries. More precisely, let $R$ be the retained positions, $O$ the other old positions including the old auxiliary, and $w$ any vector on $O$. Append fresh $X$ slots $N$ and a spectator $Z$. For a gate $h$ on $RNZ$ the new test on the slice $P(\,\cdot\,\otimes w)$ at spectator input $z$ equals
\[
 \big[(P\otimes u_N\otimes u_Z)(h\otimes I_O)\big]
                (\,\cdot\,_{RN}\otimes w\otimes z)
\]
up to canonical permutations. The bracket is one padded pullback of the original member of $D_k$. Its splitting applies with all old and new $X$ positions still present, and with the old auxiliary together with $Z$ as spectator. In particular no factorization of $w$ across the omitted positions is used.

The unit is isolated in $D_X$. Otherwise take secants of representatives normalized to mean one and tending to the unit. After rescaling their differences to norm one and passing to a limit, one obtains a nonzero centred row $a$. For every test \eqref{eq:mixrow23} with $i=2$ and normalized $y$, the derivative at the product of the units has zero component on the product of the two centred subspaces. This follows directly by differentiating the minors, or by recovering the two normalized factors by insertion of the means. Spanning in $y$ now rules out a joint term on both copies for every full pullback of $a$. A nonzero real or imaginary part contradicts Theorem~\ref{thm:spread21}.

Start from any nonunit direction $f\in D_X$. One can produce full pullbacks with a nonzero coefficient on arbitrarily many simultaneously centred $X$ positions. Indeed in a basis of the unit and centred rows, fix all indices except one active $X$ index at a chosen nonzero coefficient. Apply Theorem~\ref{thm:spread21} to a nonconstant real or imaginary part of the resulting one-site row, using a fresh $X$ and a fresh auxiliary. Fixing the remaining old indices commutes with this action. This increases the number of simultaneously active positions by one.

By the splitting above, a coefficient with $t$ simultaneously centred indices gives at least $t-1$ nonunit separated factors in $D_X$.

Normalize $f$ and the separated factors to norm one. The remaining joint factor also has norm one by orthogonality of the action and the product metric. On the compact set of nonunit directions of $D_X$ the absolute value at $m_X$ for a unit representative is bounded by some $\rho<1$, by isolation and equality in Cauchy--Schwarz. Evaluation of the full pullback at the product mean therefore gives
\[
                        |f(m_X)|\le \rho^{t-1}.
\]
This proves centring. By compactness, some nonunit $b$ has arbitrarily many separated factors from a single pullback in each of its neighbourhoods. Otherwise a finite subcover would bound their total number. Taking limits of $k$ selected factors and using the subproduct property and closedness proves the assertion for every $k$. For precision, count positions with multiplicity. In a ball of radius $1/n$ about that same line $[b]$, choose $n$ factors from one pullback. For each fixed $k$ the first $k$ factors give a member of $D_k$ when $n\ge k$. Indeed, contract the omitted factors and the remaining joint factor against inputs giving a nonzero scalar. The tensor of the selected lines tends to $[b^{\otimes k}]$. This fixes $b$ before $k$ and makes no claim that arbitrary members of $D_X$ can be multiplied.
\end{proof}

\begin{theorem}[A finite alphabet of directions after restriction]\label{thm:rigid23}
Suppose $D_X$ contains a nonunit. Bundle into $C$ the finite list of witnesses in Theorem~\ref{thm:spread21} for $X$, allowing arbitrary further systems in this bundle. Use the reduction of Lemma~\ref{lem:fiber23}. On the resulting two letters there are complex subspaces of rows $L_X,L_C$, each containing its unit, with $\dim L_X>1$, admitting orthonormal bases starting with these units such that every $G_{i,j}$ acts by monomial unitary matrices in the product bases of
\[
                       L_X^{\otimes i}\otimes L_C^{\otimes j}.
\]
In particular every basis direction on $X$, padded by units, has all its pullbacks split across every $X$ and every remaining $C$ position. The number of directions used on $X$ is at most $\dim V_X$.
\end{theorem}
\begin{proof}
The finite list witnessing joint activation continues to work in the sense that every nonconstant complex row has a joint term on the two $X$ positions for some restricted action. Indeed take a nonconstant real or imaginary part. A nonzero joint term survives contraction with some spectator vertex by spanning, and its induced channel is retained by Lemma~\ref{lem:fiber23}.

Use the repeatable $b$ of Lemma~\ref{lem:repeat23}. In the restricted family take all pullbacks of powers of $b$ padded with units, including power zero. Allow arbitrary complex contractions on omitted slots, retaining any specified positions. Call the resulting rows on $i,j$ positions the generating rows there. The tensor product of two defining pullbacks is a pullback of the combined power, and the tensor product of the two contracting vectors is an allowed algebraic contraction. Thus products of generating rows are generating rows. Complex vectors here are used only to compute linear spans. Further actions, further contractions and insertion of units are allowed by construction. Thus their complex spans are exactly
\[
                             E_X^{\otimes i}\otimes E_C^{\otimes j},
\]
where $E_X,E_C$ are the respective one-position spans. These local symbols denote subspaces of complex rows, distinct from the original physical effect cones. Indeed the reverse inclusion to the one given by products follows by taking all one-position slices. These tensor spaces are invariant under the groups.

Every nonzero single $X$ slice of a generating row belongs to $D_X$. To see this, lift the defining restricted action to an original action preserving the face, and insert the vectors on the omitted positions in the original spaces. The output row before the action on the spectator is the restricted unit, so this is exactly a contraction of an original padded pullback of $b^{\otimes k}$. The one-position slice property in Lemma~\ref{lem:repeat23} applies, with all omitted positions included in the auxiliary. This argument also works for successive restrictions by lifting one step at a time. If $\iota$ is the inclusion of the last spectator space into the original one, the intertwining used here is
\[
 (I\otimes\iota^{\otimes j})g_{\rm res}
      =g_{\rm orig}(I\otimes\iota^{\otimes j}).
\]
It holds by composition of the inclusions of face spans. Unit rows restrict along $\iota$ even when the spectator metric has been rescaled. We lift only words in the particular restricted family under consideration.

\emph{A commuting family on the spans.}
Fix a generating row and one of its $X$ positions. The space of all one-position slices is linear. By centring it is contained in the union of the unit line and the centred hyperplane, hence in one of the two. Consequently the orthogonal projection onto the unit on this position either fixes or kills the generating row. The same holds for every conjugate of every such projection by any action on the word, since the actions preserve the generating rows. These projections therefore commute on the indicated tensor spaces, which are spanned by common eigenvectors.

For each of the two letters take the complex unital algebra generated by all one-position operator slices of these projections, now on the $E$ spaces. Each algebra is commutative and closed under adjoints. Two parent projections can be placed with only the selected letter shared and the other slots disjoint, and one contracts their zero commutator. Every parent belongs to the tensor product of the local algebras by the slice property. Each group normalizes that tensor product. On a generating slice one conjugates its parent using fresh slots for the positions to be contracted. The resulting parent still belongs to the family. Applying the inverse gives equality. To spell out the slice argument, if a parent on a shared letter and fresh positions is $\sum_\alpha A_\alpha\otimes D_\alpha$ with the $D_\alpha$ independent, overlap with $\sum_\beta B_\beta\otimes F_\beta$ using disjoint fresh positions. The commutator has coefficients $[A_\alpha,B_\beta]$ on the independent products $D_\alpha\otimes F_\beta$. Placing a parent with identities on extra slots still gives a conjugated unit projection. Conjugating only the retained word therefore transports each embedded generating slice into the tensor algebra. This proves normalization on its generators.

Let the minimal projections of the local algebras be called blocks, identifying them with their ranges. Each group thus permutes the product blocks and preserves their ranks. On $X$ the unit line itself is a block. On $C$ first take the span $U$ of the projections of $u_C$ onto the individual blocks. The spaces
\[
                        (\C u_X)^{\otimes i}\otimes U^{\otimes j}
\]
are invariant, since they are spanned by the projections of the joint unit onto the product blocks. Thus every member of $U$ is invisible on $X$ under all padded pullbacks, and Lemma~\ref{lem:hidden23} forces $\dim U=1$. Thus $u_C$ belongs to a single block. This block, together with the $X$ unit line, again has invariant tensor powers, since their product is the unique block containing the joint unit. The same lemma makes the $C$ unit block one-dimensional.

\emph{Rank one on the prescribed letter.}
Take a nonunit block of smallest rank $s$ on $X$, possible since $b\in E_X$ is nonconstant. Pad a nonzero row in it by the units on one further $X$ and the spectator. A joint activation action sends the block of rank $s$ to a product block having both $X$ blocks nonunit. Its rank is at least $s^2$. Thus $s=1$. Indeed a product block with a unit block on either of the two $X$ slots has zero joint centred component. The image contains the activated row, hence both ranks are at least $s$, whereas conjugation preserves the original rank $s$. On each letter take $L$ to be the sum of all rank-one blocks. The rank-one product blocks are exactly the products of these blocks, so their sums are invariant and the indicated unitary monomial actions follow.
\end{proof}

\subsection{Simultaneous orthogonal directions on all system types}\label{sec:globalmono23}

Use a simultaneous product metric on the projected spaces, rescaled to make the means unit vectors. This is legitimate by Theorem~\ref{thm:metricprod19} and the swap argument following it. The metric on a named type $AB$ agrees with the product on $A,B$, since swapping the two realizations preserves the total metric, implying proportionality, and their means have the same length.

The finite list in the next result is local to each system. Its size and the values of its members on vertices need not be bounded over the universe of systems.

\begin{theorem}[Compatible monomial subspaces on all projected systems]\label{thm:globalmono23}
Under the three hypotheses of Theorem~\ref{thm:local23}, suppose the geometric or conic conclusion fails. For every system $A$ there is a finite collection $\mathcal B_A$ of mutually orthogonal complex row lines containing the unit line and, whenever the projected system is nontrivial, at least one further line. One can choose the collections simultaneously so that
\[
          \mathcal B_{AB}=\mathcal B_A\otimes\mathcal B_B,
       \qquad \mathcal B_A g=\mathcal B_A\quad(g\in G_A).
\]
Here equality of collections refers to lines, with all pairwise products in the first formula. Thus on their spans the projected reversible actions are unitary monomial matrices in the corresponding product bases. No claim that these spans exhaust the full row spaces is needed.
\end{theorem}
\begin{proof}
\emph{One letter and all its tests.}
For fixed nontrivial $X$, Theorem~\ref{thm:local23} supplies the hypothesis on $D_X$ of Theorem~\ref{thm:rigid23}. Consider the compact space of ordered tuples of orthogonal row lines on $X$ starting with the unit and of lengths from two to $\dim V_X$, as a finite disjoint union. Require each channel on $X^i$ obtained by adjoining a spectator vertex, acting reversibly and discarding the spectator to send, by pullback, every product of listed lines to zero or one such product line. For each channel this is a closed condition by the proportionality minors, with a finite union of possible output lines.

Every finite list of these conditions holds simultaneously. Bundle all the specified spectators together with the activation witnesses in Theorem~\ref{thm:rigid23}. By Lemma~\ref{lem:fiber23} all the specified channels survive. In the resulting family the orthonormal basis of $L_X$ has exactly the required property by contraction of the spectator factors. Compactness supplies one collection for all vertex-input channels on this letter. Each constraint is imposed on the original $X$ line space. For two finite collections of constraints one repeats the construction with their union. The resulting face need not embed in either of the previous faces. It is the closed sets of solutions on $X$ that have the finite intersection property. The same property holds for arbitrary normalized spectator inputs by approximation with marginals of vertices on larger systems, as in Theorem~\ref{thm:local23}. For each fixed action and each listed product row, the space of all contractions of the full pullback on the spectator therefore lies in a finite union of lines. This assertion extends to complex contractions, since the homogeneous polynomial identities defining the union hold on a real cone with interior. A linear space over $\C$ cannot be a finite union of proper subspaces. Hence the full pullback splits into one listed product on the $X$ slots times a row on the spectator. In this step one can also work over the reals first. The inverse images of the finitely many complex lines under the contraction map are real subspaces. A finite union of proper real subspaces cannot cover the cone interior. Thus the entire image lies in one line, and the same is true after complex extension. The line may depend on the gate and the tested row, but it is independent of the spectator input.

\emph{Several specified letters.}
Take any finite list of nontrivial systems and first use the preceding assertion with their product as the one letter $Z$. We may include trivial systems, whose row space is the unit line. Swapping one constituent between a listed line on $Z$ and a fresh unit line on $Z$ gives a product of two listed lines. The flattening rank across the two copies after the swap is the original rank across that constituent and its complement. Hence every listed line splits over the constituents, and each individual factor padded by units on all other constituents is itself listed. The converse combination of all such factors is obtained by independent swaps with fresh copies. Thus the collection is the Cartesian product of orthogonal local collections. In detail, define the collection on constituent $A$ by membership of $a\otimes u_{\rm rest}$ in the list for $Z$. For any tuple of such lines, prepare one formal copy of $Z$ carrying only its selected factor for each constituent, and a target copy carrying only units. Swap each selected position into the target. The final product over copies is listed by invariance, so its target line is listed. Orthogonality on each constituent follows by padding two of its distinct lines with the very same units. No multiplication closure of an arbitrary list of lines was assumed. The same padding and swapping argument gives invariance for actions on arbitrary words of the specified constituents. Moreover for any further auxiliary the full pullback of a listed product still splits into a listed product and an auxiliary row, by using fresh copies of $Z$ and padding the unused positions.

\emph{No specified nontrivial letter is lost.}
Suppose a constituent $A$ has only the unit line. Some other constituent $B$ then has a nonconstant listed row $b$. For every $Y$ and $g\in G_{ABY}$ the row $(u_A\otimes b\otimes u_Y)g$ ignores $A$, by the splitting just proved. Taking a nonconstant real or imaginary part, suppose $b$ real. On $BY$ let $K$ be the space of real rows $k$ for which $(u_A\otimes k)g$ ignores $A$ for every such $g$. It contains $b\otimes u_Y$, and $u_A\otimes K$ is invariant under the whole group by composition. The restriction of any vertex on $ABY$ to this invariant subspace is a vertex of the image polytope, by transitivity. This image equals the restriction of the $BY$ polytope to $K$ by marginalization and products.

Conditioning the $BY$ marginal of that vertex by a binary test on $A$ must thus leave its normalized restriction to $K$ unchanged on every nonzero branch. By spanning, for its $AB$ marginal $z$ we have
\[
                 (a\otimes b)z=a(z_A)b(z_B)
                   \qquad\text{for all real rows }a .
\]
As $Y$ varies these marginals are dense, so the equality holds on the whole $AB$ base. The space $K$ may change with $Y$. The row $b$ and the identity on $AB$ are fixed before this limit. For $z=(x_0\otimes y_0+x_1\otimes y_1)/2$ the difference of the two sides is
\[
 \tfrac14(a(x_0)-a(x_1))(b(y_0)-b(y_1)).
\] A half mixture of two product states with different values on both factors contradicts it, choosing a nonconstant $a$. This proves the assertion.

\emph{Compatibility.}
For each system use the compact space of ordered lists introduced above, with a singleton for trivial systems. Impose the two equalities of the theorem on their product, ignoring order. On a component of fixed lengths the product constraint is empty unless the output length is the product of the input lengths. Otherwise it is the finite union over bijections of the simultaneous equalities of the corresponding projective lines. The tensor product of lines is continuous. The invariance constraint is likewise a finite union over permutations. Thus both constraints are closed.

Fix any finite set of constraints. Include the systems involved as labelled constituents of one $Z$, adding duplicate copies whenever needed to implement a constraint on disjoint positions. If all constituents are trivial the singleton choices work. Otherwise the preceding construction gives local collections on all the constituents, nontrivial on every nontrivial one. Equal types have identical collections by swapping them against unit padding. For each named output $D=AB$, swap its register with the disjoint pair $A,B$ using the prescribed circuit identification. Acting first with only $D$ occupied gives $\mathcal B_D\subseteq\mathcal B_A\otimes\mathcal B_B$. Starting with arbitrary listed factors on $A,B$ gives the reverse inclusion. This also covers $A=B$ and several factorizations of the same output, since every placement preserves the same collection on the common word. The position labels can now be dropped.

Extend the finite choice arbitrarily on unconstrained systems. The finite intersection property in the product of compact list spaces gives one family satisfying every equality. This yields simultaneous existence without requiring a preassigned local list to extend or a sequence converging on an enumeration of types.
\end{proof}

\subsection{A simultaneous bound on all the coefficients}\label{sec:scaled23}

The sizes of the lists of Theorem~\ref{thm:globalmono23} may depend on the system. Their representatives can nevertheless be bounded uniformly without losing the product or phase conditions.

\begin{theorem}[Bounded monomial coordinates]\label{thm:scale23}
Under the hypotheses and failure assumption of Theorem~\ref{thm:globalmono23} there are finite orthogonal lists $\mathcal A_A$ of nonzero complex rows, each containing the unit and, on every nontrivial projected system, at least one other row. They satisfy
\begin{equation}\label{eq:scale23}
     \max_{p\in\Delta_A^0}|b(p)|\le1 \qquad(b\in\mathcal A_A).
\end{equation}
The lists on products consist exactly of products of list members up to phases, and every reversible permutes its list up to phases. In particular, for each product row $w$ from the list on $X^i$, every auxiliary $Y$ and every $g\in G_{X^iY}$ one has
\[
             (w\otimes u_Y)g=w'\otimes h,\qquad
           w'\in\mathcal A_{X^i},\qquad
           h\in\mathcal A_Y\ \text{up to phase}.
\]
We allow taking subcollections of the lines in Theorem~\ref{thm:globalmono23}. The new representatives need not have Euclidean norm one.
\end{theorem}
\begin{proof}
First choose unit-norm representatives $b_i$ of the lines there, using the actual unit for every unit line. We seek nonnegative scale factors $s_i$, with the unit scales fixed at one, such that $s_i\max_p|b_i(p)|\le1$. Require equal scales on lines interchanged by an action and multiplicative scales under the identification of $AB$ with the two factors. For now consider only a finite list of these equations.

\emph{Counts of letters.}
Treat each named system in this finite list as a separate type. Index its nonunit rows separately, and for a word $w$ of basis rows let $c(w)$ count its occurrences of these indices, ignoring units. Each equation comes from a reversible acting on a word and carrying one product row $w$ to another $w'$ up to phase. For the multiplicative equation use the swap of a register named $AB$ with the pair of registers $A,B$, putting units on the initially unused side. Unit norms and the product metric give phases of modulus one before rescaling.

Write $L$ for the real span of these finitely many differences $c(w')-c(w)$. Set $m_i=\log\max_p|b_i(p)|$ for each nonunit index, finite by spanning. We claim $m\cdot d\le0$ for every $d\in L$ with nonnegative entries. It suffices to consider rational $d$, since the equations for $L$ have rational coefficients and rational vectors are dense even after setting the zero coordinates of $d$ to zero. After multiplying by a positive integer write $d$ as an integer sum of the count changes, reversing the actions for negative signs. Put their initial words on disjoint slots and denote the resulting product by $w_0$. The final multiset contains all the original nonunit indices with their original multiplicities plus $d$. By separate slot permutations and padding by further units this produces $w_0$ and the additional rows on fresh slots, up to phase. Here denominators are cleared both in $d$ and in its expression in the integer generators, obtained over $\mathbb Q$ by elimination. For each type pad with as many fresh unit slots as the total surplus of nonunit rows of that type. Permuting within types restores every occupied position of $w_0$ and puts the surplus in the extra slots.

Write $P_0>0$ for the peak of $w_0$. Reversibility preserves this peak and padding also preserves it, since discarding takes the enlarged base onto the original one. Evaluate the output on a maximizing joint input for the restored $w_0$ and independent maximizers for the surplus factors. We get
\[
 P_0\ge P_0\prod_i(\max_p|b_i(p)|)^{d_i}
          =P_0\exp(m\cdot d).
\]
This proves the required inequality in a single application, with no multiplicativity assumption on peaks. By the finite-dimensional alternative for linear inequalities there is $\xi\in L^\perp$ with $\xi_i\ge m_i$. Indeed separation of $m$ from the closed polyhedral cone $L^\perp-\R_+^l$ in $l$ coordinates would give a nonnegative $d\in L$ with $m\cdot d>0$. The scales $s_i=\exp(-\xi_i)$ therefore satisfy all the specified equations and bounds. Indeed $\xi\cdot(c(w')-c(w))=0$ is exactly the logarithmic form of the scale equality. Positivity has been obtained for this finite problem only.

\emph{Keeping nonunit rows in the limit.}
For each nontrivial projected $X$ choose for each of its finitely many nonunit rows $b$ a witness of Theorem~\ref{thm:spread21}, applying it to a nonconstant real or imaginary part. The pullback of $b\otimes u_X\otimes u_Y$ is a product of three unscaled representatives up to phase. The two $X$ rows must be nonunit by the joint term. Choose a normalized $y$ giving nonzero value on the third row. Let $\delta_X>0$ be the minimum of these finitely many absolute values. Whenever the scale equations for these witnesses and their factorizations are imposed, the largest scale $R_X$ of a nonunit row on $X$ satisfies
\[
                              \delta_X R_X\le R_X^2 .
\]
Indeed choose a row with this largest scale and insert the prescribed $y$. The norm of the response is at least $\delta_X R_X$. It is at most $R_X^2$ by the two nonunit factors and the peak bound on the rescaled auxiliary row. The strictly positive finite solutions above therefore have $R_X\ge\delta_X$. Explicitly, if the factors are $b_1,b_2,h$, then $s_b=s_{b_1}s_{b_2}s_h$, including the convention $s_{u_Y}=1$. Thus
\[
  \delta_X s_b\le s_b|h(y)|
     =s_{b_1}s_{b_2}s_h|h(y)|\le R_X^2.
\]
Choosing $s_b=R_X$ and dividing is legitimate before taking the compact limit. The inequality $\delta_X R_X\le R_X^2$ alone would also allow $R_X=0$ in that limit.

Take the compact product of the intervals $[0,1/\max_p|b_i(p)|]$ for the nonunit scales. All required equalities and all inequalities $R_X\ge\delta_X$ are closed. Every finite list holds simultaneously by including the additional finitely many witness equations for the requested lower bounds. The newly included auxiliary indices need only satisfy their finite equations and upper bounds. They do not require lower bounds unless those were in the original finite list. Hence there is no recursive demand for an infinite witness set, and no lower bound uniform over systems is used. Compactness gives a simultaneous solution. Delete all zero rows after rescaling. Multiplicativity means a product survives exactly when both factors survive, and the lower bounds retain a nonunit row on each nontrivial system.
\end{proof}

\section{Two flag experiments and the unrestricted reconstruction}\label{sec:align23}

Assume local equivalence, density of purifiable marginals and pure transitivity of the reversible closures. Suppose that the geometric or conic conclusion fails. This section obtains a contradiction without choosing a generator. First we show that a product statistic of bounded physical cost attaining its maximum at a carefully chosen vertex must have identical factors in many specified positions. Then we count such statistics in two ways. Use the compatible lists $\mathcal A_A$ of Theorem~\ref{thm:scale23}. A row on the projected space is evaluated on the original register by precomposition with $P^0$. Call a row \emph{flat} if its absolute value is constant on all projected vertices. Its peak is its maximum absolute value on the projected base. In the first two lemmas representatives may be normalized by their peaks. We call a bound on the sum of absolute coefficients in a representation by physical binary outcomes in closure a cost bound. Here it applies to a row on the original space, including one obtained by lifting a projected row.

\begin{lemma}[Uniform phase alignment on a fixed register]\label{lem:align23}
Fix a physical system $W$. There is a fixed finite flag system $L$ and a mixture on $WL$ labelling all projected vertices $p_i$ of $W$ with distinct flags. Let $z$ be a pure state on $WLR$ whose $WL$ marginal approaches this mixture, allowing $R$ to vary. Let $B$ on $W$ be a complex row of peak one and $H$ a complex row on $LR$, both evaluated on the original systems. Assume $B$ comes from the projection, $|H|\le1$ on normalized preparations and $H$ is a linear combination of physical binary outcomes in closure with sum of absolute coefficients bounded by a fixed constant. If $|(B\otimes H)z|\to1$, then
\[
     B(p_i) H(y_i)=\alpha+o(1)\qquad\text{for all }i,
      \qquad |\alpha|=1 ,
\]
where the normalized preparations $y_i$ on $LR$ depend only on $z$ and the flags. The phase may depend on the rows and on $z$. The errors tend to zero uniformly with the specified bound. In particular every limit of such $B$ is flat. If the same test succeeds for $B'$ with the very same $H$ and $z$, the limiting rows agree up to phase along any subsequence on which both converge.
\end{lemma}
\begin{proof}
Use the original bit carrier $D$. The framework supplies one by taking pure constituents of distinguishable states. Lemma~\ref{thm:singleedge20}, applicable in the assumed failure case, gives pure $\xi_0=b\otimes b$, $\xi_1=x\otimes c$ spanning a segment face on $DD$. They are perfectly distinguishable by the second flag. Any pure state with this pair of registers and an arbitrary complement whose marginal lies on the segment must choose one endpoint. Indeed conditioning on any binary effect on the complement gives a substate in the cone over the segment. By separation the joint state lies in the tensor product of its linear span with the complementary space. Reading the flags then writes it as $\xi_0\otimes v_0+\xi_1\otimes v_1$ with both $v_i$ positive. Purity leaves only one term. This argument uses the segment in the original space, so no perfect readout on the projected polytope is required.

Take $L$ to be a power of $DD$ long enough to give distinct binary strings $\ell_i$ of these two flags, and choose pure lifts $w_i$ of the $p_i$. Fix $\lambda_i>0$ summing to one and use the target
\[
                         s=\sum_i\lambda_i w_i\otimes\ell_i .
\]
Every positive substate dominated by $s$ is a nonnegative combination of the displayed product preparations. Indeed decompose the substate and its remainder into pure rays. Each pure ray chooses a deterministic flag in each pair by the preceding argument, and these pure flags factor off. Reading the strings with the prescribed physical measurements excludes unused strings and forces the remaining state at string $i$ to be $w_i$ by purity. In particular the string readout followed by preparing $w_i\otimes\ell_i$ defines a channel $T$ on $WL$ fixing every such substate, with a fixed normalized product preparation on unused strings. In particular these unused terms contribute at most their probability mass to the absolute tested value, since the prepared $W$ factor separates from $LR$.

Suppose $z_{WL}\to s$. For every physical binary outcome $e$ in closure on $R$ one has
\[
     (I-T)(I_{WL}\otimes e)z=o(1)
\]
uniformly in $R,e$, in any fixed norm on $WL$. Otherwise take a convergent subsequence of the substates on $WL$. Its limit is dominated by $s$. Indeed both the substate and its difference from the marginal in the order interval remain positive under the limit, since the complement of a binary effect passes to the limit too. Only an order interval on $WL$ is used for compactness. The same estimate holds in testing $z-(T\otimes I_R)z$ against $B\otimes H$. Indeed on the fixed $L$ choose a basis of physical binary outcomes and a basis of normalized preparations. Inserting those preparations in each physical outcome on $LR$ gives binary outcomes on $R$. Inverting the fixed evaluation matrix expands $H$ into the chosen $L$ basis tensored with combinations on $R$ whose coefficient sums remain uniformly bounded. The rows $B$ are bounded on the fixed space by spanning. This argument also applies to outcomes in closure by taking limits.

In $(T\otimes I_R)z$ the probability of unused strings tends to zero. The other terms are $(\lambda_i+o(1))w_i\otimes y_i$ where $y_i$ consists of the prepared string $\ell_i$ and the normalized conditional state on $R$. Hence
\[
            (B\otimes H)z=\sum_i\lambda_i B(p_i) H(y_i)+o(1).
\]
Each summand before weighting lies in the complex unit disk. Taking real parts after rotation by the phase of the left side proves the assertion since each $\lambda_i$ is positive. For two successful rows the same $H(y_i)$ have modulus tending to one, so division gives proportional limiting evaluations on the spanning vertices. The uniform estimate and the order of the two subsequent choices are given in \eqref{eq:phase24} and Section~\ref{sec:modulus24}.
\end{proof}

\begin{lemma}[An orbit maximizer must involve the selected factor]\label{lem:maxorbit23}
Let $X$ be nontrivial in projection and choose a representative $f$ of peak one for any nonunit listed line on $X$. On $XY$ let $\mathcal O$ be the finite orbit of $f\otimes u_Y$ under $G_{XY}$. For every projected vertex $z$ some $F\in\mathcal O$ satisfies $|F(z)|=1$ and has a nonunit factor on $X$.
\end{lemma}
\begin{proof}
The number of orbit members attaining modulus one at a vertex is independent of the vertex by transitivity. If all those attaining it at $z$ ignore $X$, each attains it on $z_Y$ and hence at every vertex in any one convex decomposition of $z_Y$, by the unit disk bound. Choose such a vertex $y$ and an $X$ vertex $p$ maximizing $|f|$. At $p\otimes y$ all the former rows and the additional row $f\otimes u_Y$ attain modulus one, a contradiction.
\end{proof}

\subsection{A fixed error modulus for the two flag experiments}\label{sec:modulus24}

Let $s,T,W,L$ be as in Lemma~\ref{lem:align23}. Use a fixed norm on the state space of $WL$ and put
\[
 \omega_s(t)=\sup\{\|(I-T)a\|:0\le a\le r,\quad
                 r\in\Omega_{WL},\quad\|r-s\|\le t\}.
\]
Then $\omega_s(t)\to0$ as $t\downarrow0$ by compactness and the fact that $T$ fixes the entire order interval $[0,s]$. In particular no metric on a sequence of growing auxiliaries is required.

Take physical binary outcomes $e_l$ and normalized states $p_j$ on $L$ giving bases, and write $M_{jl}=e_l(p_j)$. For a row $H$ on $LR$ of cost at most $K$, insert the $p_j$ to obtain $H_j$ of cost at most $K$ on $R$. By local equivalence
\[
                 H=\sum_{l,j}(M^{-1})_{lj}e_l\otimes H_j.
\]
The norm of $B\otimes e_l$ on the fixed $WL$ is bounded uniformly over rows $B$ of peak one on the projected space. Absorb these bounds and the sum of the absolute inverse entries into $C_{WL}$. For a pure approximation $z$ with $\|z_{WL}-s\|\le t$, replacement by $(T\otimes I_R)z$ costs at most $C_{WL}K\omega_s(t)$ in the tested value. The sum of the absolute errors in the probabilities of the specified strings plus the unused mass is at most $C'_L t$ for a fixed constant. Thus when the tested modulus is at least $1-\epsilon$, rotation by its phase $\alpha$ gives
\begin{equation}\label{eq:phase24}
 \left|B(p_i^{\,W})H(y_i)-\alpha\right|^2
 \ \le\ \frac{2}{\lambda_i}
       \big(\epsilon+C_{WL}K\omega_s(t)+C'_L t\big),
\end{equation}
where $p_i^{\,W}$ denotes the projected vertex labelled by the $i$th string. Indeed $|a-\alpha|^2\le 2(1-\operatorname{Re}(\bar\alpha a))$ for $|a|\le1$. The constant $C'_L$ may depend on the fixed norms on $WL$. The expression remains valid when a specified string has zero probability by assigning any normalized conditional state to it. For small enough $t$ all specified probabilities are positive. Neither the basis inversion nor the continuity modulus involves a basis on $R$.

Here is an explicit way to apply this estimate without taking a limit of the complementary rows. For a finite list of peak-normalized lines on $W$, let
\[
 \delta(B)=\max_{g\in G_W}\min_{|\zeta|=1}
            \max_i |(Bg)(p_i^{\,W})-\zeta B(p_i^{\,W})| .
\]
This is positive for every noninvariant line because the vertices span. If the square root of the largest right side of \eqref{eq:phase24} is at most $e<1$, and the test succeeds for every $g$ on the same $v,H$, then $|H(y_i)|\ge1-e$ and $\delta(B)\le2e/(1-e)$. One may choose the first tolerance to exclude all noninvariant lines on $W$. For each $g$ the rotation $\alpha_g$ can be different. Comparing with the identity and dividing by the common $H(y_i)$ gives the same ratio $\alpha_g/\alpha_{\rm id}$ at every vertex up to the stated error. This comparison would fail if either $H$ or the approximating state were allowed to change with $g$. After fixing this entire first experiment, including $U$, choose the second tolerance to be smaller in the corresponding square-root estimate than every positive value of $1-\min_p|J(p)|$ on the finite normalized list for $WU$, with $p$ ranging over its vertices. This forces exact flatness there. An empty list of positive gaps imposes no restriction. In particular the first and second tolerances need not be comparable.
\subsection{Counting rows that attain the bound}\label{sec:sat23}

We use the representatives of Theorem~\ref{thm:scale23}, with no further change of scale. A phase is irrelevant throughout, and each listed line is counted once. A row is called saturated at a state if the modulus of its value there is one. A cost bound $K$ on a row means that its lift to the original system is a complex linear combination of binary outcomes in closure with sum of absolute coefficients at most $K$. Every fixed row has finite cost by spanning. Padding by units, reversible pullbacks, inserting normalized preparations and multiplication by phases preserve a given bound. These assertions follow by applying each operation to the individual outcomes, using the factorization and equivariance of the projections. We can also insert projected preparations by choosing lifts. For the reversible step we use precisely the physical lifts in the paragraph on page~\pageref{sec:induced24}.

\begin{lemma}[Equal factors at a prescribed number of positions]\label{lem:same23}
Fix a nontrivial projected $X$, $j\ge1$, $K\ge1$ and $0<q\le1$. There is a system $Y$ and a projected vertex $z$ on $X^jY$ with the following property. Every listed row $F$ of cost at most $K$ attaining its peak $q$ at $z$ has the form
\[
                    F=d^{\otimes j}\otimes c
\]
up to phase, with $d\in\mathcal A_X$ and $c\in\mathcal A_Y$. The row $d$ is flat, and
\[
      \big(\max |d|\big)^j\,\max |c|\ \ge q/2 .
\]
If $q=1$ the choice can be made so that $\max |d|=1$ and $\max |c|\ge1/2$.
\end{lemma}
\begin{proof}
Write $\pi(R)$ for the peak of a row $R$ and put $W=X^j$. We use $\pi(R\otimes S)\ge\pi(R)\pi(S)$ by independent preparations. Equality need not hold for a correlated maximizing state.

\emph{First choice.}
If $q=1$, let $\gamma$ be the largest peak strictly below one on the finite list for $W$, with value zero for an empty set. If $q<1$, put $\gamma=0$. Fix
$\max(1/2,\gamma)<\beta<1$.
Apply the first flag experiment to $W$ and choose a pure approximation $v$ on $WU$, including the first flag in $U$. Choose the tolerance by Section~\ref{sec:modulus24} so that for every peak-normalized listed line $B$ on $W$ and every row $H$ on $U$ of peak at most one and cost at most $2K/q$,
\[
 |((Bg)\otimes H)v|=1\quad\text{for all }g\in G_W
          \quad\Longrightarrow\quad [B]\text{ is invariant under }G_W .
\]
Only the finite list on $W$ enters this tolerance. Invariance is the only conclusion needed from this experiment.

\emph{Second choice.}
Now fix all of $W,U,v$. Run the experiment on $WU$, including its new flag in $R$, and take a pure approximation $z'$ on $WUR$. For peak-normalized listed lines on $WU$ and complementary rows of peak at most one and cost at most $K/q$, require the error in \eqref{eq:phase24} after taking square roots to be smaller than $1-\beta$ and all strictly positive flatness gaps for this fixed list. Here the tested modulus is one. This is possible by density on the composite containing the new flag. Put $Y=UR$ and $z=P^0_{WUR}z'$. This vertex is chosen before the successful rows are selected.

Write such a row, up to phase, as $F=B_0\otimes H_0\otimes J_0$ with listed factors on $W,U,R$. Set $a=\pi(B_0\otimes H_0)$, $b=\pi(B_0)$ and $t=\pi(J_0)$. All three numbers are positive by spanning. Then
\[
 F/q=\frac{B_0\otimes H_0}{a}\otimes\frac{aJ_0}{q},
 \qquad at\le q .
\]
Inserting a maximizing preparation on $WU$ into $F/q$ gives the last factor up to phase, hence its cost is at most $K/q$. The second experiment makes $(B_0\otimes H_0)/a$ flat and gives $at/q>\beta$, since every aligned vertex value has modulus greater than $\beta$.

\emph{Returning to the fixed first state.}
Flatness on $WU$ includes every product vertex. It forces $B_0$ and $H_0$ separately to be flat, with $a=b\pi(H_0)$. In particular, for $B=B_0/b$ and $H=bH_0/a$ both peaks are exactly one. Inserting independent maximizing inputs on $W$ and $R$ into $F$ gives $btH_0$ up to phase. Therefore $H$ has cost at most $K/(at)<2K/q$. Each $(g\otimes I_U)P^0_{WU}v$ is a projected vertex. Joint flatness gives the first experiment's equalities for the same $v,H$ and every $g$. Thus $[B]$ is invariant. Slot exchanges imply all its constituent lines coincide, so $B_0=d^{\otimes j}$ up to phase for one listed $d$ on $X$. Flatness on product vertices implies $d$ is flat and $b=\pi(d)^j$.

With $c=H_0\otimes J_0$ up to phase we have
\[
 \pi(d)^j\pi(c)\ \ge\ b\pi(H_0)t=at>\beta q>q/2 .
\]
For $q=1$ this implies $b>\gamma$ because $\pi(c)\le1$, so $b=1$. This proves both assertions. The second tolerance may depend on $U$ and the first state is never reselected.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose the conclusion on geometry or closed cones fails, so the preceding reductions apply. Fix $X$ nontrivial in projection. Choose a nonunit listed row $f$ on $X$, of peak $q>0$ and cost at most $K_0\ge1$. Apply Lemma~\ref{lem:same23} for each $j$ with this $q,K_0$. The orbit argument of Lemma~\ref{lem:maxorbit23}, applied to $f/q$ on the first $X$, supplies after multiplication back by $q$ a listed row $F$ attaining its peak $q$ at $z$, with nonunit first factor and cost at most $K_0$. Thus for arbitrarily large $j$ one and the same nonunit $d$ occurs and $(\max|d|)^j\ge q/2$. Since $\max|d|\le1$, it equals one. Inserting an input maximizing the complementary row, which has peak at least $q/2$, gives a cost bound
\[
                     K=2K_0/q
\]
on $d^{\otimes j}$. This holds for every power by inserting maximizing inputs in surplus positions. For any fixed $k$, choose a successful $j\ge k$ for this same $d$. Insert a maximizer of $c$ on that experiment's entire complementary register and $j-k$ separate maximizers of $d$. Only the first insertion requires division by a modulus possibly below one. This argument places no bound on the complementary type as $j$ varies.

\emph{Sublists with a common bound.}
On each system $A$ retain the listed rows obtainable up to phase from any $d^{\otimes k}$, including $k=0$, by unit padding, reversible pullbacks and inserting arbitrary normalized preparations on omitted registers, including joint preparations. In this proof write $\mathcal H_A$ for this sublist only. Intermediate rows need not be listed. Every retained row has cost at most $K$. The sublists contain the units, are invariant under the respective groups and are closed under taking products by performing the constructions in parallel. Two constructions starting with powers $k,l$ can be run from the single power $k+l$. This gives the same bound $K$ for their product. Multiplying independent expansions in binary outcomes would only give a bound of $K^2$ and would not justify iteration. These sublists need not contain the individual factors of an arbitrary retained product. They do contain each factor if the others together have peak one, by insertion of a maximizing preparation.

Let $s_A$ be the number of members of $\mathcal H_A$ saturated at a vertex of $A$. It is independent of the vertex by transitivity. At a product vertex, saturation requires saturation of both factors by \eqref{eq:scale23}. Each factor is then retained by insertion. Conversely products of retained saturated factors qualify, so
\[
                         s_{AB}=s_As_B,\qquad s_X\ge2 .
\]
The last inequality uses the unit and $d$ at a vertex maximizing $d$. The equality $s_{AB}=s_As_B$ was evaluated on a product vertex, where the value factors. Transitivity transports the count to every vertex. It need not transport the individual maximizing preparations as products.

\emph{A common bound on all required powers.}
Apply Lemma~\ref{lem:same23} with $q=1$ and the new $K$. For any saturated retained row at the resulting $z$ on $X^jY$, write it up to phase as $a^{\otimes j}\otimes c$, where $\max|a|=1$ and $\max|c|\ge1/2$. Insertion gives cost at most $2K$ on $a^{\otimes j}$ and on every lower power. For sufficiently large $j$, each such $a$ has this bound on \emph{all} its powers. Indeed for each of the finitely many peak-one letters failing the assertion take one witnessing power and choose $j$ greater than them all. Fix this $j$ also large enough that $s_X^j>|\mathcal A_X|$, and fix $Y,z$ accordingly. Equivalently, first form the subset of the fixed finite list $\mathcal A_X$ consisting of peak-one rows with some power admitting no cost bound $2K$. Choose a failing exponent for each of them before selecting $j,Y,z$. For each successful letter the bound at exponent $jn$ thus holds for every $n$, without taking tensor products of cost certificates.

\emph{Counting the possible complementary rows.}
Fix $a$ and put $B=a^{\otimes j}$. Suppose $B\otimes c_i$, $1\le i\le m$, are all the retained rows saturated at $z$ with this initial factor. We show $m\le s_Y$. Assume $m>0$. In the complexified projected space put $v=(B\otimes I_Y)z$. For every $n$, $v^{\otimes n}$ is a linear combination of normalized projected states on $Y^n$ with sum of absolute coefficients at most $2K$. Indeed apply the binary outcomes giving the cost bound for $B^{\otimes n}$ to a lift of $z^{\otimes n}$ and project the resulting conditional substates. Their masses are at most one. We can replace the normalized states by convex combinations of vertices. In detail, let $\widetilde z$ be a lift of $z$, and expand the lifted $B^{\otimes n}$ as $\sum_t\alpha_t e_t$ with $\sum_t|\alpha_t|\le2K$. Then
\[
 v^{\otimes n}=\sum_t\alpha_t P^0_{Y^n}
                 (e_t\otimes\id_{Y^n})\widetilde z^{\otimes n}.
\]
The equality uses product projections and canonical reordering. Each projected conditional is positive with mass at most one by approximation of the single binary outcome for this fixed $n$. No common measurement for different $t$ is required.

Each of the $m^n$ products of the $c_i$ takes modulus one at $v^{\otimes n}$. By the triangle inequality and averaging, some vertex of $Y^n$ gives a sum of the moduli on these products at least $m^n/(2K)$. Since every modulus is at most one, at least $m^n/(4K)$ products take modulus at least $\delta=1/(4K)$ there. Carry a fixed product vertex $p^{\otimes n}$ to this vertex and pull the products back by the same transformation. They give distinct listed words $w$ on $Y^n$, with
\[
     |w(p^{\otimes n})|\ge\delta,\qquad
     B^{\otimes n}\otimes w\in\mathcal H_{X^{jn}Y^n}
                 \quad\text{of peak exactly one}.
\]
The second assertion follows by applying that transformation on the last positions of the product of the $n$ original saturated rows. The maximizing input for the full row may be correlated. Distinctness is projective since two proportional nonzero simple tensors have proportional factors in each slot, and the list on $Y$ has only one member per line. A common invertible pullback is injective on these lines. In particular the count concerns words with labelled positions, without division by permutations.

\emph{Removing the exceptional letters.}
For fixed $Y,p$ the first inequality bounds independently of $n$ the number of positions at which the letter takes modulus less than one at $p$, by finiteness of $\mathcal A_Y$. We claim that the number of positions taking modulus one at $p$ but not belonging to $\mathcal H_Y$ is bounded as well. Otherwise choose a sequence with the count of one such letter tending strictly upwards. Pass to a subsequence with the very same multiset of all letters taking modulus less than one. Pass further to a subsequence with the counts of every other letter nondecreasing, by successive extraction for the finitely many integer coordinates. Choose the lengths strictly increasing as well, since bounded lengths allow only bounded counts. For each remaining coordinate either a value occurs infinitely often or the sequence has a strictly increasing subsequence. A finite iteration preserves the strict increase already obtained.

After slot permutations, a later full row $B^{\otimes n}\otimes w$ now contains an earlier full row as a tensor factor. Insert a normalized input maximizing the \emph{entire} earlier row. Its peak is exactly one, so this leaves a retained row up to phase with no loss of magnitude. All remaining factors have peak one individually, and at least one is the specified unretained letter. Inserting maximizing inputs in all remaining positions except that one puts the letter in $\mathcal H_Y$, a contradiction.

Thus for some fixed $L$ at most $L$ positions of every counted word are outside the $s_Y$ retained letters saturated at $p$. Consequently
\[
                 \frac{m^n}{4K}\le
           \sum_{k=0}^L\binom nk |\mathcal A_Y|^k s_Y^{\,n-k}.
\]
Taking $n$th roots gives $m\le s_Y$. Here $j,Y,p,L,K$ are fixed throughout this last limit. The sum is bounded by $s_Y^n(L+1)(1+n|\mathcal A_Y|)^L$ because $s_Y\ge1$. The polynomial and the constant $4K$ have $n$th roots tending to one. Summing over at most $|\mathcal A_X|$ initial letters gives
\[
                    s_X^j s_Y=s_{X^jY}\le |\mathcal A_X|s_Y ,
\]
contrary to $s_Y\ge1$ and the choice of $j$. This excludes geometric or conic failure.

\emph{Exact existence.}
For clarity, once the compatible matrix identifications hold, diagonalize $S_A\rho=\sum_i\lambda_i P_{x_i}$ in an orthonormal basis, allowing zero eigenvalues. Put $\psi=\sum_i\sqrt{\lambda_i}\,x_i\otimes x_i$. Then $D_{AA}^{-1}(\psi\psi^*)$ is an available pure state because the order isomorphism preserves the normalized bases and their extreme points. Its first marginal is $\rho$ by partial trace. This uses neither a limiting purifying system nor a channel realizing the change of coordinates.
\end{proof}

\section{From the geometry to actual instruments}\label{sec:end}
\begin{proof}[Proof of Theorem~\ref{thm:actual}]
We spell out the application of $\mathsf C$ to a single flagged state. This step uses the same extension principle as \cite{li1}. In contrast to the proof of Theorem~\ref{thm:main}, a physical channel with its prescribed normalization is essential here.

Let $M_i:A\to C$ be completely positive maps with trace-preserving sum. In the pair coordinates of Lemma~\ref{lem:choi} form their normalized Choi matrices $J_i$ using the resource $\Phi_a$, $a=r_A$. Then $\sum_i\Tr_C J_i=I_a/a$. Encode the indices by distinguishable preparations $d_i$ on a finite flag register $D$ and let the retained reference be $A$. With wires ordered accordingly, the state
\[
 \xi_{ACD}=\sum_i (D_{CA}^{-1}J_i)_{CA}\otimes(d_i)_D
\]
is prepared by a classical mixture with weights $\Tr J_i$ and normalized conditional preparations for the nonzero terms. Its $A$ marginal equals that of the resource.

Theorem~\ref{thm:main} supplies a pure extension of $\xi$ with an additional register $F$. Write $Y=CDF$. The two purifications to compare have retained type $A$ and purifying types $A$ and $Y$. Set $X=AAY$. In the retained copy of $X$ use the first slot as reference and the same pure fillers in the remaining slots. In the second copy place the resource's purifying input in the second slot for the source, or the target purification's $Y$ in the last slot for the target. Fill every unused slot with a pure state. By Lemma~\ref{lem:pad} this gives two pure states of $XX$ agreeing on the first copy. Condition $\mathsf C$ gives a channel on the second copy. Inserting its input fillers and retaining $CD$ alone realizes $\xi$ from the resource. Reading $D$ gives exactly the prescribed $J_i$ and hence the desired branches by Choi injectivity. Conversely each physical instrument has completely positive branches by Theorem~\ref{thm:main} and trace-preserving sum by causality.

\end{proof}
\paragraph{Scope.}
The proof uses density on composites, in particular on a system containing the whole first flag experiment. Neither a bound on the size of that experiment nor uniform convergence across auxiliary types is used. The finite group argument uses the structure of primitive complex linear groups. The proof of Lemma~\ref{lem:elementaryperm25} avoids a separate classification of large primitive permutation groups.
\section*{Mathematical inputs and their scope}
\addcontentsline{toc}{section}{Mathematical inputs and their scope}
The proofs use the following inputs in addition to elementary linear algebra, calculus and finite-dimensional convexity. We list the restrictions that matter when passing between the operational and auxiliary spaces.

\paragraph{Coordinates and symmetries.}
The bit used to encode finite flags belongs to the operational framework \cite[Assumption~(9)]{nakahira}. We use the two-factor coordinate identity in \cite[Lemma~70]{nakahira} only after establishing the full matrix bases. Its reconstruction theorems are not inputs. The normalized Choi criterion \cite{choi} is proved in Lemma~\ref{lem:choi} for finite complex matrices, including rectangular Kraus operators. The closed subgroup and local exponential theorems apply to real matrix groups. Triangularization and the density theorem are used after complexification \cite{etingoflie17,etingofrep17}. Simple Lie ideals in Lemma~\ref{lem:match17} act on finite-dimensional complex modules. Compact averaging is on the corresponding real compact groups. Compact Lie groups have finitely many components since the identity component is open and its cosets cover the group.

\paragraph{Limits and convexity.}
The exchangeability argument of \cite{cfs19} is reconstructed in Theorem~\ref{thm:metricprod19} on auxiliary complex matrix spaces, with separate permutations for each of finitely many letters. It uses sequential weak compactness of probability laws on compact metric spaces. The frequency spaces are finite products of closed simplices. The moment determination used in Theorem~\ref{thm:additive22} follows by uniform polynomial approximation on a compact box containing both supports. The entropy inequalities are proved there and in Theorem~\ref{thm:tilt22} on the common support. No entropy is assigned to operational states by assumption.

Simultaneous choices in Theorems~\ref{thm:metricprod19}, \ref{thm:globalmono23} and~\ref{thm:scale23} use the finite intersection property in products of compact spaces (Tychonoff's theorem). We index named types in a fixed set-theoretic universe and may form these products in a larger one. No enumeration or uniform dimension bound is involved. The separation argument in Theorem~\ref{thm:scale23} is finite dimensional. Its cone is polyhedral since one may eliminate the finitely many auxiliary variables from linear inequalities by pairing their lower and upper bounds.

\paragraph{Polynomial and discrete arguments.}
The Hilbert basis theorem and the strong Nullstellensatz \cite[Theorems~12.11 and~12.15]{null20} are applied to polynomial rings in finitely many coordinates over $\C$. The number of placement equations may be infinite. The determinant localization is presented by adjoining one variable in Theorem~\ref{thm:detpadding22}. In Lemma~\ref{lem:elementaryperm25} the lattice quotient is finitely generated since the column alphabet is finite at fixed arity. We use the structure theorem for finitely generated abelian groups only for character separation and finiteness. The odd inclusion-exclusion bound follows pointwise from $\sum_{i=0}^L(-1)^i\binom ui=(-1)^L\binom{u-1}L$ for integers $u>0$, with value one for $u=0$ on the left.

\paragraph{Finite linear groups.}
Finite group modules are complex and unitary after averaging. We use character orthogonality, Schur's lemma, induction and reciprocity, and the Specht and hook formulas \cite{etingofrep17,fh15}. The index-two restriction, the required induced-module inclusion and the final occurrence test are detailed in Section~\ref{sec:linear}. Simplicity of $A_n$ is used only for $n\ge5$. For the finite primitive block image we use the central product and centralizer statements, the structure of its normal $p$-subgroups and faithful degree estimates \cite[Proposition~6.2, Sections~6.2--6.5 and Appendix~A]{green21}. The two-generator input \cite{gk21} applies to the simple quotient of a component. The constants implicit in the nonalternating degree estimates are absolute. The thresholds for bounded placements may depend on the fixed letter and its chosen admissible subspace, and those for the compression limit may also depend on the number of retained slots. Neither threshold is used uniformly over varying auxiliary types.
\section*{Funding}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\end{document}